\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumitem,booktabs,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\usepackage{xurl}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\hypersetup{
  pdftitle={Splitting into Two Magnetic Phases Minimizes the Hubbard Doping Energy in Two Dimensions to Leading Order at Strong Repulsion and Light Doping},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Open Question}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\nn}{\mathfrak{n}}
\newcommand{\Sb}{\mathbf{S}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Dg}{\nabla g}
\newcommand{\DN}{\nabla N}
\newcommand{\dd}{\,d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\kb}[1]{\lvert #1\rangle\langle #1\rvert}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\re}{Re}

\title[The doping energy of the two-dimensional Hubbard model]{Splitting into Two Magnetic Phases Minimizes the Hubbard Doping Energy in Two Dimensions to Leading Order at Strong Repulsion and Light Doping}
\author{Dave Goel}
\subjclass[2020]{Primary 82B10; Secondary 81V74, 35P15, 65G30}
\keywords{Hubbard model, $t$-$J$ model, square lattice, phase separation, doped antiferromagnet, Nagaoka ferromagnetism, strong coupling, magnetic Schr\"odinger operators, Berezin--Li--Yau inequality, time reversal, interval arithmetic}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25584891}{December 24, 2026, 01:00 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DZRNS.CQTFG}{mathpreprints.org/DZRNS.CQTFG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
When a few electrons are taken out of an antiferromagnet with strong repulsion, the holes may gather in a ferromagnetic region and leave the rest undoped. In 1990 Emery, Kivelson and Lin calculated the energy of such a state for the $t$-$J$ model. This is an upper bound, and it remained open whether another state has lower energy. We prove for the Hubbard model on the square lattice that, to leading order, no state has lower energy: the first correction to the energy $-4t$ of each hole is exactly theirs, with $J=4t^2/U$. This holds in the thermodynamic limit, for repulsion $U\to\infty$ and a hole density of order $U^{-1/2}$ at which the ferromagnetic region does not fill the lattice. In the ground states, a small window at a random place then shows a ferromagnet or an antiferromagnet, with the probabilities of the state of 1990. Many separate ferromagnetic regions are not excluded. At infinite repulsion, also in the thermodynamic limit, no state of a dilute gas of holes has a lower kinetic energy than the polarized one, to leading order in the density. The proof uses a new inequality for fermions in a turning spin background and is partly computer-assisted.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/DZRNS.CQTFG}{mathpreprints.org/DZRNS.CQTFG} and \href{https://github.com/david44hello/paper_phase-separated-state-hubbard-doping-energy-two-dimensions/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-24, 01:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25584891}{doi:10.5281/zenodo.25584891} (latest \href{https://doi.org/10.5281/zenodo.25584890}{25584890}) \textperiodcentered{} \href{https://github.com/david44hello/paper_phase-separated-state-hubbard-doping-energy-two-dimensions/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 23:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25610769}{doi:10.5281/zenodo.25610769} \textperiodcentered{} \href{https://github.com/david44hello/paper_phase-separated-state-hubbard-doping-energy-two-dimensions/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\fontsize{6.7}{9}\selectfont Lean 4 source: \href{https://github.com/david44hello/paper_phase-separated-state-hubbard-doping-energy-two-dimensions/tree/main/lean}{https://github.com/david44hello/paper\_phase-separated-state-hubbard-doping-energy-two-dimensions/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

What happens to an antiferromagnetic insulator when a few electrons are taken out? For the $t$-$J$ model on the square lattice, with the hopping amplitude $t$ and the exchange constant $J$, Emery, Kivelson and Lin \cite{EKL} argued in 1990 that the holes do not spread over the crystal. They gather in one part of it and leave the rest undoped. For $J\ll t$ they used a variational state with two regions. In one region all spins are parallel, and the holes move there as free spinless fermions. The other region is a Heisenberg antiferromagnet without holes. If we write $-2BJ$ for the energy per site of the antiferromagnet, then the best state of this kind has, for small $J/t$ and at the hole density $\delta=h/N$ ($h$ holes on $N$ sites), the energy per site
\begin{equation}\label{eq:ekl}
 -2BJ-4t\delta\Big(1-\sqrt{\frac{\pi BJ}t}\,\Big)\qquad\text{for }\delta\le\sqrt{\frac{BJ}{\pi t}} ,
\end{equation}
see \cite{PL}, where these formulas are quoted from \cite{EKL} with $B=0.585$. Below we write $a=2B$.

A variational energy is an upper bound. Emery, Kivelson and Lin themselves pointed out, as reported in \cite{WhSc}, that their argument does not exclude other phase-separated states of lower energy. Later, estimates from high-temperature series at $J/t=0.01$ gave a lower energy for a uniform state, but the authors did not conclude that this state is stable \cite{PL}. We prove that, to leading order, no state is better, if $J/t\to0$ and the hole density is a fixed fraction of the largest density in \eqref{eq:ekl}. More precisely, the first correction to the trivial term $-4t\delta$ is then exactly the one in \eqref{eq:ekl}, for the $t$-$J$ model and for the Hubbard model at strong repulsion. This is a statement about the limit, not about any fixed value of $J/t$. We also determine what a local observer sees in the ground states, in a small window placed at random: either a ferromagnet or an antiferromagnet, with probabilities equal to the volume fractions of the 1990 state. Figure~\ref{fig:fraction} compares this with what was known before.

\begin{figure}[t]
\centering
\includegraphics[width=0.97\textwidth]{fig_fraction.pdf}
\caption{The part of the crystal that is ferromagnetic, in the limit of Theorem~\ref{thm:strong}. (a) Our earlier theorem \cite[Theorem 1.2]{I} leaves the gray wedge open, and it holds only for densities below $0.79$ on this scale. The dashed line belongs to the variational state of Emery, Kivelson and Lin \cite{EKL}. (b) Theorem~\ref{thm:strong}: the fraction is equal to the density on this scale. The open circle marks the end of the range of densities in the theorem. The small crystal is schematic. The theorem does not say that the holes form one connected region. Figure~\ref{fig:tangent} shows the energy.}
\label{fig:fraction}
\end{figure}

\subsection{The physical picture}\label{sec:picture}
We set $t=1$ and $J=4/U$. Two energies compete. A hole approaches its minimum kinetic energy $-4$ only where the surrounding spins are nearly parallel, since otherwise its motion disturbs the spins. In a N\'eel background, for example, the band of a hole ends at $-2\sqrt3\approx-3.46$ if one leaves out closed loops, as in the approximation of Brinkman and Rice \cite{BR}. The exact band has a tail that reaches $-4$, but there the hole has to align the spins around it. For small $J$, the loss of about $0.5$ without such an alignment is much larger than all energies of order $J^{1/2}$. In a fully polarized region with $\rho$ holes per site, the holes form a spinless Fermi gas. We call such a region with its holes the \emph{metal}. If $\rho$ is small, the kinetic energy per site, measured from $-4$ for each hole, is $2\pi\rho^2$. But parallel spins form no singlets, and therefore the metal loses the exchange energy $aJ$ per site, where $-aJ$ is the energy per site of the antiferromagnet. Numerically $a=2B\approx1.169$ \cite{Sandvik}. This is the usual value $0.669$ of $-\sum\Sb_x\cdot\Sb_y$ per site, plus $\frac14$ for each of the two bonds per site, because we write the exchange energy with projections onto singlets. Together, the energy for each hole is
\[
 2\pi\rho+\frac{aJ}\rho .
\]
This is smallest if $2\pi\rho^2=aJ$. The left side of this equation is also the pressure of the Fermi gas, which means that the pressure of the holes balances the exchange energy. The best density and the energy for each hole are
\begin{equation}\label{eq:balance}
 \rho=\rho_*J^{1/2},\quad\rho_*=\Big(\frac a{2\pi}\Big)^{1/2}\approx0.431,\qquad\text{and}\qquad\kappa_2J^{1/2},\quad\kappa_2=4\pi\rho_*\approx5.42 .
\end{equation}
The index of $\kappa_2$ stands for the dimension. Half of this energy is kinetic, and the other half is lost exchange energy. If the crystal has fewer holes than $\rho_*J^{1/2}$ per site, then the metal fills only a part of it. This is the common tangent in Figure~\ref{fig:tangent}, and with $a=2B$ it is \eqref{eq:ekl}.

\begin{figure}[t]
\centering
\includegraphics[width=0.86\textwidth]{fig_energy.pdf}
\caption{Why the crystal separates. The energy per site is measured from the undoped antiferromagnet, with $4$ added for each hole, and divided by $J$, and $c$ is the hole density divided by $J^{1/2}$. Blue: the whole crystal is polarized. Green: the tangent through the antiferromagnet. It lies below the blue curve by $2\pi(c-\rho_*)^2$. The arrow shows this gain for the density of the crystal in Figure~\ref{fig:fraction}. At $c=\rho_*$ the height is $2a$: one half is the motion of the holes, the other half is the lost exchange energy. Theorem~\ref{thm:strong} shows that, to leading order, no state lies below the green line.}
\label{fig:tangent}
\end{figure}

In the original units, the metal has $0.86\,(t/U)^{1/2}$ holes per site (about $0.086$ at $U=100\,t$), and the energy per hole measured from $-4t$ is $10.8\,t\,(t/U)^{1/2}$. Both values are asymptotic; we have no error estimate at a fixed $U$.

A single hole can also make its own ferromagnetic disk, the Nagaoka polaron. White and Affleck \cite{WA} found that this costs $9.20\,J^{1/2}$, and the formula $2j_{0,1}(\pi a)^{1/2}J^{1/2}\approx9.22\,J^{1/2}$, with $j_{0,1}$ the first zero of the Bessel function $J_0$, is proved in \cite{G}. Hence a gas of separate polarons has a higher energy than the state with two phases, by about $3.8\,J^{1/2}$ for each hole. The reason is the kinetic energy: at the same area per hole, a hole in a disk of its own has $2.9$ times the kinetic energy of a hole in a Fermi sea.

A more complicated state could have a lower energy, for two reasons. First, the spins of the metal may turn slowly in space. If the directions along a loop enclose a solid angle, then a hole that moves around the loop collects a Berry phase, as in a magnetic field, and on a lattice a magnetic field can lower the kinetic energy of fermions, for example in a half-filled band \cite{LiebFlux}. For a dilute gas it is not known in general whether this can happen to leading order in the density. Second, the spins may be entangled, and they may react to a nearby hole. We show that neither of the two helps, to leading order.

\subsection{Main results}\label{sec:strong}
Let $\Lambda=(\Z/L\Z)^2$ with $L\ge4$ even, and $N=L^2$. The Hubbard model on $\Lambda$ is
\[
 H=V_{\rm hop}+\frac U2\sum_{x}(n_x-1)^2,\qquad V_{\rm hop}=-\sum_{\langle x,y\rangle,\sigma}\big(c^\dagger_{x\sigma}c_{y\sigma}+c^\dagger_{y\sigma}c_{x\sigma}\big).
\]
$E_h$ is its lowest energy with $N-h$ electrons, so that $h$ is the number of holes. Let $\Pi$ be the projection onto the states with no doubly occupied site. On its range, with $h$ holes, let
\[
 K=\Pi V_{\rm hop}\Pi+4h,\qquad H_{tJ}=\Pi V_{\rm hop}\Pi-J\sum_{\langle x,y\rangle}P_{xy},\qquad J=\frac4U ,
\]
where $P_{xy}=\frac14n_xn_y-\Sb_x\cdot\Sb_y$ is the projection onto the singlet of the spins at $x$ and $y$, and zero if one of the sites is empty. $F_h$ is the lowest energy of $H_{tJ}$ with $h$ holes. The operator $K\ge0$ is the kinetic energy of the holes, measured from the bottom of their band.

\emph{Infinite repulsion.} We begin with $J=0$. If all spins are parallel, the holes are free spinless fermions, and in the thermodynamic limit at low density $\rho$ their lowest kinetic energy per site is $2\pi\rho^2$ to leading order. Let $e_\infty(\rho)$ be the lower limit, as $L\to\infty$ and $h/N\to\rho$, of the smallest value of $\langle K\rangle/N$ over all states with $h$ holes.

\begin{theorem}\label{thm:infinite}
For $d=2$, $\displaystyle\lim_{\rho\to0}\rho^{-2}e_\infty(\rho)=2\pi$.
\end{theorem}

Thus a dilute gas of holes gains nothing, to leading order in the density, from any spin arrangement, classical or entangled, although the theorem does not say that the ground state is polarized. The order of limits also matters. If the number of holes is fixed, the result can be different: for two holes on a large square torus the ground states are not polarized, and they gain a fixed fraction of the kinetic energy \cite{DW,Misaki}.

\emph{Strong repulsion.} Now let $J>0$. The natural unit of length is
\[
 R=J^{-1/4} ,
\]
because by \eqref{eq:balance} the holes in the metal have a mean distance of $\rho_*^{-1/2}R\approx1.5\,R$. Let $a$ be the limit of $-F_0/(JN)$ as $L\to\infty$. With \eqref{eq:balance}, the energy for each hole is $\kappa_2R^{-2}$. The doping energies are
\[
 X_h=E_h-E_0-h\Big(\frac U2-4\Big)\qquad\text{and}\qquad Y_h=F_h-F_0+4h .
\]
In the usual form of the Hubbard model, with the repulsion $U\sum_xn_{x\uparrow}n_{x\downarrow}$, the energy changes by $-4h+X_h$ if $h$ electrons are taken out. We consider limits
\begin{equation}\label{eq:limit}
 R\to\infty,\qquad L/R\to\infty,\qquad \frac hN\,R^2\to c ,
\end{equation}
and translation-averaged local spin limits of ground states, that is, limits along subsequences of the expectations of all local spin observables after averaging over the translations of the torus. We write $\omega_{\rm sat}$ for a translation invariant state of spins $\frac12$ on $\Z^2$ that is supported on the totally symmetric spin states in every finite window, and $\omega_{\rm AF}$ for one that has the minimal Heisenberg energy density. In words, we look at the spins in a finite window at a random place. Here $\omega_{\rm sat}$ is a ferromagnet, or a mixture of ferromagnets with different directions, and $\omega_{\rm AF}$ is an undoped antiferromagnet. We do not assume that such states are unique.

\begin{theorem}\label{thm:strong}
Let $d=2$ and $0<c<\rho_*$. In the limit \eqref{eq:limit}
\[
 \frac{R^2X_h}h\to\kappa_2,\qquad\frac{R^2Y_h}h\to\kappa_2 ,
\]
and every translation-averaged local spin limit of ground states of $H$ or $H_{tJ}$ is of the form
\[
 \frac c{\rho_*}\,\omega_{\rm sat}+\Big(1-\frac c{\rho_*}\Big)\omega_{\rm AF}
\]
with two states of this kind, which may depend on the limit.
\end{theorem}

The same statements hold if we first let $L\to\infty$ at a fixed hole density and a fixed $U$, and then $R\to\infty$ with the scaled density tending to $c$. This follows by taking diagonal sequences, as in \cite{G}, and establishes Conjecture 9.1 of \cite{G} for $d=2$ and all $0<c<\rho_*$. The Hubbard and $t$-$J$ models differ by terms of order $J$ per hole (such as three-site hopping); at large $U$ their doping energies differ by at most $CU^{-2/3}$ per hole \cite[Theorem 1.2]{G}, which is negligible compared with $R^{-2}$. For $\rho_*\le c<1$ the same proof gives $R^2X_h/h\to2\pi c+a/c$, the value of the fully polarized state. The condition $c<1$ comes only from the results of \cite{G} that we use.

\subsection{What the theorems do not say}\label{sec:limits}
Theorem~\ref{thm:strong} concerns energies to leading order and local spin observables.
\begin{itemize}[leftmargin=1.4em]
\item It does not say that the ferromagnetic part is one connected region, or how large its pieces are. Many separate regions are not excluded, and a local observer cannot see the difference.
\item It is a statement about the limit $U\to\infty$ at hole densities of order $U^{-1/2}$, and says nothing about any fixed value of $J/t$. Even at $J/t=0.01$, the length scale $R$ is only about three lattice spacings, so the theorem neither confirms nor contradicts numerical work at such couplings. Long-range Coulomb forces are not included.
\item The word metal is only a name. We do not prove that the ferromagnetic part conducts, and we do not use or prove that $\omega_{\rm AF}$ has long-range order.
\end{itemize}

\subsection{Fermions in a turning spin background}\label{sec:texture}
We now describe the inequality behind the lower bounds. Suppose that a hole moves in a background of spins with the direction $\boldsymbol n(x)$, which changes slowly with $x$. Its wave function is $\chi(x)f(x)$, where the unit vector $\chi(x)\in\C^2$ is a spinor in the direction $\boldsymbol n(x)$. If the background is rigid, the kinetic energy is
\begin{equation}\label{eq:rigid}
 \int\abs{\nabla(\chi f)}^2=\int\abs{(\nabla+iA)f}^2+W\abs f^2 .
\end{equation}
Here $A$ is the Berry connection, and $W$ is the cost of turning the spins. To define them for a general texture, let $\Omega\subset\R^2$ be open with finite area, let $\chi:\Omega\to\C^2$ be smooth with $\abs{\chi(x)}=1$, and let
\[
 A=-i\ip\chi{\nabla\chi},\qquad W=\abs{\nabla\chi}^2-\abs{\ip\chi{\nabla\chi}}^2=\tfrac14\abs{\nabla\boldsymbol n}^2,\qquad\boldsymbol n=\ip\chi{\boldsymbol\sigma\chi} ,
\]
where $\boldsymbol\sigma$ is the vector of the Pauli matrices. The function $W$ is the squared norm of the part of $\nabla\chi$ that is perpendicular to $\chi$. A change of the phase of $\chi$ alone does not contribute to it. In a flat spiral with the wave vector $K$, for example, the directions $\boldsymbol n(x)$ lie in a plane, $W=\frac14\abs K^2$, and $A=0$ for a suitable choice of the phase of $\chi$. Such a texture only costs energy. (On a torus with few holes this is different, because there $\chi$ has to be periodic.) If the directions do not lie in a plane, then $A$ can act like a magnetic field, and this could be an advantage.

In the Hubbard model the background is not rigid. The spins next to the hole react, and this makes the turning cheaper. We show in Sections~\ref{sec:flips} and \ref{sec:noise} that, up to small errors, at least $\alpha_2W$ remains, with
\begin{equation}\label{eq:alpha}
 \alpha_2=\frac{1-\gamma}{1+\gamma}=\frac1{\pi-1}=0.46694\ldots,\qquad\gamma=1-\frac2\pi .
\end{equation}
The same number follows from known calculations of the spin stiffness of the polarized state with one hole \cite{Okabe,PM}. We therefore need to know whether a texture can be good for the holes if it costs only $\alpha_2W$. Let $\lambda_1\le\lambda_2\le\dots$ be the eigenvalues, or the values given by the variational principle, of $-(\nabla+iA)^2+\alpha W$ in $\Omega$ with Dirichlet boundary conditions.

\begin{theorem}\label{thm:texture}
For $\alpha\ge0.466$, every $\Omega$ and every $\chi$ as above, and every $\mu>0$,
\[
 \sum_j(\mu-\lambda_j)_+\le L_{1,2}\,\mu^{2}\abs\Omega,\qquad L_{1,2}=\frac1{8\pi} .
\]
\end{theorem}

In physical terms, fill all levels below the chemical potential $\mu$ with spinless fermions. Then $-\sum_j(\mu-\lambda_j)_+$ is the smallest value of the energy minus $\mu$ times the number of particles. For free fermions in the plane it is $-\mu^2/(8\pi)$ per unit area. The theorem says that no texture in any region leads to a lower value than the free gas, if its turning costs at least $0.466\,W$.

For $\alpha=1$ this follows from \eqref{eq:rigid} and the argument of Berezin \cite{Berezin} and Li and Yau \cite{LY}. For $\alpha=0$ it would be the magnetic version of their inequality, which is known for constant fields \cite{ELV} and for Aharonov--Bohm potentials \cite{LPS}, and open for arbitrary fields to our knowledge, see also \cite{FH}. We chose $0.466$ just below the value $0.46694$ in \eqref{eq:alpha}, which is what the lattice needs. We do not claim that it is the best constant.

\subsection{Ideas of the proof}\label{sec:ideas}
Two papers prepare this one. In \cite{I} we proved Theorem~\ref{thm:infinite} up to the factor $0.929$, and the energy in Theorem~\ref{thm:strong} up to $3.6$ percent. In \cite{II} we proved the analogous theorems for the cubic lattice. In the plane two steps of \cite{II} fail. The ideas (3) and (4) below replace them.
\begin{enumerate}[leftmargin=1.9em,label=(\arabic*)]
\item \emph{Holes as spinless fermions} (Section~\ref{sec:labels}). We divide the lattice into cells of side $l$, much larger than $1$ and much smaller than the distance between the holes. The spins of a cell form a large quantum top. We resolve their state into states with a direction $\chi_D$ and a set $B_D$ of flipped spins. For given labels the wave function is an antisymmetric function of the positions of the holes. This means that the holes are spinless fermions in a background that is fixed for each label.
\item \emph{The cost of a turning background} (Section~\ref{sec:flips}). A flipped spin next to a hole disturbs its motion like a dipole. The dipole moves with the hole. The energy of this motion is what remains of $W$, and it gives the number $\alpha_2$.
\item \emph{Time reversal} (Section~\ref{sec:pair}). Every orbital $\chi f$ has a time-reversed partner with the opposite spin and the same kinetic energy. We take the projection onto the occupied orbitals minus the projection onto their partners, and the same difference for the empty orbitals of the form $\chi f$. The two operators are orthogonal to each other, and their sum is the function $\boldsymbol n(x)\cdot\boldsymbol\sigma$. A function of the position alone depends, in momentum space, only on the difference $K$ of two momenta. This leads to a lower bound of the form
\[
 \text{energy}-\text{free value}\ \ge\ \int\tr\abs{\widehat{\boldsymbol n\cdot\boldsymbol\sigma}(K)}^2\,\Xi(K)\,\frac{dK}{(2\pi)^2} ,
\]
with one explicit function $\Xi$ for all textures. We show $\Xi\ge0$, partly with a computer. In words, a texture with Fourier weight at $K$ mixes the momenta $p$ and $p+K$. Then the filled orbitals cannot be just the states inside the Fermi sea, and this costs more than the holes save by the reaction of the spins.
\item \emph{False rotations cancel} (Section~\ref{sec:noise}). The direction of a cell is uncertain by an angle of about $1/l$. If every wall between two cells counted this as a true rotation, this would cost about $l^{-4}$ for each hole. That exceeds the Fermi energy, because $l$ must be much smaller than the square root of the distance between the holes. Along a line, however, the false rotations cancel, like the errors of the marks on a ruler. To leading order only those of the first and the last cell remain.
\end{enumerate}

\subsection{Relation to earlier work}\label{sec:earlier}
\emph{Phase separation.} Already in 1974, Visscher \cite{Visscher} found that the ferromagnet in the simple cubic Hubbard model near half filling is unstable to phase separation. The energy \eqref{eq:ekl} and the density of the holes in it are due to Emery, Kivelson and Lin \cite{EKL}. Hellberg and Manousakis \cite{HM} quote the same boundary as $J\approx5.37\,\delta^2t$. Igoshev and others \cite{ITKAI} calculated it for the Hubbard model on the square lattice with the energy of the N\'eel state, that is, with $a=1$. Eisenberg, Berkovits, Huse and Altshuler \cite{EBHA} studied the breakdown of the polarized state by exact diagonalization and by a semiclassical calculation, which also gives the fraction $c/\rho_*$. Whether the $t$-$J$ model separates at the larger values of $J/t$ that matter for cuprates is a different question, on which numerical work disagrees \cite{HM,PL,WhSc}. In \cite{G} we proved that the local spin limits are mixtures of a ferromagnet and an antiferromagnet, with unknown fractions. For the Falicov--Kimball model, in which one spin species does not move, Freericks, Lieb and Ueltschi \cite{FLU} proved segregation at a fixed large repulsion.

\emph{Infinite repulsion.} For one hole the ferromagnetic state is optimal by Nagaoka's theorem \cite{Nagaoka}. At every fixed limiting density in $[0.239986,1)$ the polarized states are not ground states on sufficiently large tori \cite{Eriksson}. Numerical calculations support a polarized ground state at lower densities \cite{BS,CMBB,LYBWK}. Theorem~\ref{thm:infinite} limits what any other state can gain at low density. For which densities some ground state has a spin proportional to the volume is Problem~2 in Lieb's review \cite{LiebReview}, and it stays open.

\subsection{Organization and conventions}\label{sec:conventions}
In Section~\ref{sec:main} we state a general lower bound for the kinetic energy and derive Theorems~\ref{thm:infinite} and \ref{thm:strong} from it. Sections~\ref{sec:labels} to \ref{sec:noise} explain the ideas (1) to (4), and Section~\ref{sec:pair} contains the proof of Theorem~\ref{thm:texture}. Section~\ref{sec:proof} describes the proof of the lower bound, and Appendix~\ref{app:proof} contains it. The other appendices contain the parts of the proof that a reader can skip at first reading. A short way through the paper is Section~\ref{sec:main}, the first paragraphs of Sections~\ref{sec:labels} and \ref{sec:flips}, and Sections~\ref{sec:reversal}, \ref{sec:telescope} and \ref{sec:proof}.

We use results of our earlier papers: from \cite{I} the representation of the states, Lemmas 2.1 and 3.1 to 3.5, Propositions 4.1 and 4.2, and parts of Sections 7 and 8, and from \cite{G} the comparison between the two models and the properties of local spin limits. What is taken over from \cite{II} is proved again here.

From Section~\ref{sec:flips} on, $\delta$ is a small parameter and not the hole density. $C,c>0$ are universal constants that may change from line to line. Constants with a parameter as index, like $C_b$, may also depend on this parameter. The number $c$ in \eqref{eq:limit} is an exception. As in \cite{I}, distances of sites are measured in the maximum norm. Inner products are linear in the second variable. In sums of projections $P_{pq}$ onto singlets the terms with $p=q$ are left out. $A_-\ge0$ is the negative part of a self-adjoint operator $A$. Lattice differences are written with $\nabla$, for example $\nabla f(x)=f(x+e_a)-f(x)$ on the bond between $x$ and $x+e_a$.

\section{Proof of the main results from one lower bound}\label{sec:main}

Both theorems on the Hubbard model follow from one lower bound for the kinetic energy. It says that a dilute gas of holes in a set $\Omega$ of sites, in any spin state, costs at least as much as a gas of free spinless fermions in a large box with the same number of sites, up to small errors. The set can be chosen freely, but there is a penalty for holes outside of it. Let $p_x$ be the projection onto the event that there is a hole at $x$. We think of $\varepsilon$ as the inverse distance between the holes.

\begin{theorem}\label{thm:general}
For all $M_0\ge1$ and $0<\zeta<1$ there are $\varepsilon_0>0$, $C_1$ and $Q_0$ such that the following holds for all $0<\varepsilon\le\varepsilon_0$, $L\ge C_1/\varepsilon$, $0<\mu\le M_0\varepsilon^2$ and every $\Omega\subset\Lambda$. Every state with $h\ge1$ holes satisfies
\[
 \langle K\rangle+Q_0\varepsilon^2\sum_{x\notin\Omega}\langle p_x\rangle\ \ge\ (\mu-\zeta\varepsilon^2)\,h-(1+\zeta)L_{1,2}\,\mu^{2}\abs\Omega .
\]
\end{theorem}

The numbers $\zeta$ and $\varepsilon$ are small, and $\mu$ is a chemical potential that we can choose. Without the errors the right side is $\mu h-\mu^2\abs\Omega/(8\pi)$. Its largest value over $\mu$ is
\begin{equation}\label{eq:legendre}
 \max_\mu\Big(\mu h-\frac{\mu^2\abs\Omega}{8\pi}\Big)=2\pi\,\frac{h^2}{\abs\Omega}\qquad\text{at }\mu=4\pi\,\frac h{\abs\Omega} ,
\end{equation}
the energy of $h$ free spinless fermions on the area $\abs\Omega$. The proof of Theorem~\ref{thm:general} is described in Section~\ref{sec:proof} and given in Appendix~\ref{app:proof}. It uses nothing from this section.

\begin{proof}[Proof of Theorem~\ref{thm:infinite}]
The upper bound is the energy of free spinless fermions. For the lower bound we take $\varepsilon=\rho^{1/2}$, $\Omega=\Lambda$, $\mu=4\pi\rho$ and $M_0=4\pi$ in Theorem~\ref{thm:general}. By \eqref{eq:legendre}
\[
 e_\infty(\rho)\ge2\pi\rho^2-C\zeta\rho^2
\]
for small $\rho$. Since $\zeta$ is arbitrary, the theorem follows.
\end{proof}

For Theorem~\ref{thm:strong} the idea is as follows. The exchange energy tells us where the spins are antiferromagnetic. Only few holes can be there, because next to a mobile hole there are almost no singlets. Hence almost all holes live in the rest, a set $\Omega$ that contains a fraction $p$ of the sites, and the exchange energy of this set is lost. If we measure energies in units of $NJ$, the holes cost at least $2\pi c^2/p$ by \eqref{eq:legendre}, and the lost exchange energy is $ap$. The sum is smallest at $p=c/\rho_*$.

To make this precise, we need three facts from \cite{G}, in the form in which they are stated in \cite[Section 8]{I}. They hold along the limit \eqref{eq:limit} for every $c\in(0,1)$. For a state $\psi$ of the projected model let $-F_0/J-\sum_{\langle x,y\rangle}\langle P_{xy}\rangle$ be the number of singlets that are missing in comparison with the undoped ground state.
\begin{enumerate}[label=(G\arabic*),leftmargin=3em]
\item A ground state of $H$ or $H_{tJ}$ has the same translation-averaged local spin limits as an ensemble of states $\psi_s$ of the projected model with $h$ holes. It arises as follows. For $H$ we first pass to the projected model by a local rotation \cite[Lemma 4.1]{G}. Then we divide the lattice into blocks that are large, but much smaller than $R$, and measure the density of singlets in every block. This is a weak measurement, with an error that is small but not too small, so that it changes the energy only by $o(NJ)$ and the local spin averages by $o(1)$. The index $s:\Lambda\to\R$ is the result, which we call a reading, $\psi_s$ is the state after it, $\E$ is the average over the readings, and
\[
 \E\big[\langle K\rangle_s+JD_s\big]\le Y_h+o(NJ) .
\]
Here $D_s$ is the number of missing singlets in the state $\psi_s$.
\item With $s_+=\max(s,0)$ we have $s_+\le a+o(1)$ uniformly. Holes avoid the singlets, and missing singlets are counted by the readings:
\[
 \E\sum_xs_+(x)\langle p_x\rangle_s=o(h),\qquad\E D_s\ge\E\sum_x\big(a-s_+(x)\big)-o(N) .
\]
\item Along a subsequence let $1-p$ be the limit of $\frac1{aN}\E\sum_xs_+(x)$. If $0<p<1$, then every translation-averaged local spin limit of the ground states along a further subsequence is of the form $p\,\omega_{\rm sat}+(1-p)\,\omega_{\rm AF}$.
\end{enumerate}
The theorem on local spin limits in \cite{G} is stated for small $c$. But its proof in \cite[Section 8]{G} is written for all $0<c<1$, and it uses that $c$ is small in one place only, to show that $p<1$ \cite[Lemma 8.2]{G}. Here $p<1$ follows from the energies.

\begin{proof}[Proof of Theorem~\ref{thm:strong}]
We have $a\le2$, because the torus has $2N$ bonds and $P_{xy}\le1$, and so $\rho_*<1$. The upper bound $\limsup R^2Y_h/h\le\kappa_2$ comes from the separated state, and $\abs{X_h-Y_h}=o(hR^{-2})$ by \cite[Theorem 1.2]{G}. Both are shown in \cite[Section 8]{I}.

\emph{The set of the holes.} We fix $m>0$, $0<\zeta<1$ and $0<\eta_1<a$. For a reading $s$ let
\[
 \Omega_s=\{x:s_+(x)<\eta_1\} .
\]
We apply Theorem~\ref{thm:general} to $\psi_s$ and $\Omega_s$, with $\varepsilon=R^{-1}$, $\mu=mR^{-2}$ and $M_0\ge\max(1,m)$. Then we let $R\to\infty$. Since $\one(x\notin\Omega_s)\le s_+(x)/\eta_1$, the penalty for holes outside $\Omega_s$ is $o(hR^{-2})$ in the average over $s$, by (G2). The sum of $s_+$ is at most $(a+o(1))(N-\abs{\Omega_s})+\eta_1\abs{\Omega_s}$, so in the average
\[
 \E\abs{\Omega_s}\le\Big(\frac{p\,a}{a-\eta_1}+o(1)\Big)N .
\]

\emph{The kinetic energy.} We have $NJ=NR^{-4}$ and $h/(NR^{-2})\to c$. Therefore Theorem~\ref{thm:general} gives
\[
 \liminf\frac{\E\langle K\rangle_s}{NJ}\ge(m-\zeta)c-(1+\zeta)L_{1,2}\,m^2\,\frac{p\,a}{a-\eta_1} .
\]
Now we let $\zeta\to0$ and $\eta_1\to0$, for every fixed $m$. If $p=0$, the right side is then $mc$, which is not bounded in $m$, but the left side does not depend on $m$, and it is bounded by (G1), because $D_s\ge0$ and $Y_h\le ChR^{-2}$. Hence $p>0$. By \eqref{eq:legendre} the maximum over $m$ is $2\pi c^2/p$.

\emph{The sum.} By (G2) we have $\liminf\E D_s/N\ge ap$. We add this to the kinetic energy, use (G1) and divide by $c$. This gives
\begin{equation}\label{eq:sumofcosts}
 \liminf\frac{R^2Y_h}h\ge\frac{2\pi c}p+\frac{ap}c=\kappa_2\,\frac{q^{-1}+q}2,\qquad q=\frac{p\rho_*}c .
\end{equation}
The right side has its only minimum at $q=1$, with the value $\kappa_2$. This proves the convergence of the energies. It also shows that $q=1$ along every subsequence, that is, $p=c/\rho_*<1$, and the last claim follows from (G3).
\end{proof}

If $\rho_*\le c<1$, then the right side of \eqref{eq:sumofcosts} is smallest at the largest possible value $p=1$, where it is $2\pi c+a/c$. The fully polarized state has this energy: its holes have the kinetic energy $2\pi cR^{-2}$ each, and the lost exchange energy is $(a/c)R^{-2}$ for each hole. This is the remark after Theorem~\ref{thm:strong}.

It remains to prove Theorem~\ref{thm:general}. A state may contain any superposition of spin arrangements, on all scales. In the next sections we resolve it into textures, find out what a texture costs, and show that no texture is good for the holes.

\section{Holes as spinless fermions in a spin background}\label{sec:labels}

In this section we make the idea (1) precise. When a hole hops, it moves a spin. This entangles the holes with the spins, and at first sight there is no spin background. But if we cut the lattice into cells and give each cell a direction and a set of flipped spins, then almost all hops leave these labels unchanged.

\subsection{Hops of a hole}
We use Sections 2 to 4 of \cite{I} and repeat the definitions. A state with $h$ holes is given by an antisymmetric function $f$ on $\Lambda^h$ whose value $f(X)$ is a spin state on $\Lambda\setminus X$, with values in an auxiliary space $\cR$, and with $\sum_X\norm{f(X)}^2=1$. The space $\cR$ allows mixed states. In addition to the usual signs from the order of the fermions, the function $f$ contains a sign $-1$ for every hole on one of the two sublattices \cite[Appendix B]{G}. Here we use that $L$ is even. We fix the position $i$ of one hole in the list and write $X=(\hat X;x)$. Here $x$ is the place of this hole, and $\hat X$ is the list of the others. Then
\[
 k=\langle K\rangle=\sum_i\mathcal K_i ,
\]
where $\mathcal K_i$ is the sum over $\hat X$ and over the bonds $\langle x,y\rangle$ of $\norm{f(\hat X;y)-U_{yx}f(\hat X;x)}^2$, and $U_{yx}$ moves the spin at $y$ to $x$. If $y\in\hat X$, the term is $\norm{f(\hat X;x)}^2$, and similarly if $x\in\hat X$.

If all spins are parallel, $U_{yx}$ does nothing, and $\mathcal K_i$ is the kinetic energy of a free particle. In general it is small only if the spin state hardly changes when the hole hops and carries a spin back.

\subsection{Directions and flipped spins}
\begin{figure}[t]
\centering
\includegraphics[width=0.9\textwidth]{fig_mechanism.pdf}
\caption{(a) The labels of two neighboring cells. Each cell $D$ has a direction $\chi_D$, and some of its spins are flipped (orange). The circle is a hole. The dashed box is enlarged in (b). (b) A hole beside a flipped spin. The hole is on one of the two sides, not on both. Its amplitudes on the two sides have the mean $m$ and the difference $d$. Section~\ref{sec:flips} shows what they cost. (c) The side $l$ of the cells lies between $R^{1/3}$ and $R^{1/2}$, if the holes have a distance of order $R$. Section~\ref{sec:proof} explains the two limits.}
\label{fig:mechanism}
\end{figure}
The torus is divided into boxes $D$, the \emph{cells}, with sides between $l$ and $2l$, by a partition of each coordinate circle into intervals. We assume $L\ge Cl$ whenever cells are used. We average over the translations of the partition. For a unit vector $\chi\in\C^2$ let
\begin{equation}\label{eq:perp}
 \chi^\perp=\overline{\epsilon\chi},\qquad\epsilon=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\end{equation}
This is a unit vector orthogonal to $\chi$, the spinor of the opposite direction. For unit vectors $\chi,\chi'$ we have
\begin{equation}\label{eq:perprules}
 \ip{\chi^\perp}{\chi'^\perp}=\ip{\chi'}\chi,\qquad\ip{\chi'^\perp}\chi=-\ip{\chi^\perp}{\chi'}=\chi^{\mathsf T}\epsilon\chi' .
\end{equation}

A label $\omega=(\chi_D,B_D)_D$ consists of unit vectors $\chi_D\in\C^2$ modulo phases and sets $B_D\subset D$. The vector $\chi_D$ is the direction of the cell, and the sites of $B_D$ carry the flipped spins. The direction alone is not enough, because the total spin of a cell can be smaller than its largest value. The flipped spins record by how much. For a set $A$ of $n$ spins, $\abs B=\nu\le\frac n2$ and $j=\frac n2-\nu$ let $\chi_B$ be the product vector with $\chi^\perp$ at the sites of $B$ and $\chi$ elsewhere, let $P_j$ be the projection onto total spin $j$, and
\[
 b_{\chi,B}=(2j+1)^{1/2}P_j\chi_B .
\]
For $B=\varnothing$ these are the coherent states of the total spin $\frac n2$, multiplied by $(n+1)^{1/2}$. The vectors $b_{\chi,B}$ for all $\chi$ and $B$ resolve the identity \cite[Lemma 3.1]{I}, and therefore we can expand every state in them. We define
\[
 f_\omega(X)=\Big\langle\bigotimes_Db_{\chi_D,B_D},f(X)\Big\rangle\in\cR
\]
if $B_D\subset D\setminus X$ and $\abs{B_D}\le\frac12\abs{D\setminus X}$ for all $D$, and $f_\omega(X)=0$ otherwise. Here a measurable choice of the phases of $\chi_D$ is fixed. We have
\[
 \int\norm{f_\omega(X)}^2\dd\omega=\norm{f(X)}^2 ,
\]
where $\dd\omega$ stands for the sum over all sets $B_D$ and for the integral over all directions $\chi_D$, with the invariant probability measure $\dd\chi_D$. The function $f_\omega$ is antisymmetric with values in the fixed space $\cR$. This is the point of the construction: \emph{for each label, $f_\omega$ is a wave function of spinless fermions.} Its one-particle density matrix is at most $\norm{f_\omega}^2=\sum_X\norm{f_\omega(X)}^2$.

\subsection{Hops inside a cell}\label{sec:incell}
If a hole hops inside a cell from $x$ to $y$, then the spin at $y$ moves to $x$. The operator $U_{yx}$ only renames a site, and $P_j$ commutes with permutations of the sites. Therefore the direction does not change, and the set $B$ stays as it is if $y\notin B$, and becomes $B-y+x$ if $y\in B$. We write $B+y$ and $B-y$ for $B\cup\{y\}$ and $B\setminus\{y\}$. For fixed $\hat X$ and fixed labels of the other cells, the contribution of the bonds inside $D$ to $\mathcal K_i$ is exactly
\begin{equation}\label{eq:incell}
 \int\sum_{\langle x,y\rangle\subset D}\Big[\sum_{B\not\ni x,y}\norm{f_B(y)-f_B(x)}^2+\sum_{B\not\ni x,y}\norm{f_{B+y}(x)-f_{B+x}(y)}^2\Big]\dd\chi_D ,
\end{equation}
where $f_B(x)$ stands for $f_\omega(\hat X;x)$, see also \cite[Section 6]{II}. The first sum contains the hops on free bonds, that is, on bonds with no flipped spin at their ends. In the second sum the hole changes places with a flipped spin.

Inside a cell, a hole therefore moves as a free particle, except at the flipped spins. Between two cells $D,D'$ the amplitude gets the factor $\ip{\chi_D}{\chi_{D'}}$, up to errors that we discuss in Section~\ref{sec:noise}. The phases of these factors are the Berry connection of the texture. It remains to find the cost of the turning, that is, the term $W$. It hides in the second sum of \eqref{eq:incell}.

\section{The cost of a turning background}\label{sec:flips}

If neighboring cells have different directions, then the state must contain flipped spins next to the holes, because spins near a mobile hole form almost no singlets. Figure~\ref{fig:cells}(b) in Section~\ref{sec:jump} shows the reason: the amplitude for a flipped spin jumps at the wall between two cells and has to come back inside the cells. We show here what the flipped spins cost. The hole can take a flipped spin along, by walking around it and changing places with it, again and again. If its amplitude were the same on both sides of the flipped spin, the cost of this would be the full $W$ of a rigid background. But the amplitude can be different on the two sides, like the field of a dipole. The best compromise between the energy of the dipole and the energy of the hops gives the factor $\alpha_2=1/(\pi-1)$.

\subsection{The energy of a dipole}
Let $a_0(x)=\int\frac{1-\cos p\cdot x}{4-2\cos p_1-2\cos p_2}\dd p$ be the potential kernel of $\Z^2$. Here and below $\dd p$ is the measure $dp_1dp_2/(2\pi)^2$ on $(-\pi,\pi]^2$. The kernel satisfies $\sum_{a}\big(a_0(x+e_a)+a_0(x-e_a)-2a_0(x)\big)=\delta_{x,0}$, and $a_0(e_1)=\frac14$, $a_0(e_1+e_2)=\frac1\pi$, see \cite{Spitzer}. The equation at $x=e_1$ gives
\begin{equation}\label{eq:gamma}
 \gamma:=a_0(2e_1)=4a_0(e_1)-2a_0(e_1+e_2)=1-\frac2\pi .
\end{equation}
Let $\kappa_0=\frac{1-\gamma}{2\gamma}$. The next lemma treats a hole that cannot enter the site $0$, because a flipped spin sits there. If its amplitude is different on opposite sides of this site, then it has a dipole field around it.

\begin{lemma}\label{lem:dipole}
For functions $u$ on $\Z^2\setminus\{0\}$ with finite support
\[
 \sum_{\langle x,y\rangle,\ x,y\ne0}\norm{u(x)-u(y)}^2\ge\kappa_0\sum_{a=1}^2\norm{u(e_a)-u(-e_a)}^2 .
\]
\end{lemma}
\begin{proof}
As in \cite[Lemma 6.1]{II} we may assume that $u$ is odd in one coordinate $x_a$ and even in the other one, because the parts of $u$ with different parities are orthogonal for the left side, and $u(e_a)-u(-e_a)$ depends only on this part. Then $u(\pm e_b)=0$ for $b\ne a$ and $u(\pm e_a)=\pm\frac12v$. We put $u(0)=0$. The full energy of $u$ on $\Z^2$ is then the left side plus $\frac12\norm v^2$.

We compare with the field of two opposite charges at $\pm e_a$. The function $\varphi=a_0(\cdot+e_a)-a_0(\cdot-e_a)$ satisfies $-\Delta\varphi=\delta_{e_a}-\delta_{-e_a}$, and $\abs{\varphi(x)}\le C/(1+\abs x)$. Its energy is therefore
\[
 \varphi(e_a)-\varphi(-e_a)=2\gamma ,
\]
and $v$ is the inner product of the gradients of $\varphi$ and $u$. By the Cauchy--Schwarz inequality the full energy is at least $\norm v^2/(2\gamma)$, and $\frac1{2\gamma}-\frac12=\kappa_0$.
\end{proof}

In a cell there are many flipped spins, and we use the lemma for those that are far from everything else. Let $b\ge2$ be an integer. For given $\omega$ and $\hat X$ we call a site $y$ of a cell $D$ \emph{isolated from} a set $B\subset D$, if the sites of $B\setminus\{y\}$, the holes in $\hat X$ and the complement of $D$ have a distance larger than $2b$ from $y$. Let $Q(y)$ be the cube of radius $b$ around $y$. For isolated sites $y\in B$ of the same $B$ these cubes are disjoint. We also want to fill the puncture at such a site, so that afterwards the hole moves as if there were no flipped spin. This is done by the map $M$ in the next lemma. The proof is in Appendix~\ref{app:walls}.

\begin{lemma}\label{lem:isolated}
Let $0<\delta<\frac18$ and $b\ge C\delta^{-1}$. For fixed $\omega$ and $\hat X$ let $u$ be a function on $\Lambda$ that vanishes on the sets $B_D$. Let $Mu$ be the function that is equal to the discrete harmonic extension of $u|_{\partial Q(y)}$ in every cube $Q(y)$ with $y\in B_D$ isolated from $B_D$, also at $y$, and equal to $u$ elsewhere. Then
\[
 \sum_{\rm free}\norm{\nabla u}^2\ge(1-\delta)\sum_{{\rm free}^*}\norm{\nabla Mu}^2+(1-\delta)\kappa_0\sum_{y}\sum_a\norm{u(y+e_a)-u(y-e_a)}^2 .
\]
Here $\sum_{\rm free}$ runs over the bonds inside the cells with no end in the sets $B_D$, ${\rm free}^*$ contains in addition the bonds at the isolated sites $y$, and the last sum runs over the isolated $y\in B_D$ in all cells. Moreover, for every such $y$,
\begin{equation}\label{eq:Mdiff}
 \sum_{Q(y)}\norm{Mu-u}^2\le Cb^{-2}\sum_{Q(y)}\norm{u}^2+C_b\sum_{{\rm free\ in\ }Q(y)}\norm{\nabla u}^2 .
\end{equation}
\end{lemma}

\subsection{Hops onto flipped spins}
Now we let the hole change places with a flipped spin. Fix $\hat X$, the direction $\chi=\chi_D$ of a cell, the labels of the other cells, and a set $B\subset D$. For $y\notin B$ that is isolated from $B$ and a direction $e_a$ let
\begin{equation}\label{eq:m}
 m^a_B(y)=\tfrac12\big(f_{B+y}(y+e_a)+f_{B+y}(y-e_a)\big),\qquad d^a_B(y)=f_{B+y}(y+e_a)-f_{B+y}(y-e_a) .
\end{equation}
Here there is an additional flipped spin at $y$, the hole is next to it, and $m^a_B$ and $d^a_B$ are the mean of its amplitudes on the two sides and their difference. If $y$ and $y'=y+e_a$ are both outside of $B$ and isolated from $B$, the hop between $y$ and $y'$ in the second sum of \eqref{eq:incell} is
\[
 \norm{f_{B+y'}(y)-f_{B+y}(y')}^2=\big\lVert m^a_B(y')-m^a_B(y)-\tfrac12\big(d^a_B(y)+d^a_B(y')\big)\big\rVert^2 .
\]
If the mean $m^a_B$ changes from $y$ to $y'$, the hop can be free only if the differences $d^a_B$ are not zero. But these cost the energy of a dipole. The best compromise follows from the inequality
\[
 \kappa_0\norm v^2+\norm{u-v}^2\ge\frac{\kappa_0}{1+\kappa_0}\norm u^2,\qquad\frac{\kappa_0}{1+\kappa_0}=\frac{1-\gamma}{1+\gamma}=\alpha_2 ,
\]
for $u,v$ in a Hilbert space. We use it with $v=\frac12(d^a_B(y)+d^a_B(y'))$, so that $\norm v^2\le\frac12\norm{d^a_B(y)}^2+\frac12\norm{d^a_B(y')}^2$. Every $y$ belongs to two bonds in the direction $e_a$. Hence the last term of Lemma~\ref{lem:isolated}, for the sets $B+y$, and the second sum in \eqref{eq:incell} give together at least $(1-\delta)\alpha_2$ times
\begin{equation}\label{eq:gradm}
 G_D=\int\sum_{B\subset D}\sum_a\sum_y\norm{m^a_B(y+e_a)-m^a_B(y)}^2\dd\chi_D ,
\end{equation}
where the last sum runs over the $y$ such that $y$ and $y+e_a$ do not belong to $B$ and are isolated from $B$. We have proved the following.

\begin{proposition}\label{prop:excess}
Let $0<\delta<\frac18$ and $b\ge C\delta^{-1}$. For every $i$ the part of $\mathcal K_i$ from the bonds inside the cells is at least
\[
 (1-\delta)\sum_{\hat X}\int\sum_{{\rm free}^*}\norm{\nabla Mf_\omega(\hat X;\cdot)}^2\dd\omega+(1-\delta)\alpha_2\,G ,
\]
where $G$ is the sum of $G_D$ over $\hat X$, over the cells and over the labels of the other cells. \qed
\end{proposition}

The first term is the kinetic energy of a hole that no longer sees the isolated flips. The second term is the cost of a turning background. In Section~\ref{sec:noise} we see that, up to small errors, $G$ is at least the lattice form of $\int W\abs f^2$.

\section{No texture beats the free Fermi gas}\label{sec:pair}

In this section we prove Theorem~\ref{thm:texture} by doubling the system: to the occupied orbitals $\chi f$ we adjoin their time-reversed partners, which carry the opposite spin and the same kinetic energy. The projection onto the occupied orbitals depends on the texture in a complicated way. We subtract from it the projection onto the partners, and do the same for the empty orbitals of the form $\chi f$. Then the complication disappears, because the two differences add up to $\boldsymbol n(x)\cdot\boldsymbol\sigma$, a function of the position alone. This is why the energy can be bounded separately for each momentum transfer $K$.

For the lattice we need the same theorem with another kinetic energy $w(p)$ in place of $p^2$ (Appendix~\ref{sec:limitproof}), and therefore we prove it in a general form. The reader may always think of the case $w(p)=\abs p^2$ and $q(p)=p$ in the plane.

\subsection{The set-up}
Let $X$ be $\R^d$ or $\Z^d$, and let $\cM$ be $\R^d$ or $(-\pi,\pi]^d$, respectively, with the measure $\dd p/(2\pi)^d$. We write $\int\dd p$ for the integral with this measure. Let $q$ be a continuous map from $\cM$ to a separable Hilbert space $\cH$, for example $q(p)=p$ in $\R^2$, such that
\begin{equation}\label{eq:qw}
 q(0)=0,\qquad\norm{q(p)-q(p')}^2=w(p-p'),\qquad w(p)=\norm{q(p)}^2\le C(1+\abs p^2),
\end{equation}
where $p-p'$ is taken modulo $2\pi$ in the lattice case. In particular, $w$ is even.

Let $\Omega\subset X$ have finite measure $\abs\Omega$, and let $\chi(x)\in\C^2$, $x\in\Omega$, be measurable with $\abs{\chi(x)}=1$. Let $P=\one_\Omega\kb\chi$, which is a projection in $L^2(X;\C^2)$, and
\[
 \nn=\one_\Omega\,(2\kb\chi-1)=\one_\Omega\,\boldsymbol n\cdot\boldsymbol\sigma .
\]
The range of $P$ consists of the functions $\chi f$. Let $\Gamma\le P$ be a projection of finite rank whose range consists of functions with a rapidly decreasing Fourier transform. We think of $\Gamma$ as the projection onto the occupied orbitals. The kernels in momentum space of $P$, $\Gamma$ and so on are $2\times2$ matrices, for example
\[
 \nn(p,p')=\hat\nn(p-p')=\int_Xe^{-i(p-p')\cdot x}\nn(x)\dd x .
\]
For two self-adjoint operators $S,T$ of this kind we write
\[
 S\cdot T=S\cdot T\,(p,p')=\re\tr S(p,p')T(p',p),\qquad\abs S^2=S\cdot S .
\]
This is the real inner product of the matrices $S(p,p')$ and $T(p,p')$, and it is symmetric in $p,p'$.

\subsection{Time reversal}\label{sec:reversal}
Let $\Theta=i\sigma_y\mathcal C$, where $\mathcal C$ is the complex conjugation. This is an antiunitary operator on $L^2(X;\C^2)$ with $\Theta\boldsymbol\sigma\Theta^{-1}=-\boldsymbol\sigma$. It commutes with real multiplication operators in $x$, and with multiplication by real even functions of $p$. Hence time reversal does not change the kinetic energy. It turns the spins around, and $\Theta P\Theta^{-1}=\one_\Omega-P$. With
\[
 \Gamma'=\Theta\Gamma\Theta^{-1},\qquad Q=P-\Gamma,\qquad Q'=\Theta Q\Theta^{-1}
\]
the operators $\Gamma,Q,\Gamma',Q'$ are projections onto orthogonal subspaces, and their sum is $\one_\Omega$. They belong to the occupied orbitals, the empty orbitals of the form $\chi f$, and the partners of both. Let
\begin{equation}\label{eq:ST}
 S=\Gamma-\Gamma',\qquad T=Q-Q' .
\end{equation}
Then $S+T=\nn$, $ST=0$, $S^2=\Gamma+\Gamma'$, $T^2=Q+Q'$. The important point is that $S+T$ is a multiplication operator, so that $(S+T)(p,p')$ depends only on $p-p'$. All that we need to know about the texture is contained in $\nn$.

\subsection{The energy}
For $0\le\theta<1$ let
\begin{equation}\label{eq:Q}
 \cQ_\theta(\Gamma)=\Tr w\,\Gamma-\frac\theta8\iint w(p-p')\,S\cdot\nn\dd p\dd p' .
\end{equation}
The next lemma shows the meaning of this expression. It is the energy of the occupied orbitals if the texture costs only $\alpha W$, with $\alpha=1-\theta$.

\begin{lemma}\label{lem:continuum}
Let $X=\R^d$, $q(p)=p$, let $\Omega$ be open, $\chi$ smooth, and let the range of $\Gamma$ consist of functions $\psi=\chi f$ with $f\in C_c^\infty(\Omega)$. Then
\[
 \cQ_\theta(\Gamma)=\sum_j\int_\Omega\big(\abs{(\nabla+iA)f_j}^2+(1-\theta)W\abs{f_j}^2\big)\dd x,\qquad\psi_j=\chi f_j ,
\]
for an orthonormal basis $\psi_j$ of the range of $\Gamma$.
\end{lemma}
\begin{proof}
We have $\Tr p^2\Gamma=\sum\int\abs{\nabla\psi_j}^2$ and $\abs{\nabla(\chi f)}^2=\abs{(\nabla+iA)f}^2+W\abs f^2$. Since $\abs{p-p'}^2=p^2+p'^2-2p\cdot p'$ and $S\nn=\nn S=S^2$,
\[
 \iint\abs{p-p'}^2\,S\cdot\nn\dd p\dd p'=2\Tr p^2S^2-2\sum_a\Tr p_aSp_a\nn .
\]
By time reversal, $\Tr p^2S^2=2\Tr p^2\Gamma$ and $\Tr p_aSp_a\nn=2\Tr p_a\Gamma p_a\nn=2\Tr\Gamma p_a(2P-1)p_a$, where we used that $\nabla\psi_j$ has support in $\Omega$. Hence the integral is
\[
 8\sum_a\Tr\Gamma p_a(1-P)p_a=8\sum_j\int\sum_a\abs{(1-P)\partial_a\psi_j}^2 .
\]
Since $(1-P)\partial_a(\chi f)=f(1-P)\partial_a\chi$, this is $8\sum_j\int W\abs{f_j}^2$.
\end{proof}

The lower bound contains a free trial map $\Phi$ from momentum space to a Hilbert space, chosen later, which repairs the bound for pairs of large momenta, where the integral would otherwise diverge. Every choice for which the function $\cD$ below is positive gives a valid lower bound, and a good choice gives a good one. The map enters through the following inequality. Here the Pauli principle is used: $\Gamma$ is a projection.

\begin{lemma}\label{lem:free}
For every measurable map $\Phi$ from $\cM$ to a separable Hilbert space with $\norm{\Phi(p)}\le C(1+\abs p)$,
\[
 \iint\Big[\re\ip{\Phi(p)}{\Phi(p')}\,S\cdot T+\tfrac12\big(\norm{\Phi(p)}^2+\norm{\Phi(p')}^2\big)\abs S^2\Big]\dd p\dd p'\ge0 .
\]
\end{lemma}
\begin{proof}
As usual it is enough to consider one real function $\Phi$, and to add the inequalities for the real and imaginary parts of the coordinates in an orthonormal basis. Then the double integral is $\Tr\Phi S\Phi T+\Tr\Phi S^2\Phi$. The operator $S=\Gamma-\Gamma'$ has the absolute value $\Gamma+\Gamma'=S^2$, and $\norm T\le1$. So
\[
 \abs{\Tr\Phi S\Phi T}\le\Tr\Phi\Gamma\Phi+\Tr\Phi\Gamma'\Phi=\Tr\Phi S^2\Phi . \qedhere
\]
\end{proof}

\subsection{Pairs of momenta}
Now let $\Phi$ be a map as in Lemma~\ref{lem:free}, let $\mu>0$ and $e(p)=w(p)-\mu$, and assume that $e_-$ is integrable. For a pair $(p,p')$ we write $e=e(p)$, $e'=e(p')$, $\Phi=\Phi(p)$, $\Phi'=\Phi(p')$, and
\begin{gather}
 \cF=\tfrac12(e_-+e'_-),\qquad\cB=\tfrac\theta8\,w(p-p'),\qquad\cG=\tfrac12\norm{\Phi-\Phi'}^2,\notag\\
 \cD=\tfrac12\big(\abs e+\abs{e'}\big)-\norm\Phi^2-\norm{\Phi'}^2+\re\ip\Phi{\Phi'} .\label{eq:D}
\end{gather}
Let
\begin{equation}\label{eq:J}
 \Xi(K)=\int\beta(p,p+K)\dd p,\qquad\beta(p,p')=\frac\cF2-\frac{(2\cF+2\cB-\cG)^2}{8\cD} .
\end{equation}
Here $\cF$ and $\cD$ contain the cost of leaving the Fermi sea, $\cB$ is what the texture saves, and $\cG$ and the last three terms of $\cD$ come from the trial map. We call $\Xi$ the \emph{pair function}. It depends on $\theta$ and on the trial map $\Phi$, but not on the texture.

\begin{theorem}\label{thm:pair}
Assume that $\cD>0$ almost everywhere on $\{p'=p+K\}$ for every $K\ne0$. Since $\beta\le\frac12\cF$, the integral $\Xi(K)\in[-\infty,\infty)$ is well defined for $K\neq0$. We ignore the null sets where $\cD=0$, and use $0\cdot(-\infty)=0$. For all $\Gamma\le P$ as above
\[
 \cQ_\theta(\Gamma)-\mu\Tr\Gamma+\abs\Omega\int e(p)_-\dd p\ \ge\ \int\tr\abs{\hat\nn(K)}^2\,\Xi(K)\dd K .
\]
In particular, if $\Xi(K)\ge0$ for all $K\ne0$, then $\cQ_\theta(\Gamma)-\mu\Tr\Gamma\ge-\abs\Omega\int(w(p)-\mu)_-\dd p$.
\end{theorem}

The left side is the energy of the occupied orbitals above the value for the free gas. On the right side, the texture enters only through the Fourier weight $\tr\abs{\hat\nn(K)}^2\ge0$.

\begin{proof}
Since $\tr P(p,p)=\abs\Omega$, the left side is
\[
 \Tr e_+\Gamma+\Tr e_-Q-\iint\cB\,S\cdot\nn\dd p\dd p' .
\]
The first two terms are the cost of occupied states outside of the Fermi surface and of empty states inside. The last term is what the texture saves, because it costs only $\alpha W$ and not $W$. Here $\Tr e_-Q$ is the trace of the positive operator $e_-^{1/2}Qe_-^{1/2}$. It is finite, because $Q\le P$ and $e_-$ is integrable. The functions $e_\pm$ are real and even, so $\Tr e_+\Gamma=\frac12\Tr e_+S^2$ and $\Tr e_-Q=\frac12\Tr e_-T^2$. With $\cF'=\frac12(e_++e'_+)$ the left side is therefore
\[
 \iint\Big[\tfrac12\cF'\abs S^2+\tfrac12\cF\abs T^2-\cB\,S\cdot\nn\Big]\dd p\dd p' .
\]
We subtract one half of the inequality in Lemma~\ref{lem:free}. Since $ST=0$, the integral of $u(p)\,S\cdot T$ is zero for every function $u$ with $\abs{u(p)}\le C(1+\abs p^2)$. We use this with $u=\frac12\norm\Phi^2$ and the symmetry in $p,p'$, to add $\frac14(\norm\Phi^2+\norm{\Phi'}^2)S\cdot T$. Therefore the left side of the claim is at least the integral of
\[
 \tfrac12\cF'\abs S^2+\tfrac12\cF\abs T^2-\cB\,S\cdot\nn+\tfrac12\cG\,S\cdot T-\tfrac14\big(\norm\Phi^2+\norm{\Phi'}^2\big)\abs S^2 .
\]
We insert $T=\nn-S$. The coefficient of $\abs S^2$ is $\frac12(\cF'+\cF-\cG)-\frac14(\norm\Phi^2+\norm{\Phi'}^2)=\frac12\cD$. For every pair this is a quadratic function of the matrix $S(p,p')$, and we take its smallest value:
\[
 \tfrac12\cD\abs S^2-\big(\cF+\cB-\tfrac12\cG\big)S\cdot\nn+\tfrac12\cF\abs\nn^2\ \ge\ \beta(p,p')\,\abs\nn^2 .
\]
The positive part of the right side is at most $\frac12\cF\abs\nn^2$, and its integral is finite. This allows us to integrate first over $p$ at fixed $K=p'-p$. Since $\abs\nn^2=\tr\abs{\hat\nn(K)}^2$ depends only on $K$, the claim follows.
\end{proof}

\begin{remark}\label{rem:harmonic}
We compare this with the method of \cite{II}. Consider slow textures and pairs with one point inside and one outside of the Fermi surface, with $a=e_-$ and $b_1=e'_+$. For $\Phi=0$ and $\cB=0$ the value of $\beta$ is $\frac{ab_1}{4(a+b_1)}$. The method of \cite{II} gives at most $\frac18\min(a,b_1)$ in the same units, whatever map is chosen there. The true contribution of a pair can be calculated directly for two kinds of textures. If $\chi$ is a spiral with the wave vector $K$, and $\boldsymbol n$ turns in a plane through the origin, then the orbital $\chi e^{ip\cdot x}$ has the energy $\frac12(e+e')$, and the contribution is $\frac14\min(a,b_1)\abs\nn^2$. If $\chi$ is a perturbation of a constant, then to second order in the amplitude the energy above the free value is $\int W$ times the density of the gas. This belongs to the contribution $\frac1{16}(a+b_1)\abs\nn^2$. The coefficient $\beta$ is not larger than either of these two coefficients of $\abs\nn^2$, as it must be, since one function $\beta$ serves for all textures (Theorem~\ref{thm:pair}). If we average over the pairs near the Fermi surface with a small difference $K$ of the momenta, then $\beta$ is $\frac23$ of the true value, and the old bound is $\frac12$. In the same units, the bound has to replace the part $1-\alpha_2=0.533$ of $W$. Hence $\frac23$ is enough, and $\frac12$ is not. In three dimensions only $1-0.653=0.347$ is needed, and there the method of \cite{II} was sufficient, even for vectors $\chi(x)$ in $\C^m$.
\end{remark}

\subsection{The pair function in two dimensions}\label{sec:certificate}
Let $d=2$, $q(p)=p$, $\mu=1$, $\theta=0.534$ and
\begin{equation}\label{eq:Phi}
 \Phi_0(p)=0\ \text{ for }\abs p\le1,\qquad\Phi_0(p)=\Big(\frac\theta2\Big)^{1/2}p\,\Big(1-\frac1{\abs p^4}\Big)\ \text{ for }\abs p\ge1 .
\end{equation}
For large $\abs p$ this choice cancels the main part of $\cB$ in \eqref{eq:J}, so that the integral converges, and it vanishes at the Fermi surface, where $\cD$ is small. Let $\cD_0,\beta_0,\Xi_0$ be the functions \eqref{eq:D}, \eqref{eq:J} for this choice. Then $\cD_0$ and $\beta_0$ are piecewise rational in $p$ and $p'$, and $\Xi_0$ is an integral of $\beta_0$.

\begin{lemma}\label{lem:Dpos}
$\norm{\Phi_0(p)}^2\le\frac{16}{27}\theta\,(\abs p^2-1)_+$, and $\cD_0\ge0.025\,(\abs e+\abs{e'})$ for all $p,p'$.
\end{lemma}
\begin{proof}
With $s=\abs p^{-2}\in[0,1]$ we have $\norm{\Phi_0}^2=\frac\theta2(\abs p^2-1)(1-s)(1+s)^2$, and $(1-s)(1+s)^2$ has the maximum $\frac{32}{27}$ at $s=\frac13$. Since $\re\ip\Phi{\Phi'}\ge-\frac12(\norm\Phi^2+\norm{\Phi'}^2)$, we get $\cD_0\ge(\frac12-\frac89\theta)(\abs e+\abs{e'})$.
\end{proof}

Let $\rho_0=\frac1{4\pi}$ be the density of the filled disk, and $\overline\Xi(K)=8\Xi_0(K)/(\rho_0\abs K^2)$. Figure~\ref{fig:pair} shows this function.

\begin{proposition}\label{prop:certificate}
With $h_0=0.025$ we have $\overline\Xi(K)\ge h_0\min(1,4\abs K^{-2})$ for all $K\ne0$.
\end{proposition}

We establish this bound by hand for $\abs K\le0.001$ and $\abs K\ge30$, and by interval arithmetic for $0.0009\le\abs K\le31$, where a program subdivides the integration domain into about $2.5\cdot10^8$ boxes and bounds the integrand on each of them, with all rounding errors included. An independent second program in different coordinates confirms that $\Xi_0$ is positive. All three main theorems depend on this bound. The details are in Appendix~\ref{sec:interval}.

\begin{figure}[t]
\centering
\includegraphics[width=0.94\textwidth]{fig_pair.pdf}
\caption{The pair function for $\theta=0.534$, normalized as $\overline\Xi(K)\max(1,\frac14\abs K^2)$. The Fermi momentum is $1$. The curve is computed numerically and is not a part of the proof. The bound $0.025$ (green) is Proposition~\ref{prop:certificate}. The smallest value of the curve is at $\abs K=2$, where the two disks $\abs p<1$ and $\abs{p+K}<1$ touch.}
\label{fig:pair}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:texture}]
Let $\alpha\ge0.466$. The left side increases if $\alpha$ is replaced by $1-\theta=0.466$. By the variational principle and Lemma~\ref{lem:continuum} it is then the supremum of $\mu\Tr\Gamma-\cQ_\theta(\Gamma)$ over the projections $\Gamma$ as in this lemma. By scaling we may assume $\mu=1$. Now Theorem~\ref{thm:pair}, Lemma~\ref{lem:Dpos} and Proposition~\ref{prop:certificate} give the claim, since $\int(\abs p^2-1)_-\dd p=L_{1,2}$.
\end{proof}

\section{False rotations cancel along a line}\label{sec:noise}

Having assigned a single direction to each cell, we now compare neighboring cells. Even when the spins of two cells are exactly parallel, their labels $\chi_D$ and $\chi_{D'}$ generally differ, because the direction of a quantum top of about $l^2$ spins is uncertain by an angle of order $1/l$. In this section we separate these false rotations from the true ones.

\subsection{The uncertainty of the direction of a cell}\label{sec:direction}
Fix $i$ and $\hat X$. Let $D$ be a cell without holes of $\hat X$, and let $\omega$ be a label with $\abs{B_D}\le\frac18\abs D$. For $x\notin\hat X$ let $A=D\setminus\{x\}$ and $j=\frac12\abs A-\abs{B_D}\ge cl^2$. The hole at $x$ may lie in $D$ or in another cell. If the conditions in the definition of $f_\omega(\hat X;x)$ are satisfied, let
\begin{equation}\label{eq:N}
 N_D(x)=\Big\langle\frac1{2j}\Sb^-_Ab_{\chi_D,B_D}\otimes\bigotimes_{D''\ne D}b_{\chi_{D''},B_{D''}},\ f(\hat X;x)\Big\rangle\in\cR ,
\end{equation}
and $N_D(x)=0$ otherwise, also if $\abs{B_D}>\frac18\abs D$. Here $\Sb^-_A$ is the lowering operator for the direction $\chi_D$, which maps $\chi_D$ to $\chi_D^\perp$, and $\chi_D^\perp$ to zero, at one site at a time.

This is the amplitude for a state in which the direction of the cell $D$ is tilted a little. More exactly, on the range of $P_j$ the label state $b_{\chi,B}$ is a homogeneous polynomial of degree $2j$ in $\chi$, up to a factor that depends only on $B$. Therefore $f_\omega$ is a polynomial in $\bar\chi_D$, and $N_D$ is $\frac1{2j}$ times its derivative in the direction $\bar\chi_D^\perp$. The vector
\begin{equation}\label{eq:pull}
 \chi_Df_\omega+\chi_D^\perp N_D\in\C^2\otimes\cR
\end{equation}
is $\frac1{2j}$ times the full gradient with respect to $\bar\chi_D$. It is the amplitude for pulling one spin out of the cell, whatever its state is. \emph{If the spins of two cells are parallel, this vector is nearly the same for both, even if the labels $\chi_D$ and $\chi_{D'}$ differ by the uncertainty of the direction.} This is why the false rotations cancel.

The function $N_D$ is small. Its weight is at most $Cl^{-2}$ times the weight of $f$, and this $l^{-2}$ is the square of the uncertainty of the direction (Lemma~\ref{lem:N}).

\subsection{The jump at a wall}\label{sec:jump}
Let $D,D'$ be neighboring cells, $\chi=\chi_D$, $\chi'=\chi_{D'}$, $B=B_D$, $B'=B_{D'}$. For $x\in D\cup D'$ let
\begin{equation}\label{eq:Jump}
 \cJ_{DD'}(x)=\ip{\chi'^\perp}\chi f_\omega(\hat X;x)+\ip\chi{\chi'}N_D(x)-\ip{\chi'}\chi N_{D'}(x) .
\end{equation}
For small angles the first term is half the angle between the directions of the two labels, multiplied by the amplitude of the hole. The other two terms correct it for the uncertainty of the two directions. In this sense $\cJ_{DD'}$ is the \emph{true} rotation from $D$ to $D'$.

Now we use that spins near a mobile hole form almost no singlets. Take a spin at $s\in D$ and a spin at $s'\in D'$. We write $f_{B,B'}$ for $f_\omega$. If these two spins form no singlets, neither with each other nor with the other spins of the two cells, then
\begin{equation}\label{eq:flipjump}
 \cJ_{DD'}(x)\approx\ip{\chi'}\chi f_{B,B'+s'}(x)-\ip\chi{\chi'}f_{B+s,B'}(x) .
\end{equation}
Lemma~\ref{lem:singlet} is the exact form, with small errors from the singlets and from the finite size of the cells. In words, \emph{a true rotation shows itself in the flipped spins}. If we go from $D$ to $D'$, the amplitude for a flipped spin jumps by $\cJ_{DD'}$ at the wall.

\begin{figure}[t]
\centering
\includegraphics[width=0.94\textwidth]{fig_cells.pdf}
\caption{Schematic picture of a line through nine cells. (a) The directions of the cells (black) scatter around the true direction of the spins (blue), because the direction of a cell is uncertain by an angle of about $1/l$. The vector \eqref{eq:pull} follows the true direction. (b) The amplitude for a flipped spin, as a function of the place of this spin. Its mean in each cell is zero, and it jumps at every wall by the true rotation $\cJ$. Therefore it has to come back between the walls, and this slope is the cost of a turning background.}
\label{fig:cells}
\end{figure}

Inside a cell the amplitude for a flipped spin has the mean zero over all places of this spin (Lemma~\ref{lem:zeromean}). On a line across the cells it therefore looks like a sawtooth, see Figure~\ref{fig:cells}(b). At every wall it jumps by $\cJ_{DD'}$, and between the walls it has to come back. Let $\ell$ be the distance between the middle of $D$ and the middle of $D'$. Between these two points the smooth part of the amplitude changes by $-\cJ_{DD'}$ in total, and this costs a gradient energy of at least $\norm{\cJ_{DD'}}^2/\ell$ on each line. But the gradient energy of the flips is the quantity $G$ from Proposition~\ref{prop:excess}. Hence, up to small errors, after integration over the labels and summation over the places of the other holes,
\begin{equation}\label{eq:jumpsinwords}
 \sum_{\rm walls}\frac1{\ell^2}\sum_{x}\norm{\cJ_{DD'}(x)}^2\le G ,
\end{equation}
where $x$ runs over the sites between the middle of $D$ and the middle of $D'$. The first sum contains only the walls between cells that are nearly parallel and have few flipped spins and no other hole. Proposition~\ref{prop:jumps} is the exact statement. If there were no uncertainty, the left side would be the square of half the angle between the directions of neighboring cells, divided by the square of their distance and multiplied by the density of the hole. This is the lattice form of $\int W\abs f^2$. Together with Proposition~\ref{prop:excess} we see that a texture costs at least $\alpha_2W$, up to small errors.

\subsection{The sum along a line}\label{sec:telescope}
It remains to add up the rotations along a line. Let $D_0,D_1,\dots$ be the cells along the line, with the directions $\chi_j$. We choose their phases such that $c_j=\ip{\chi_{j-1}}{\chi_j}\ge0$. Let $g(n)$ be the amplitude of the hole at the point $n$ of the line, and write $N_j$ for $N_{D_j}$ and $\cJ_j$ for the jump between $D_{j-1}$ and $D_j$. For the vector \eqref{eq:pull},
\[
 \Psi_j(n)=\chi_jg(n)+\chi_j^\perp N_j(n) ,
\]
the rules \eqref{eq:perprules} give
\begin{equation}\label{eq:telescope}
 \ip{\chi_j^\perp}{\Psi_j-\Psi_{j-1}}=-\cJ_j+(1-c_j)N_j .
\end{equation}
The number $1-c_j$ is of second order in the angle. Hence at every wall the perpendicular component of $\Psi$ changes only by the true rotation $\cJ_j$. If we go from $D_0$ to a cell $D_q$ far away on the same line, the uncertainties of the cells in between drop out to leading order. Only $N_0$ and $N_q$ remain, at the two ends of the way.

We now estimate what remains. Let $1/\varepsilon$ be the distance between the holes, so that their kinetic energy is of order $\varepsilon^2$. We compare the amplitudes at two points at a distance $s$ of order $1/\varepsilon$, and divide the square of the difference by $s^2$. Then the uncertainty of the direction at one end costs only
\[
 \frac{l^{-2}}{s^2}\ll\varepsilon^2 ,
\]
and not $l^{-4}$, as it would if every wall counted. This is why the proof works in the plane.

\section{The proof of the lower bound in outline}\label{sec:proof}

We now put the pieces together. This section describes the proof of Theorem~\ref{thm:general}. The complete proof is in Appendix~\ref{app:proof}. We write $1/\varepsilon$ for the distance between the holes. Figure~\ref{fig:mechanism}(c) shows the lengths, with $R$ in place of $1/\varepsilon$.

\emph{Step 1, one label.} We resolve the state into labels. For each label a hole moves freely inside the cells. The texture costs at least $\alpha_2$ times the left side of \eqref{eq:jumpsinwords}, after integration over the labels. If two neighboring cells are far from parallel, or if one of them contains many flipped spins or another hole, then we leave out the bonds between them. The bonds between other neighboring cells get a small weight of order $1/l$. In a lower bound we may do this, because every bond has an energy $\ge0$. We do not lose too much, because spins that do not fit, and holes that are close to each other, cost energy: at a wall without bonds there is an energy of order $l^{-2}$, up to powers of $\log l$. It acts on the hole like a delta potential, and on a line it stops a wave of momentum $\varepsilon$ if $l^{-2}\gg\varepsilon$. This is the upper end of the window for $l$.

\emph{Step 2, lines.} Because the cell directions jump across walls and have no gradient, we replace the kinetic energy by an average of finite differences over distances $s$ that are much larger than $l$ yet still much smaller than the Fermi wavelength. On each line we add up the steps of the hole and the jumps $\cJ_j$, and the Cauchy--Schwarz inequality gives the sharp constant one. By \eqref{eq:telescope} the uncertainties enter fully only at the ends. In between they appear multiplied by the small angles at the walls. Their total cost is at most of order $\varepsilon^2/(\varepsilon l^3)$ for each hole. This is the lower end $\varepsilon l^3\gg1$ of the window. For the cubic lattice the two conditions are compatible even without the cancellation \cite{II}, but in the plane they are not.

\emph{Step 3, the Pauli principle.} We cut the lattice into windows. For a given label the holes that lie in a window $Q$ and in the set $\Omega$ of Theorem~\ref{thm:general} are spinless fermions. Let $\Gamma$ be their one-particle density matrix, divided by the weight $\norm{f_\omega}^2$ of the label. Then $0\le\Gamma\le\one_{\Omega\cap Q}\kb\chi$, where $\chi$ is the texture of the label, up to a complex conjugation. Theorem~\ref{thm:pair} holds also for the kinetic energy with finite differences, and Proposition~\ref{prop:bounded} is the lattice version of Theorem~\ref{thm:texture}. It gives, for each label and each window,
\[
 \text{energy}-\mu\Tr\Gamma\ \ge\ -(1+\zeta)L_{1,2}\,\mu^2\abs{\Omega\cap Q} .
\]
We multiply by the weights of the labels, which sum to one, and sum over the windows. Since the penalty controls the holes outside $\Omega$, this gives Theorem~\ref{thm:general}.

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:strong} confirms the energy of Emery, Kivelson and Lin for $J\ll t$ as a leading term. Their variational state has two parts. We proved that nothing is gained, to this order, if the spins between the holes turn, react or are entangled. The reason is quantitative. Up to small errors, a turning background costs a hole at least $W/(\pi-1)$, and by Theorem~\ref{thm:texture} and its lattice version the Berry phase can never bring back so much. In the limit, a random window whose side is a fixed multiple of the distance between the holes shows, with probability $c/\rho_*$, one ferromagnet with a free Fermi sea of holes, and otherwise no hole \cite{IV}.

Because the proof does not give a rate, we cannot say how large $U$ must be. The argument itself requires extremely small $J/t$: by Figure~\ref{fig:mechanism}(c), even cells of side $10$ require $R\gg100$, and hence $J/t\ll10^{-8}$. This is a feature of our method, not a statement about where the asymptotic formulas become accurate. Nor can the proof count the ferromagnetic regions. Their number is invisible to a local observer, and the energies are compared at order $J^{1/2}$ per hole, whereas the energy of the boundaries between large regions is of lower order.

For the $t$-$J$ model, phase separation at every value of $J/t$ was proposed in \cite{EKL}. Theorem~\ref{thm:strong} concerns the limit $U\to\infty$, where the energy is linear in the doping to leading order. For a fixed repulsion, exact linearity is proved in the later paper \cite{N}: for every fixed, sufficiently large $U$ there is a largest density $\delta_U>0$ such that the energy per site of the Hubbard model is exactly linear in the doping on $[0,\delta_U]$, and $U^{1/2}\delta_U\to2\rho_*$ as $U\to\infty$. The proof does not give a value of $U$. For the $t$-$J$ model the energy is exactly linear from zero doping on for every fixed, sufficiently small $J/t$ \cite{X}, and for large $J/t$ phase separation is proved in \cite{VIII}.

We conclude with four open questions.

\begin{question}[One region]\label{conj:one}
Is there one connected ferromagnetic region in the ground states on a large torus that contains all holes but a vanishing fraction?
\end{question}
A boundary between the two phases should cost an energy proportional to its length, and one large region has the shortest boundary. We therefore expect that the answer is yes. For a fixed number of holes this is proved in the limit $U\to\infty$ \cite{VI}, and a region with many holes is then close to a disk \cite{VII}.

\begin{question}[The best constant for textures]
What is the smallest $\alpha$ for which Theorem~\ref{thm:texture} holds? Is $\alpha=0$ enough?
\end{question}
For $\alpha=0$ this asks whether the Berezin--Li--Yau inequality holds for an arbitrary magnetic field \cite{FH}; it is known for constant fields \cite{ELV}.

\begin{question}[Ferromagnetism at infinite repulsion]
At infinite repulsion and low hole density, is there a ground state whose total spin is proportional to the number of sites?
\end{question}
This is a part of Problem~2 in \cite{LiebReview}. Theorem~\ref{thm:infinite} shows only that the polarized state is optimal to leading order.

\begin{question}[Coulomb forces]
With a weak long-range Coulomb repulsion the two phases cannot separate completely \cite{EK}. Which pattern of the two phases has the lowest energy at large $U$?
\end{question}
Theorem~\ref{thm:strong} gives the energy of the two phases. The pattern depends also on the energy of the boundaries, see \cite{V,VII}.

\appendix

\section{Proof of the lower bound}\label{app:proof}

In this appendix we state the exact form of the steps in Section~\ref{sec:proof}, and prove Theorem~\ref{thm:general} from them. The other appendices contain the proofs of these steps.

\subsection{Parameters}\label{sec:parameters}
From now on $\theta=0.534$ and $\alpha=1-\theta=0.466<\alpha_2$. We fix the other numbers in the following order.
Given $M_0\ge1$ and $0<\zeta<1$ we choose $\delta$ small, then $n_0$ and $\eta$ of Section~\ref{sec:bounded}, then $b$ large, and finally $\varepsilon$ small. The integer $s_0$ is chosen when $\varepsilon$ and $\mu$ are given, see Section~\ref{app:end}. It satisfies $c_\delta\varepsilon^{-1}\le s_0\le C_\delta\varepsilon^{-1}$. Constants $C_\delta,c_\delta$ may depend on $M_0$, $\zeta$, $\delta$, $n_0$ and $\eta$, and $C_b$ may in addition depend on $b$. Let
\begin{equation}\label{eq:parameters}
 l=\lceil\varepsilon^{-\lambda}\rceil,\qquad\tfrac13<\lambda<\tfrac12,\qquad\varkappa=(\log l)^{-3},\qquad w_0=\frac{C_0}{\delta^3l}
\end{equation}
with a large universal constant $C_0$. So
\begin{equation}\label{eq:window}
 \varepsilon\,l^3\to\infty,\qquad\varepsilon\,l^2\to0,\qquad\varkappa\to0\qquad(\varepsilon\to0),
\end{equation}
the first two with a power of $\varepsilon$. $C_\varkappa$ denotes a constant $C_b$ times a power of $\varkappa^{-1}$. It is smaller than every positive power of $l$ for small $\varepsilon$.

\subsection{Walls between cells}\label{sec:walls}
For given $\omega$ and $\hat X$ we say that the wall between two neighboring cells $D,D'$ is \emph{of weak type} if
\begin{itemize}[leftmargin=1.4em]
\item no hole of $\hat X$ lies in $D\cup D'$, $\abs{B_D}\le\varkappa^2\abs D$, $\abs{B_{D'}}\le\varkappa^2\abs{D'}$, and $t(\chi_D,\chi_{D'})\le\varkappa^2$, where $t(\chi,\chi')=1-\abs{\ip\chi{\chi'}}^2$,
\item at most $\varkappa l$ sites of $B_D\cup B_{D'}$ have distance at most $4b+1$ from $D$ and from $D'$.
\end{itemize}
A bond inside a cell is free if none of its ends is in $B_D$. A bond $\langle x,y\rangle$ between $x\in D$ and $y\in D'$ is weak if the wall is of weak type, $x\notin B_D$ and $y\notin B_{D'}$. All other bonds are dropped. So all bonds of a wall that is not of weak type are dropped. A site $x$ is \emph{marked} if $f_\omega(\hat X;x)\ne0$, and $x$ is an end of a dropped bond whose other end is not a site $y\in B_D$ that is isolated from $B_D$. For wall bonds let $\pi_{xy}$ be the phase of $\ip{\chi_D}{\chi_{D'}}$, for other bonds $\pi_{xy}=1$, and
\[
 (\nabla^\omega f_\omega)(x)=f_\omega(\hat X;y)-\pi_{xy}f_\omega(\hat X;x),\qquad y=x+e_a .
\]

\begin{proposition}\label{prop:walls}
Let $\E_{\rm tr}$ be the average over the translations of the partition into cells. For small $\varepsilon$
\begin{equation}\label{eq:marks}
 \E_{\rm tr}\sum_i\sum_{\hat X}\int\sum_{x\ {\rm marked}}\norm{f_\omega(\hat X;x)}^2\dd\omega\le C_\varkappa\big(l^2k+l^{-4}h\big),
\end{equation}
and for every translation
\begin{equation}\label{eq:walls}
 \sum_i\sum_{\hat X}\int\sum_{\rm weak}w_0\norm{\nabla^\omega f_\omega}^2\dd\omega\le2(1+\delta)\,k_{\rm wall}+r_{\rm wall},\qquad\E_{\rm tr}\,r_{\rm wall}\le C\delta k+\delta^4\varepsilon^2h .
\end{equation}
Here $k_{\rm wall}$ is the part of $k$ from the wall bonds, and $r_{\rm wall}\ge0$.
\end{proposition}

The proof is in Appendix~\ref{app:walls}. Therefore we may keep the bonds between almost parallel cells with the small weight $w_0$, and the ends of the dropped bonds carry an energy.

The averages over the translations concern a bounded number of nonnegative quantities: the left side of \eqref{eq:marks}, the error $r_{\rm wall}$, and the left sides of \eqref{eq:Nwall} and \eqref{eq:planes} below. We choose one translation for which each of them is at most a constant times the bound for its average, and use it from now on. The leading term in \eqref{eq:walls} is not changed by this. As in \cite{II} we use \eqref{eq:walls} also for the larger class of weak walls that is defined with $2\varkappa$ in place of $\varkappa$, and choose the translation for the errors of this larger class.

\subsection{The energy of the jumps}\label{sec:jumpenergy}
Let $D,D'$ be neighbors in the direction $e_a$, with $D$ to the left of $D'$. Let $p_D$ be the coordinate of the lattice line perpendicular to $e_a$ in the middle of $D$, rounded down, and $I_{DD'}=\{p_D,\dots,p_{D'}-1\}$, an interval with $\ell=\ell_{DD'}\ge l$ sites. We write $x\in I_{DD'}$ if the coordinate of $x\in D\cup D'$ in the direction $e_a$ lies in this interval.

\begin{proposition}\label{prop:jumps}
In the setting of Section~\ref{sec:parameters}, with $G$ from Proposition~\ref{prop:excess},
\[
 \sum_i\sum_{\hat X}\int\sum_{\rm walls}\frac1{\ell^2}\sum_{x\in I_{DD'}}\norm{\cJ_{DD'}(x)}^2\dd\omega\le(1+C\delta)\sum_iG+C\delta(k+\varepsilon^2h) .
\]
Here $\sum_{\rm walls}$ runs over the walls of weak type, and $\cJ_{DD'}(x)=0$ if $x\in B_D\cup B_{D'}$.
\end{proposition}

The proof is in Appendix~\ref{sec:angle}.

\subsection{Functions on a line}\label{sec:lines}
We fix $i$, $\hat X$, $\omega$ and a line in the direction $e_a$. The line is a cycle, and we pass to its covering $\Z$, with coordinate $n$. All sums over $n$ run over one period. Let $D_j$, $j\in\Z$, be the cells along the line, from left to right, and let $D(n)$ be the cell of $n$.

\emph{Phases.} We choose the phases of the vectors $\chi_j=\chi_{D_j}$ along the line one after the other such that $\ip{\chi_{j-1}}{\chi_j}\ge0$. After one turn around the torus they are multiplied by a constant phase. If $\chi_D$ is replaced by $e^{i\varphi_D}\chi_D$, then $f_\omega(\hat X;x)$ is multiplied by $e^{i\varphi_{D(x)}}$ and $N_D(x)$ by $e^{2i\varphi_D+i\varphi_{D(x)}}$, both up to a common factor that does not depend on $x$ and that we fix once for the whole covering line. In particular
\begin{equation}\label{eq:F}
 F_\omega(x)=\bar\chi_{D(x)}f_\omega(\hat X;x)\in\C^2\otimes\cR
\end{equation}
does not depend on the choice, up to such a factor. With our choice there are no phases on the line any more: $\pi_{xy}=1$ on all wall bonds that are not dropped. If $\chi_j$ gets the phase $u$ in one turn around the torus, then in one turn $g$ below gets the phase $u$, $N_j$ and $\cJ_j$ get the phase $u^3$, and $\Psi_j$ gets the phase $u^2$. So all norms are periodic, and so is $F_\omega$.

\emph{Functions.} Let $g=Mf_\omega(\hat X;\cdot)$ on the line. For two neighboring cells with a wall of weak type we also use $MN_{D_{j-1}}$, $MN_{D_j}$ and
\[
 \cJ_j=M\cJ_{D_{j-1}D_j}=z_jg+c_j\big(MN_{D_{j-1}}-MN_{D_j}\big),\qquad z_j=\ip{\chi_j^\perp}{\chi_{j-1}},\quad c_j=\ip{\chi_{j-1}}{\chi_j},
\]
on $D_{j-1}\cup D_j$. Here we used that the cubes in the definition of $M$ depend only on the sets $B_D$, so that $M$ is linear. Let $t_j=\abs{z_j}^2=1-c_j^2\le\varkappa^2$. We write $N_j$ for $MN_{D_j}$. Let $p_j$ be the middle of $D_j$, $I_j=\{p_{j-1},\dots,p_j-1\}$ and $\ell_j=\abs{I_j}$, as in Section~\ref{sec:jumpenergy}. From now on a bond of the line is called dropped if it is dropped and does not belong to ${\rm free}^*$. The function $g$ has the following property: if $e$ is an end of a dropped bond, then $g(e)=0$ or $e$ is marked, and in both cases $g(e)=f_\omega(e)$, because the cubes $Q(y)$ contain no such ends.

Let $\Dg$ denote the differences $g(n+1)-g(n)$. We put
\begin{align}
 \cE&=\sum_{{\rm free}^*}\norm{\Dg}^2+w_0\sum_{\rm weak}\norm{\Dg}^2+\frac{\sum_{\rm marked}\norm g^2}{C'_\varkappa l^2}+\sum_j\frac1{\ell_j^2}\sum_{n\in I_j}\norm{\cJ_j(n)}^2,\label{eq:E}\\
 \cN&=\frac1{s_0l}\sum_n\norm{N(n)}^2+\frac1{s_0}\sum_j\norm{N_j(p_j)}^2+\sum_{{\rm free}^*}\norm{\DN}^2+\frac1l\sum_{\rm weak}\norm{\DN}^2 .\label{eq:Nsum}
\end{align}
Here $C'_\varkappa\ge1$ is a number that we choose in Section~\ref{app:end}, and $j$ in \eqref{eq:E} runs over the walls of weak type. In \eqref{eq:Nsum} we use $N_j$ only on the set $V_j$ that consists of $D_j$ and of its neighbors on the line with a wall of weak type towards $D_j$. If there is no such neighbor, $V_j=\varnothing$. The second sum runs over the $j$ with $V_j\ne\varnothing$, and
\[
 \norm{N(n)}^2=\sum_{j:\,n\in V_j}\norm{N_j(n)}^2,\qquad\norm{\DN(n)}^2=\sum_{j:\,n,n+1\in V_j}\norm{N_j(n+1)-N_j(n)}^2 .
\]
So at most three cells occur in each sum, and on a weak wall bond only the two cells at this bond occur in $\norm{\DN}^2$.

\emph{The vector that telescopes.} Let
\begin{equation}\label{eq:Psi}
 \Psi_j(n)=\chi_jg(n)+\chi_j^\perp N_j(n)\in\C^2\otimes\cR .
\end{equation}
Note that \eqref{eq:F} contains $\bar\chi$, and \eqref{eq:Psi} contains $\chi$. From \eqref{eq:perprules} we get at a wall of weak type
\begin{equation}\label{eq:jumpPsi}
 \ip{\chi_j^\perp}{\Psi_j-\Psi_{j-1}}=-\cJ_j+(1-c_j)N_j,\qquad\ip{\chi_j}{\Psi_j-\Psi_{j-1}}=(1-c_j)g-\ip{\chi_j}{\chi_{j-1}^\perp}N_{j-1} .
\end{equation}
Here $1-c_j\le t_j$ and $\abs{\ip{\chi_j}{\chi_{j-1}^\perp}}=t_j^{1/2}$.

\subsection{Finite differences}\label{sec:bounded}
Let $X=\Z^2$ or $X=\Lambda$, let $\chi(x)\in\C^2$, $x\in X$, be unit vectors, $P(x)=\kb{\chi(x)}$, and $0<\delta<\frac18$. For $x,y\in X$ let
\begin{equation}\label{eq:A}
 A(x,y)=\begin{cases}\alpha+\frac\theta2\big(P(x)+P(y)\big)&\text{if }\norm{P(x)-P(y)}\le\delta,\\1&\text{otherwise.}\end{cases}
\end{equation}

So $A$ is close to $1$ in the direction of the spins and close to $\alpha$ perpendicular to it, if the directions at $x$ and $y$ are nearly the same.
For functions $F$ with values in $\C^2\otimes\cR$, where $\cR$ is a Hilbert space, a direction $e_a$ and $s\in\{1,2,\dots\}$, let
\[
 (\Delta_{s,a}F)(x)=F(x+se_a)-F(x),\qquad\cQ_{s,a}[F]=\frac1{s^2}\sum_x\ip{\Delta_{s,a}F(x)}{A(x,x+se_a)\,\Delta_{s,a}F(x)} .
\]
Let $n_0\ge1$ and $s_0\ge1$ be integers, and let $\varpi$ be the probability measure on the integers in $[s_0,2^{n_0}s_0)$ that gives each of the $n_0$ blocks $[2^ns_0,2^{n+1}s_0)$ the weight $1/n_0$, uniformly distributed over the integers of the block. Let
\begin{equation}\label{eq:barQ}
 \bar\cQ[F]=\sum_{a=1}^2\int\cQ_{s,a}[F]\dd\varpi(s)\le8\,s_0^{-2}\norm F^2 .
\end{equation}

We average over many scales of $s$ for the following reason. At a dropped bond or a strong rotation the amplitude can change by a large amount. This spoils only the distances $s$ that are larger than the distance from this place, and because of the weight $s^{-2}$ only a few of the $n_0$ blocks matter.

\begin{proposition}\label{prop:lines}
Let $F=\bar\chi_{D(\cdot)}g$, and let $\cQ_{s,a}$ be defined with $P=\kb{\bar\chi_{D(\cdot)}}$. There are universal constants $C,c$ such that for $0<\delta\le c$, if $\varkappa\le\delta^2$, $s_0\ge l\delta^{-4}$, $2^{n_0+3}s_0\le L$, $s_0\ge C'_\varkappa l^2$, and with $w_0=C_0/(\delta^3l)$ as in \eqref{eq:parameters},
\[
 \int\cQ_{s,a}[F]\dd\varpi(s)\le(1+C\delta)\Big[\sum_{{\rm free}^*}\norm\Dg^2+\alpha\sum_j\frac1{\ell_j^2}\sum_{I_j}\norm{\cJ_j}^2\Big]+C\Big(\delta+\frac1{\delta^2n_0}\Big)\cE+C\delta^{-2}\cN ,
\]
where $\cQ_{s,a}$ stands for the part that belongs to the line.
\end{proposition}

The proof is in Appendix~\ref{app:lines}.

\subsection{The bounded form and textures}
The expression \eqref{eq:Q} is linear in $\Gamma$. From now on we use it for all positive operators $\Gamma$ of finite rank with range in the range of $P$. The condition $\Gamma\le P$ is needed only for lower bounds as in Proposition~\ref{prop:bounded}.

\begin{lemma}\label{lem:identity}
Let $\Omega\subset\Z^2$ be finite, let $F$ have support in $\Omega$ and $P(x)F(x)=F(x)$ for all $x$. Let $\Gamma$ be the operator on $\ell^2(\Z^2;\C^2)$ with the kernel $\tr_{\cR}\kb F$, that is, $\Gamma=\sum_j\kb{\psi_j}$ if $F=\sum_j\psi_j\otimes r_j$ with orthonormal vectors $r_j\in\cR$. Then $\bar\cQ[F]\ge\cQ_\theta(\Gamma)$, where $\cQ_\theta(\Gamma)$ is defined by \eqref{eq:Q} for the set $\Omega$ with
\begin{equation}\label{eq:qlattice}
 q(p)=\Big(\frac{e^{isp_a}-1}s\Big)_{s,a}\in L^2(\varpi)\otimes\C^2,\qquad w(p)=\sum_a\int\frac{2-2\cos sp_a}{s^2}\dd\varpi(s) .
\end{equation}
\end{lemma}

\begin{proposition}\label{prop:bounded}
For every $n_0$, every $\zeta>0$ and every sufficiently small $\eta>0$ there is $\mu_0>0$ such that the following holds for $0<\mu\le\mu_0$, if $2^{n_0}s_0\in[\frac12\eta\mu^{-1/2},\eta\mu^{-1/2}]$. For every finite $\Omega\subset\Z^2$, all unit vectors $\chi(x)$, $x\in\Omega$, and every operator $0\le\Gamma\le\one_\Omega\kb\chi$,
\[
 \cQ_\theta(\Gamma)-\mu\Tr\Gamma\ge-(1+\zeta)L_{1,2}\,\mu^2\abs\Omega .
\]
\end{proposition}
Appendix~\ref{sec:limitproof} contains the proofs of the lemma and of the proposition.

\subsection{End of the proof}\label{app:end}
\begin{proof}[Proof of Theorem~\ref{thm:general}]
We may assume $\mu\ge\zeta\varepsilon^2$. For small $\delta$ we take $n_0\ge\delta^{-3}$, then $\eta\le\delta^2$ from Proposition~\ref{prop:bounded} with $\delta$ in place of $\zeta$. Then $Q_0$, $b$ and the upper bound $\varepsilon_0$ for $\varepsilon$ are chosen in this order, the last two as in Section~\ref{sec:parameters}. For given $\varepsilon$ and $\mu$ we take an integer $s_0$ with $2^{n_0}s_0\in[\frac12\eta\mu^{-1/2},\eta\mu^{-1/2}]$. By \eqref{eq:barQ} we have $\bar\cQ[F]\le C_\delta\varepsilon^2\norm F^2$.

\emph{Step 1, the energy for one label.} We write $k=(1-\delta)k+\delta k$, use Propositions~\ref{prop:excess} and \ref{prop:walls} for the first part, and \eqref{eq:marks} for the second. The energies in Proposition~\ref{prop:excess} and in \eqref{eq:walls} belong to different hops. Then we use Proposition~\ref{prop:jumps}. This gives
\begin{multline}\label{eq:sum}
 (1+C\delta)k\ge\sum_i\sum_{\hat X}\int\Big[\sum_{{\rm free}^*}\norm{\nabla Mf_\omega}^2+\frac{w_0}2\sum_{\rm weak}\norm{\nabla^\omega f_\omega}^2+\beta_1\sum_{x\ \rm marked}\norm{f_\omega}^2\\
 +\alpha_2\sum_{\rm walls}\frac1{\ell^2}\sum_{x\in I_{DD'}}\norm{\cJ_{DD'}(x)}^2\Big]\dd\omega-C\delta\varepsilon^2h,\qquad\beta_1=\frac{c_\varkappa\delta}{l^2} .
\end{multline}
Here $c_\varkappa=1/C_\varkappa$, and we used $l^{-6}\ll\varepsilon^2$ for the term $\beta_1C_\varkappa l^{-4}h$. We may replace $f_\omega$ by $Mf_\omega$ and $\cJ_{DD'}$ by $M\cJ_{DD'}$ everywhere in the bracket. In the second and third term $f_\omega$ and $Mf_\omega$ are equal, because the cubes $Q(y)$ contain no end of a weak bond and no marked site. In the last term we consider a cube $Q(y)$ in $D$ or $D'$ and the part $Q_1$ of it that lies in $I_{DD'}$. If $Q_1$ is not empty, it has at least $2b+1$ sites. The function $\cJ_{DD'}$ is defined on the whole cube and vanishes at $y$. We use \eqref{eq:Mdiff}, which includes the site $y$, and Poincar\'e's inequality on $Q(y)\setminus\{y\}$, where we compare with the mean over $Q_1\setminus\{y\}$. This gives
\[
 \sum_{Q_1}\norm{M\cJ_{DD'}-\cJ_{DD'}}^2\le Cb^{-1}\sum_{Q_1}\norm{\cJ_{DD'}}^2+C_b\sum_{{\rm free\ in\ }Q(y)}\norm{\nabla \cJ_{DD'}}^2 .
\]
Here $\norm{\nabla \cJ_{DD'}}^2\le C(\varkappa^2\norm{\nabla f_\omega}^2+\norm{\nabla N_D}^2+\norm{\nabla N_{D'}}^2)$. So by Lemma~\ref{lem:N}(b) the last sum, multiplied by $\ell^{-2}$ and summed over everything, is at most $C_bl^{-2}k$. Note that it would not be sufficient to compare $MN_D$ and $N_D$ separately.

\emph{Step 2, the sum over the lines.} We use Proposition~\ref{prop:lines} on every line and in both directions. The conditions hold for small $\varepsilon$, because $s_0\ge c_\delta\varepsilon^{-1}$ and by \eqref{eq:window}, and $2^{n_0+3}s_0\le L$ if $C_1$ is large. Since $\alpha<\alpha_2$, $w_0l=C_0\delta^{-3}$ and $n_0\ge\delta^{-3}$, the first two terms in the proposition are at most $1+C\delta$ times the bracket in \eqref{eq:sum}, if we choose $C'_\varkappa=(\delta^2c_\varkappa)^{-1}$ in \eqref{eq:E}. Then the term $C\delta(C'_\varkappa l^2)^{-1}\sum_{\rm marked}\norm g^2$ is $C\delta^2\beta_1\sum_{\rm marked}\norm g^2$. The number $C'_\varkappa$ is again a constant $C_b$ times a power of $\varkappa^{-1}$, so $s_0\ge C'_\varkappa l^2$ holds for small $\varepsilon$. We show that the terms with $\cN$ are small. By Lemma~\ref{lem:N}(a) and \eqref{eq:Mdiff}, \eqref{eq:planes}
\begin{equation}\label{eq:noisesum}
 \sum_i\sum_{\hat X}\int\sum_{\rm lines}\Big[\frac1{s_0l}\sum_n\norm{N(n)}^2+\frac1{s_0}\sum_j\norm{N_j(p_j)}^2\Big]\dd\omega\le\frac{C_b}{s_0l}\,l^{-2}h+C_bl^{-2}k\le\frac{C_\delta C_b}{\varepsilon l^3}\,\varepsilon^2h+C_bl^{-2}k .
\end{equation}
For the values at the points $p_j$ we used that $\norm{MN_D(x)}^2$ is at most $C_b$ times the sum of $\norm{N_D}^2$ over the cube that contains $x$, so that only sites in the set $\cM_{2b}$ of \eqref{eq:planes} occur. The other two terms in \eqref{eq:Nsum} give at most $Cl^{-2}k+Cl^{-1}(l^{-1}k+l^{-5}h)$ by Lemma~\ref{lem:isolated}, Lemma~\ref{lem:N}(b) and \eqref{eq:Nwall}. By \eqref{eq:window} all of this is at most $\delta^4(k+\varepsilon^2h)$ for small $\varepsilon$. Here we need $\varepsilon l^3\to\infty$.

So $(1+C\delta)k\ge\sum_i\sum_{\hat X}\int\bar\cQ[\bar\chi_{D(\cdot)}Mf_\omega]\dd\omega-C\delta\varepsilon^2h$, where $\bar\cQ$ is defined with the projections $P_\omega(x)=\kb{\bar\chi_{D(x)}}$. Since $\bar\cQ[F]\le C_\delta\varepsilon^2\norm F^2$, the change from $Mf_\omega$ to $f_\omega$ costs a factor $1+\delta$ and at most $C_\delta\varepsilon^2\norm{f_\omega-Mf_\omega}^2\le C_\delta\varepsilon^2(Cb^{-2}\norm{f_\omega}^2+C_b\sum_{\rm free}\norm{\nabla f_\omega}^2)$. Since $b$ is large depending on $C_\delta$, we get with $F_\omega$ from \eqref{eq:F}
\begin{equation}\label{eq:onebody}
 (1+C\delta)k\ge\sum_i\sum_{\hat X}\int\bar\cQ[F_\omega(\hat X;\cdot)]\dd\omega-C\delta\varepsilon^2h .
\end{equation}

\emph{Step 3, windows and $\Omega$.} Let $\eta_\iota\ge0$ be functions on $\Lambda$ with $\sum_\iota\eta_\iota^2=1$, supported in boxes $Q_\iota$ of side at most $C_\delta/\varepsilon<\frac14L$, with $\sum_\iota\abs{\eta_\iota(x)-\eta_\iota(y)}^2\le\delta^2\varepsilon^2\abs{x-y}^2$, and such that $\sum_\iota\one_{Q_\iota}(x)$ is at most $1+\delta$ on average over the translations of the family, as in \cite[Section 7]{I}. Since $\Delta_s(\eta F)(x)=\eta(x)\Delta_sF(x)+(\Delta_s\eta)(x)F(x+se_a)$ and $c\le A\le1$, we have $\sum_\iota\bar\cQ[\eta_\iota F]\le(1+\delta)\bar\cQ[F]+C\delta\varepsilon^2\norm F^2$.

Let $\tau=\sum_{x\notin\Omega}\langle p_x\rangle$. If $Q_0\varepsilon^2\tau\ge\mu h$, there is nothing to prove. So we may assume $\tau\le M_0h/Q_0$. The change from $F_\omega$ to $\one_\Omega F_\omega$ costs at most a factor $1+\delta$ and $C_\delta\delta^{-1}\varepsilon^2\tau\le\delta\varepsilon^2h$, if $Q_0$ is large. So \eqref{eq:onebody} holds with $\sum_\iota\bar\cQ[\eta_\iota\one_\Omega F_\omega]$ in place of $\bar\cQ[F_\omega]$. We regard $Q_\iota$ as a subset of $\Z^2$ and extend $P_\omega$ from a neighborhood of $Q_\iota$ to $\Z^2$ arbitrarily.

\emph{Step 4, the trace.} Let $\Gamma_{\omega,\iota}$ be the operator on $\ell^2(\Z^2;\C^2)$ with the kernel
\[
 \Gamma_{\omega,\iota}(x,x')=\sum_i\sum_{\hat X}\eta_\iota(x)\eta_\iota(x')\one_\Omega(x)\one_\Omega(x')\,\ip{f_\omega(\hat X;x')}{f_\omega(\hat X;x)}\;\bar\chi_{D(x)}\bar\chi_{D(x')}^* .
\]
Since $f_\omega$ is an antisymmetric function on $\Lambda^h$ with values in a fixed Hilbert space, its one-particle density matrix is at most $\norm{f_\omega}^2$, as in \cite[(7.3)]{I}. So
\[
 0\le\Gamma_{\omega,\iota}\le\norm{f_\omega}^2\,\one_{\Omega\cap Q_\iota}P_\omega .
\]
By Lemma~\ref{lem:identity}, for the set $\Omega\cap Q_\iota$, and Proposition~\ref{prop:bounded}
\[
 \sum_{i,\hat X}\bar\cQ[\eta_\iota\one_\Omega F_\omega]\ge\cQ_\theta(\Gamma_{\omega,\iota})\ge\mu\Tr\Gamma_{\omega,\iota}-(1+\delta)L_{1,2}\,\mu^2\,\abs{\Omega\cap Q_\iota}\,\norm{f_\omega}^2 .
\]
We sum over $\iota$ and integrate over $\omega$. We have $\int\norm{f_\omega}^2\dd\omega=1$, $\int\sum_\iota\Tr\Gamma_{\omega,\iota}\dd\omega=h-\tau$ and $\sum_\iota\abs{\Omega\cap Q_\iota}\le(1+\delta)\abs\Omega$ for a suitable translation of the family. So
\[
 (1+C\delta)k\ge\mu(h-\tau)-(1+C\delta)L_{1,2}\,\mu^2\abs\Omega-C\delta\varepsilon^2h ,
\]
and the claim follows if $\delta$ is small and $Q_0\ge M_0$, because we may assume $k\le\mu h\le M_0\varepsilon^2h$.
\end{proof}

\section{The form with finite differences}\label{sec:limitproof}

In this appendix we prove Lemma~\ref{lem:identity} and Proposition~\ref{prop:bounded}. The letter $R$ is a cut-off here, and no longer $J^{-1/4}$.

\begin{proof}[Proof of Lemma~\ref{lem:identity}]
We fix $s$ and $a$ and write $\Tr w\Gamma$ and the double integral in \eqref{eq:Q} as sums over the pairs $x,y=x+se_a$. Let $r(x)=\norm{F(x)}^2$. The first is $s^{-2}\sum\norm{F(x)-F(y)}^2$. For the second, let $S(x,x)$ be the diagonal of the kernel of $S=\Gamma-\Theta\Gamma\Theta^{-1}$ in position space, so $S(x,x)=r(x)(2P(x)-1)$. Then
\[
 \iint\frac{2-2\cos s(p_a-p'_a)}{s^2}\,S\cdot\nn\dd p\dd p'=\frac1{s^2}\sum_{x}\tr\big(S(x,x)-S(y,y)\big)\big(\nn(x)-\nn(y)\big) .
\]
Let $t=1-\abs{\ip{\chi(x)}{\chi(y)}}^2$. If $x,y\in\Omega$, the term is $4t(r(x)+r(y))$. So the pair contributes to $s^2\cQ_\theta(\Gamma)$ the quantity
\[
 \norm{F(x)-F(y)}^2-\tfrac\theta2t\big(r(x)+r(y)\big)=\Big\langle F(y)-F(x),\big(\alpha+\tfrac\theta2(P(x)+P(y))\big)(F(y)-F(x))\Big\rangle ,
\]
because $\norm{(1-P(x))F(y)}^2=t\,r(y)$. This is at most the term in $\cQ_{s,a}[F]$. If $x\in\Omega$ and $y\notin\Omega$, then $F(y)=0$, $S(y,y)=0$ and $\nn(y)=0$, and the pair contributes $(1-\frac\theta4)r(x)$. The term in $\cQ_{s,a}[F]$ is $r(x)$, or $(1-\frac\theta2t)r(x)$ with $t=\norm{P(x)-P(y)}^2\le\delta^2$. Both are larger. If $x\notin\Omega$, $y\in\Omega$, the same holds.
\end{proof}

\subsection{Reduction to the pair function}
The left side of the claim is linear in $\Gamma$, and on $0\le\Gamma\le\one_\Omega\kb\chi$ it is smallest for a projection of finite rank. The functions in its range have finite support. So by Theorem~\ref{thm:pair} it is enough to find a map $\Phi$ for which $\cD>0$ almost everywhere and $\Xi(K)\ge0$ for all $K\ne0$, and to show that $\int(w(p)-\mu)_-\dd p\le(1+\zeta)L_{1,2}\mu^2$.

We use the units $\mu=1$. That is, we write $p$ for $\mu^{-1/2}p$ and $\sigma=\mu^{1/2}s$. Now $p$ runs over the torus $\cM=(-\pi\mu^{-1/2},\pi\mu^{-1/2}]^2$, whose size goes to infinity, and $\varpi$ is a measure on $\sigma\in[2^{-n_0-1}\eta,\eta]$ with
\[
 q(p)=\Big(\frac{e^{i\sigma p_a}-1}\sigma\Big)_{\sigma,a},\qquad w(p)=\norm{q(p)}^2=\sum_aw_1(p_a),\qquad w_1(u)=\int\frac{2-2\cos\sigma u}{\sigma^2}\dd\varpi(\sigma) .
\]
In the following $R$, $R'$ are large numbers, chosen in the order $n_0,R,R',\eta,\mu$. The constants $C$ do not depend on them, $C_R$ may depend on $n_0$, $R$ and $R'$. We write $e=w-1$ and $e_0(p)=\abs p^2-1$. Let $T(p)_a={\rm sign}(p_a)\,w_1(p_a)^{1/2}$, so $\abs{T(p)}^2=w(p)$, and let $j:\R^2\to L^2(\varpi)\otimes\C^2$, $j(v)=(iv_a)_{\sigma,a}$, which is an isometry of real Hilbert spaces.

\begin{lemma}[{\cite[Lemma 11.1]{II}}]\label{lem:q}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $w_1(u)\le u^2$, and $w_1(u)\ge c_{n_0}\min(u^2,\eta^{-2})$ on the whole torus, for small $\mu$.
\item On $\{\abs p\le3R'\}$, for $3\eta R'\le1$: $\abs{T(p)-p}\le C\eta^2\abs p^3$, $\abs{DT(p)-1}\le C\eta^2\abs p^2$, and $\mathsf S(p)=q(p)-j(T(p))$ satisfies $\norm{\mathsf S(p)}\le C\eta\abs p^2$ and $\norm{D\mathsf S(p)}\le C\eta\abs p$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is a statement about functions of one variable, and we repeat the proof. (b) follows from the Taylor series. For (a) let $u$ correspond to the momentum $u'=\mu^{1/2}u\in(-\pi,\pi]$ of the lattice. The average of $\cos su'$ over the integers $s_0\le s<2s_0$ is at most $1-c\min((s_0u')^2,1)$ for large $s_0$, because it is a geometric sum that is small if $s_0\abs{\sin(u'/2)}$ is large. Since $s\le2s_0$ in this block, the block contributes at least $c\,n_0^{-1}(\mu s_0^2)^{-1}\min((s_0u')^2,1)$ to $w_1(u)$, and $\mu^{1/2}s_0\le\eta$.
\end{proof}

By (a), the set $\{w\le1\}$ lies in a disk whose radius depends only on $n_0$, for small $\eta$. By (b), $\abs{w-\abs p^2}\le C_{n_0}\eta^2$ there. So for every $\xi>0$, if $\eta$ is small and then $\mu$ is small, we have $\int(w(p)-1)_-\dd p\le\int(\abs p^2-1)_-\dd p+\xi=L_{1,2}+\xi$ for all allowed $s_0$.

\subsection{The map}
Let $\vartheta_0=(\theta/2)^{1/2}$ and $\rho(v)=v$ for $\abs v\le1$, $\rho(v)=v\abs v^{-4}$ for $\abs v\ge1$. So $\Phi_0(v)=\vartheta_0(v-\rho(v))$, $\abs{\rho(v)}\le C(1+\abs v)^{-3}$, and $\rho$ is Lipschitz continuous with $\abs{D\rho(v)}\le C(1+\abs v)^{-4}$ almost everywhere. Let $\psi(p)=\psi_1(\abs{T(p)}/R)$ and $\psi'(p)=\psi_1(\abs p/R')$ with a smooth cut-off function $\psi_1$, $0\le\psi_1\le1$, that is $1$ on $[0,1]$ and $0$ on $[2,\infty)$. We put
\begin{equation}\label{eq:map}
 \Phi(p)=\vartheta_0\big[q(p)-\psi'(p)\,j(\rho(T(p)))-\psi(p)\mathsf S(p)\big] .
\end{equation}
Here $R'\ge4R$. For small $\eta$ and $\mu$ the set $\{\abs{T(p)}\le2R\}$ lies in $\{\abs p\le3R\}$, so $\psi'=1$ where $\psi\ne0$. For $\abs{T(p)}\le R$ the map is $j(\Phi_0(T(p)))$. We call a pair $(p,p')$ \emph{near} if $\abs{T(p)}\le R$ and $\abs{T(p')}\le R$. Let
\[
 Z=\Phi(p)-\Phi(p')-\vartheta_0\big(q(p)-q(p')\big) .
\]
Since $\cB=\frac\theta8\norm{q-q'}^2$ and $\cG=\frac12\norm{\vartheta_0(q-q')+Z}^2$, we have
\begin{equation}\label{eq:bG}
 2\cB-\cG=-\vartheta_0\re\ip{q(p)-q(p')}Z-\tfrac12\norm Z^2,\qquad\abs{2\cB-\cG}\le C(w+w')^{1/2}\norm Z+C\norm Z^2 .
\end{equation}

\begin{lemma}\label{lem:Dlattice}
If $R$ is large, and $\eta$ and $\mu$ are small, then $\cD\ge0.02\,(\abs e+\abs{e'})$ for all pairs. For pairs with $e,e'\ge0$ and $e+e'\ge1$ we have $\abs{\beta(p,p')}\le C\norm Z^2$.
\end{lemma}
\begin{proof}
If $\abs{T(p)}\le R$, then $\norm{\Phi(p)}^2=\abs{\Phi_0(T(p))}^2\le\frac{16}{27}\theta\,e(p)_+$ by Lemma~\ref{lem:Dpos}. If $\abs{T(p)}\ge R$, then $\norm{\Phi(p)}\le\vartheta_0(w(p)^{1/2}+CR^{-3}+C_R\eta)$, and $\norm{\Phi(p)}^2\le\frac{16}{27}\theta\,e(p)$ if $R$ is large and $\eta$ is small, because $\frac12<\frac{16}{27}$. As in Lemma~\ref{lem:Dpos} we get the first claim. For the second we have $\cF=0$, so $\beta=-(2\cB-\cG)^2/(8\cD)$, and we use \eqref{eq:bG}, $\norm Z\le C$ and $w+w'\le3(e+e')$.
\end{proof}

\begin{lemma}\label{lem:shells}
Let $\hat e$ be $e$ or $e_0$. For every $R$ and small $\eta$ and $\mu$ we have for $0<\abs K\le R$ and $0<\tau\le1$
\[
 \big\lvert\{p:\ \abs{\hat e(p)}+\abs{\hat e(p+K)}\le\tau\}\big\rvert\le\begin{cases}C\min(\tau,\tau^2/\abs K)&\text{if }\abs K\le1,\\C\tau^{3/2}&\text{if }\abs K\ge1.\end{cases}
\]
\end{lemma}
\begin{proof}
The set lies in $\{\abs p\le2\}$ for small $\eta$. The set where $\abs{\hat e(p)}\le\tau$ has at most the measure $C\tau$. This is the claim if $\tau\ge c\min(\abs K,1)$ with a fixed constant $c>0$. So we may assume that $\tau\le c\min(\abs K,1)$ with a small constant $c$. For $\abs u\le R+6$ the derivatives $w_1'(u)$ and $w_1''(u)$ differ from $2u$ and $2$ by at most $C_R\eta^2$, and $\abs{w_1'''(u)}\le C_R\eta^2$. We choose orthonormal coordinates $p=(x_1,x_2)$ with $x_2$ in the direction of $K$. The gradient of $w(p+K)-w(p)$ differs from $2K$ by at most $C_R\eta^2\abs K$, and its second derivatives are at most $C_R\eta^2\abs K$. So the part of a level set $\{w(p+K)-w(p)=\tau'\}$ in $\{\abs{x_1}\le3,\abs{x_2}\le3\}$ is a part of a graph $x_2=X(x_1)$, where $X$ has first and second derivatives of at most $C_R\eta^2$. On it $w$ is a function $V(x_1)$ with $V''\ge1$. So for $\abs{\tau'}\le\tau$ the set $\{x_1:\abs{V(x_1)-1}\le\tau\}$ has at most the length $C\tau^{1/2}$. If $\abs K\le1$, then $\abs{\tau'}\le c\abs K$, so $\abs{X(x_1)+\frac12\abs K}\le\frac14$ for small $\eta$. So $\abs{x_1}\ge\frac12$ and $\abs{V'(x_1)}\ge\frac12$ on this set, and its length is at most $C\tau$. We integrate over $\tau'$ with the density $C\abs K^{-1}$. For $\hat e=e_0$ the proof is the same with $\eta=0$.
\end{proof}

By integrating this over $\tau$ we get for $r=\abs{\hat e(p)}+\abs{\hat e(p+K)}$, $0<\tau_0\le\frac12$ and $\bar K=\min(\abs K,1)$
\begin{equation}\label{eq:shellint}
 \begin{gathered}
 \int_{\abs{p},\abs{p+K}\le2R}\frac{\dd p}r\le C_R\Big(1+\log\frac1{\bar K}\Big),\qquad\int_{r\le\tau_0\bar K}\frac{\bar K^4}r\dd p\le C\tau_0^{1/2}\bar K^4,\\
 \int_{\tau_0\bar K\le r,\ \abs p,\abs{p+K}\le2R}\frac{\bar K^4}{r^2}\dd p\le C_R\tau_0^{-1/2}\bar K^3 .
 \end{gathered}
\end{equation}

\subsection{Small and moderate \texorpdfstring{$K$}{K}}\label{sec:smallK}
Let $0<\abs K\le\frac12R$, $p'=p+K$, and let $\beta_0$ be the function \eqref{eq:J} of Section~\ref{sec:certificate}.

\emph{Near pairs.} We use the variables $T(p)$ and $T(p')$. In them $e,e',\cF,\cG,\cD$ are the functions of Section~\ref{sec:certificate}, and $\cB$ changes by $\frac\theta8(\abs{T(p)-T(p')}^2-w(p-p'))$, which is at most $C_R\eta^2\abs K^2$ in absolute value. The derivative of $\beta$ with respect to $\cB$ is $-(2\cF+2\cB-\cG)/(2\cD)$, which is at most $C+C_R\abs K^2/r$ in absolute value. So by \eqref{eq:shellint} this changes the integral of $\beta$ over the near pairs by at most $C_R\eta^2\bar K^2$. For $\beta_0$ we have
\begin{equation}\label{eq:roughbeta}
 \begin{gathered}
 \cF\le\tfrac12r,\qquad \cD_0\ge cr,\qquad\abs{2\cB-\cG}\le C_R\bar K^2,\\
 \abs{\beta_0(p,p+K)}\le C_R\big(\one(\min(\abs p,\abs{p+K})\le1)\,\bar K^2+r\,\one_{\rm io}+\bar K^4r^{-1}\big) ,
 \end{gathered}
\end{equation}
where $\one_{\rm io}$ is the indicator of the event that one of the points lies inside of the disk and the other one outside. The last bound follows from $\beta_0=-\cB-\cB^2/(2\cF)$ if both points lie in the disk, from $\beta_0=-(2\cB-\cG)^2/(8\cD_0)$ if both lie outside, and from the first three bounds otherwise. The set where $\one_{\rm io}=1$ has at most the measure $C\bar K$, and $r\le C_R\bar K$ on it. So the integral of $\abs{\beta_0}$ over $\abs p,\abs{p+K}\le R$ is at most $C_R\bar K^2$, and the Jacobian of $T$, which is $1+O(C_R\eta^2)$, changes the integral by at most $C_R\eta^2\bar K^2$. Moreover, in the variable $p$ for $T(p)$, the second point is $p+K+k(p)$ with
\[
 k(p)=T\big(T^{-1}(p)+K\big)-p-K,\qquad\abs{k(p)}\le\epsilon\abs K,\qquad\epsilon=C_R\eta^2 .
\]
We claim that for this function $k$
\begin{equation}\label{eq:shift}
 \int_{\abs p\le R}\abs{\beta_0(p,p+K+k(p))-\beta_0(p,p+K)}\dd p\le C_R\,\epsilon^{1/2}\,\bar K^2 .
\end{equation}
The sets $\{\abs{p+K+k(p)}\le R\}$ and $\{\abs{p+K}\le R\}$ differ by a set of measure $C_R\epsilon\bar K$, on which $\abs{\beta_0}\le C_R\bar K^2$. So the near pairs give the integral of $\beta_0(p,p+K)$ over $\{\abs p,\abs{p+K}\le R\}$ up to an error of at most $C_R\eta\bar K^2$.

To prove \eqref{eq:shift} let $\tilde \cF,\tilde \cB,\tilde \cG,\tilde \cD,\tilde r$ be the values for the pair $(p,p+K+k(p))$. The functions $e_0$, $(e_0)_-$ and $\Phi_0$ are Lipschitz continuous on bounded sets. So
\begin{equation}\label{eq:lipschitz}
 \abs{\tilde \cF-\cF}+\abs{\tilde \cD-\cD}+\abs{\tilde r-r}\le C_R\epsilon\bar K,\qquad\abs{\tilde \cB-\cB}+\abs{\tilde \cG-\cG}\le C_R\epsilon\bar K^2 .
\end{equation}
Let $M_1$ be a large constant that depends on $R$.

\emph{(i) The set $\{r\le M_1\epsilon\bar K\}$.} Here also $\tilde r\le2M_1\epsilon\bar K$. We estimate the two functions in \eqref{eq:shift} separately. For the first one we go back to the original variable $T^{-1}(p)$. There the two points differ by $K$, and $\tilde r$ is the sum $\abs{e(p)}+\abs{e(p+K)}$ for the function $e=w-1$. By Lemma~\ref{lem:shells}, \eqref{eq:shellint} and \eqref{eq:roughbeta} both integrals are at most $C_R\epsilon^{1/2}\bar K^2$.

\emph{(ii) The set $\{r>M_1\epsilon\bar K\}$.} Here $\frac12r\le\tilde r\le2r$. If both points $p+K$ and $p+K+k(p)$ and the point $p$ lie in the disk, we use $\beta_0=-\cB-\cB^2/(2\cF)$, and if all three lie outside, $\beta_0=-(2\cB-\cG)^2/(8\cD_0)$. By \eqref{eq:roughbeta} and \eqref{eq:lipschitz} the change of $\beta_0$ is at most
\[
 C_R\Big(\epsilon\bar K^2+\frac{\epsilon\bar K^4}r+\frac{\epsilon\bar K^5}{r^2}\Big),
\]
and its integral is at most $C_R\epsilon^{1/2}\bar K^2$ by \eqref{eq:shellint}. In the other cases $p$ and one of the two other points lie on different sides of the circle. This set has at most the measure $C_R\bar K$, and by \eqref{eq:roughbeta} and \eqref{eq:lipschitz} the change is at most $C_R\epsilon\bar K(1+\bar K^2r^{-1}+\bar K^4r^{-2})$. Since $\bar K^2r^{-1}\le1+\bar K^4r^{-2}$, its integral is at most $C_R\epsilon^{1/2}\bar K^2$ as well. This proves \eqref{eq:shift}.

\emph{Other pairs.} Both points are outside of the disk, so Lemma~\ref{lem:Dlattice} applies, to $\beta$ and in the same way to $\beta_0$. By \eqref{eq:map} and Lemma~\ref{lem:q}, $\norm Z\le C\abs K(1+\abs p)^{-4}+C\abs K(R')^{-4}\one(\abs p\le3R')+C_R\eta\min(\abs K,1)\one(\abs p\le4R)$ for $\abs K\le1$, and $\norm Z\le C(1+\abs p)^{-3}+C(1+\abs{p'})^{-3}+C_R\eta\big(\one(\abs p\le 4R)+\one(\abs{p'}\le4R)\big)$ for all $K$. So the integral of $\norm Z^2$ over these pairs is at most $CR^{-4}\bar K^2+C_R\eta^2\bar K^2$. Together with Proposition~\ref{prop:certificate} we get
\[
 \Xi(K)\ge \Xi_0(K)-CR^{-4}\bar K^2-C_R\,\eta\,\bar K^2\ge\tfrac12c_0\bar K^2,\qquad c_0=\tfrac18\rho_0h_0 ,
\]
if first $R$ is large and then $\eta$ is small.

\subsection{Large \texorpdfstring{$K$}{K}}\label{sec:largeK}
Let $\abs K\ge\frac12R$, and let $R_1=R^{1/2}$. Pairs with $\abs{p},\abs{p'}\ge R_1$ contribute at least $-CR_1^{-4}-C_R\eta^2$ to $\Xi(K)$, by Lemma~\ref{lem:Dlattice} and the bound for $\norm Z$ above. In the other pairs one point has a distance less than $R_1$ from the origin. By symmetry we take $\abs p\le R_1$ and count twice. Then $\norm{q(p')}\ge c_{n_0}^{1/2}\frac R4$ by Lemma~\ref{lem:q}(a), and $R_1/\norm{q(p')}\to0$ as $R\to\infty$. So as $R\to\infty$ and then $\eta\to0$, $\mu\to0$
\[
 \cF=\tfrac12e(p)_-,\qquad \cD=\tfrac12(1-\theta)\norm{q(p')}^2(1+o(1)),\qquad Z=-\vartheta_0\,j(\rho(T(p)))+o(1),
\]
where the $o(1)$ in the last formula is at most $C_{n_0}R^{-3}+C_R\eta$. With \eqref{eq:bG} we get
\[
 \beta(p,p')=\frac14e(p)_--\frac{\theta^2}{16(1-\theta)}\big(\rho(T(p))\cdot y\big)^2+\beta_1(p,p'),\qquad y_a=\frac{\int{\rm Im}\,q(p')_{\sigma,a}\dd\varpi(\sigma)}{\norm{q(p')}} ,
\]
where the integral of $\abs{\beta_1(p,p+K)}$ over $\abs p\le R_1$ is $o(1)$. In the cross term of $q(p)$ and $Z$ we use here that $\norm{q(p)}\abs{\rho(T(p))}\le C\abs p(1+\abs p)^{-3}$, whose square is integrable, and that it is divided by $\norm{q(p')}$. We have $\abs y\le1$ by the Cauchy--Schwarz inequality. The vector $y$ depends on $p'=p+K$, but for $\abs p\le R_2$ it is constant up to $o(1)$, for every fixed $R_2$, and the part with $\abs p\ge R_2$ contributes at most $CR_2^{-4}$. Since $\rho(p)$ is a multiple of $p$ that depends only on $\abs p$, the average of $(\rho\cdot y)^2$ over the directions of $p$ is $\frac12\abs\rho^2\abs y^2$. So
\[
 \Xi(K)\ge\frac12\int(\abs p^2-1)_-\dd p-\frac{\theta^2}{16(1-\theta)}\int\abs{\rho(p)}^2\dd p-o(1)=\frac{\rho_0}4\Big(1-\frac{\theta^2}{4(1-\theta)}\Big)-o(1) .
\]
Here we used $\int(\abs p^2-1)_-\dd p=\frac12\rho_0$ and $\int\abs\rho^2\dd p=\rho_0$. The number in the bracket is $0.847$. So $\Xi(K)>0$ for $\abs K\ge\frac12R$. This completes the proof of Proposition~\ref{prop:bounded}. The same calculation without the lattice gives the limit of $\frac14\abs K^2\overline\Xi(K)=2\Xi_0(K)/\rho_0$ that is stated in Appendix~\ref{sec:interval}. \qed

\section{Flipped spins and walls}\label{app:walls}

\begin{proof}[Proof of Lemma~\ref{lem:isolated}]
Let $Q=Q(y)$, let $h_1=Mu$ on $Q$, $g_1=u-h_1$ on $Q\setminus\{y\}$ and $g_1(y)=0$. Then $g_1=0$ on $\partial Q$. Let $\cE'$ be the energy on the bonds of $Q$ without $y$, and $\cE$ the energy on all bonds of $Q$. Since $h_1$ is harmonic and $g_1$ vanishes on $\partial Q$, the inner product of their gradients on all bonds of $Q$ is zero. So on the bonds without $y$ it is minus the sum over the four bonds at $y$, that is, minus the sum of $\ip{h_1(z)-h_1(y)}{g_1(z)}$ over the four neighbors $z$ of $y$. Since the sum of $h_1(z)-h_1(y)$ is zero, we may subtract from $g_1(z)$ the mean of its values at the four neighbors. The neighbors are connected by paths in $Q\setminus\{y\}$ of bounded length. So the inner product is at most $C\,m\,\cE'(g_1)^{1/2}$, where $m$ is the largest value of $\norm{\nabla h_1}$ at $y$. Estimates for harmonic functions give $m^2\le Cb^{-2}\cE(h_1)$. So
\[
 \cE'(u)\ge\Big(1-\frac C{\delta b^2}\Big)\cE(h_1)+\Big(1-\frac\delta4\Big)\cE'(g_1) .
\]
By Lemma~\ref{lem:dipole}, $\cE'(g_1)\ge\kappa_0\sum_a\norm{g_1(y+e_a)-g_1(y-e_a)}^2$, and the difference to the same expression with $u$ is again controlled by $m$. This proves the first claim. For \eqref{eq:Mdiff} we give $g_1$ at $y$ the mean of its values at the neighbors. This increases the energy at most to $C\cE'(g_1)$, and Poincar\'e's inequality gives $\sum_{Q\setminus\{y\}}\norm{g_1}^2\le Cb^2\cE'(g_1)\le Cb^2\cE'(u)$. Moreover $\norm{h_1(y)}^2\le Cb^{-2}\sum_{Q\setminus\{y\}}\norm{h_1}^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:walls}]
This is proved as Propositions 4.1 and 4.2 of \cite{I}, which hold for $d=2$. For \eqref{eq:marks} there are two additional reasons for a mark. In both we may assume that there is no hole of $\hat X$ in the cell of $x$ or in its neighbors. The first is a cell $D$, equal or next to the cell of $x$, with $\abs{B_D}>\varkappa^2\abs D$. By \cite[Lemma 3.4]{I} the projection onto these labels is at most $C\varkappa^{-2}l^{-4}\sum_{\{p,q\}\subset D}P_{pq}$. The second is that $\abs{B_D}\le\varkappa^2\abs D$ and $\abs{B_{D'}}\le\varkappa^2\abs{D'}$, but more than $\varkappa l$ flipped sites lie near the wall. By \cite[Lemma 3.2(a)]{I} the integral over these labels is at most $(\varkappa l)^{-1}Cl^{-2}\sum_{y,p}P_{yp}$, where $y$ runs over the at most $C_bl$ sites near the wall and $p$ over the sites of the cell. For a fixed vector $y-x$ the site $y$ is near a wall only for a fraction $C_b/l$ of the translations of the partition. So on average at most $C_bl^3$ pairs of vectors $y-x$, $p-x$ occur. In both cases the sums over $x$ are bounded with \cite[Lemma 2.1]{I} by $C_\varkappa l^2k$.

For \eqref{eq:walls} we multiply the inequality of \cite[Proposition 4.2]{I} with $w=w_0$ by $2$, and note that by \cite[(4.2)]{I} its error is on average at most $Cw_0l^{-1}[(\varkappa^2+l^{-2})l^2k+l^{-4}h]\le C\delta^{-3}[(\varkappa^2+l^{-2})k+l^{-6}h]$. This is at most $\delta k+\delta^4\varepsilon^2h$ for small $\varepsilon$, by \eqref{eq:window}.
\end{proof}

\section{The direction of a cell}\label{app:direction}

\subsection{The weight and the energy of \texorpdfstring{$N_D$}{ND}}
\begin{lemma}\label{lem:N}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item The integral of $\norm{N_D(x)}^2$ over all labels with $\abs{B_D}\le\frac18\abs D$ is at most $Cl^{-2}\norm{f(\hat X;x)}^2$.
\item Let $\langle x,y\rangle$ be a bond inside of a cell, $D$ or another one. For both kinds of hops in \eqref{eq:incell} the same formula holds for $N_D$ in place of $f_\omega$, with an energy of at most $Cl^{-2}\norm{f(\hat X;y)-U_{yx}f(\hat X;x)}^2$ after integration over the labels.
\item Let $\langle x,y\rangle$ be a bond between two neighboring cells $D_1\ni x$ and $D_2\ni y$, and $D=D_1$ or $D=D_2$. Let $s$ be the spin that moves in the hop. The integral of $\norm{N_D(y)-\pi_{xy}N_D(x)}^2$ over the labels for which the bond is weak is at most
\[
 Cl^{-2}\norm{f(\hat X;y)-U_{yx}f(\hat X;x)}^2+Cl^{-4}\Big\langle f(\hat X;z),\Big[1+\sum_pP_{sp}+l^{-2}\sum_{\{p,q\}}P_{pq}\Big]f(\hat X;z)\Big\rangle ,
\]
where $z=x$ if $D=D_1$ and $z=y$ if $D=D_2$, and $p,q$ run over the spins in $D_1\cup D_2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) On the vectors of spin $j$ and weight $j$ we have $\Sb^-_AP_jW_\nu(\chi)\Sb^+_A=2j\,P_jW_{\nu+1}(\chi)$, where $W_\nu(\chi)$ is the projection onto the states with $\nu$ flipped spins. The sum over $B$ of the operators $\kb v$ for the vectors $v$ in \eqref{eq:N} is therefore $\frac{2j+1}{2j}P_jW_{\nu+1}(\chi)$, and its integral over $\chi$ is $\frac1{2j}P_j$. The labels of the other cells resolve the identity.

(b) $U_{yx}$ only renames a site and commutes with $P_j$ and $\Sb^-$. So the overlap of $f(\hat X;y)-U_{yx}f(\hat X;x)$ with the vector in \eqref{eq:N} is the difference of the values of $N_D$, for the labels that belong to each other. Now use (a).

(c) Let first $D=D_1$. We write $\chi=\chi_{D_1}$, $\chi'=\chi_{D_2}$, $B,B'$ for the sets of flipped sites, $A=D_1\setminus\{x\}$, $A'=D_2\setminus\{y\}$, $j=\frac12\abs A-\abs B$, $j'=\frac12\abs{A'}-\abs{B'}$. If the hole is at $x$, the spin $s$ belongs to $D_2$, and if the hole is at $y$, it belongs to $D_1$. So the vectors in \eqref{eq:N} are
\begin{align*}
 \text{hole at }y:\quad&\frac{((2j+2)(2j'+1))^{1/2}}{2j+1}\,\Sb^-_{A\cup s}P_{j+\frac12}(\chi_B\otimes\chi_s)\otimes P_{j'}\chi'_{B'},\\
 \text{hole at }x:\quad&\frac{((2j+1)(2j'+2))^{1/2}}{2j}\,\Sb^-_AP_j\chi_B\otimes P_{j'+\frac12}(\chi'_{B'}\otimes\chi'_s) .
\end{align*}
By \cite[Lemma 3.5]{I} we have $P_{j+\frac12}(\chi_B\otimes\chi_s)=P_j\chi_B\otimes\chi_s+\frac1{2j+3}v_B\otimes\chi_s-\frac{2j+2}{2j+3}u_B\otimes\chi_s^\perp$ with $v_B=P_{j+1}\chi_B$ and $v_B=\Sb^-_Au_B$. Since $\Sb^-_{A\cup s}=\Sb^-_A+\Sb^-_s$ and $\Sb^-_s\chi_s^\perp=0$,
\begin{equation}\label{eq:lower}
 \Sb^-_{A\cup s}P_{j+\frac12}(\chi_B\otimes\chi_s)=\Sb^-_AP_j\chi_B\otimes\chi_s+P_j\chi_B\otimes\chi_s^\perp+\frac{\Sb^-_Av_B\otimes\chi_s}{2j+3}-\frac{2j+1}{2j+3}\,v_B\otimes\chi_s^\perp .
\end{equation}
The first term on the right is the main term. We estimate the integrals over $\chi,\chi'$ of the sums over $B,B'$ of the operators $\kb v$ for the other three parts $v$, including the prefactor. The sum of $\kb{P_j\chi_B}$ is $P_jW_\nu(\chi)$, with the integral $\frac1{2j+1}P_j$, and the sum of $\kb{v_B}$ is $P_{j+1}W_\nu(\chi)$, with the integral $\frac1{2j+3}P_{j+1}$. Moreover $\Sb^-_AP_{j+1}W_\nu(\chi)\Sb^+_A=(4j+2)P_{j+1}W_{\nu+1}(\chi)$. So the three parts give at most $Cj^{-2}$, $Cj^{-3}$ and $Cj^{-2}$, that is, at most $Cl^{-4}$.

In the main term we insert $\chi=\ip{\chi'}\chi\chi'+\ip{\chi'^\perp}\chi\chi'^\perp$. The part with $\chi'^\perp_s$ gives at most
\[
 \frac C{2j}P_j\otimes(2j'+1)\int P_{j'}W_{\nu'}(\chi')\otimes\kb{\chi'^\perp}_s\dd\chi'\le Cl^{-2}\Big(Cl^{-2}+Cl^{-2}\sum_{p\in A'}P_{sp}\Big)
\]
by \cite[Lemma 3.2(b)]{I}. In the part with $\chi'_s$ we replace $P_{j'}\chi'_{B'}\otimes\chi'_s$ by $P_{j'+\frac12}(\chi'_{B'}\otimes\chi'_s)$, and the errors are estimated in the same way with \cite[(3.3), Lemma 3.2(b)]{I} by $Cl^{-2}(l^{-4}+l^{-4}\sum_pP_{sp})$. What remains is the vector for the hole at $x$ times $\ip{\chi'}\chi$ and a factor $1+O(l^{-2})$. In the inner product with $U_{yx}f(\hat X;x)$ this is $\ip\chi{\chi'}N_D(x)$. It differs from $\pi_{xy}N_D(x)$ by at most $t\norm{N_D(x)}$. Since $t^2\le t$, and by the bound for $G^\flat$ in \cite[Lemma 3.3]{I}, the integral of $t^2\norm{N_D(x)}^2$ is at most $Cl^{-2}\cdot l^{-2}(m+1)$ on the states for which the total spin of $D_1\cup D_2$ is smaller by $m$ than its largest value for given spins of the two cells, and $m\le Cl^{-2}\sum P_{pq}$ by \cite[Lemma 3.4]{I}. Together with (a) for $f(\hat X;y)-U_{yx}f(\hat X;x)$ this proves the claim. For $D=D_2$ we exchange the roles of $x$ and $y$ and of the two cells.
\end{proof}

We sum (a) and (c) over $x$, $\hat X$ and $i$. For a given bond the fraction of the translations for which it is a wall bond is at most $1/l$. With \cite[Lemma 2.1]{I} we get
\begin{equation}\label{eq:Nwall}
 \E_{\rm tr}\sum_i\sum_{\hat X}\int\sum_{\rm weak}\sum_D\norm{\nabla^\omega N_D}^2\dd\omega\le C\big(l^{-2}k+l^{-1}k+l^{-5}h\big),
\end{equation}
where $\sum_D$ is the sum over the two cells at the bond and $(\nabla^\omega N_D)(x)=N_D(y)-\pi_{xy}N_D(x)$. Similarly, for a fixed number $m$, let $\cM_m$ be the set of sites $x$ that have a distance of at most $m$ from one of the two lines that divide their cell into halves. Then
\begin{equation}\label{eq:planes}
 \E_{\rm tr}\sum_i\sum_{\hat X}\sum_{x\in\cM_m}\norm{f(\hat X;x)}^2\le\frac{C_m}l\,h .
\end{equation}

\subsection{The singlet of two spins in neighboring cells}
We write $f_{B,B'}$ for $f_\omega$. Let $t=t(\chi,\chi')$. The other notation is that of Section~\ref{sec:jump}.
\begin{lemma}\label{lem:singlet}
Let $z,s,s'$ be different sites with $s\in D$, $s'\in D'$, $z\in D\cup D'$, and assume that there is no hole of $\hat X$ in $D\cup D'$. For $s\notin B$, $s'\notin B'$, $\abs B\le\frac18\abs D$, $\abs{B'}\le\frac18\abs{D'}$ let $r_{B,B'}(z)$ be
\begin{equation}\label{eq:singlet}
 \ip{\chi'^\perp}\chi f_{B,B'}(z)+\ip\chi{\chi'}\big(f_{B+s,B'}(z)+N_D(z)\big)-\ip{\chi'}\chi\big(f_{B,B'+s'}(z)+N_{D'}(z)\big) .
\end{equation}
The integral of $\one(t\le\varkappa^2)\norm{r_{B,B'}(z)}^2$ over $\chi,\chi'$, summed over $B,B'$, is at most
\begin{equation}\label{eq:rest}
 C\,\Big\langle f(z),\Big[P_{ss'}+(\varkappa^2+l^{-2})\,l^{-2}\sum_{r}\big(P_{sr}+P_{s'r}\big)+l^{-4}\Big]f(z)\Big\rangle .
\end{equation}
Here $r$ runs over the sites of $D\cup D'$, $f(z)=f(\hat X;z)$, and the other cells are suppressed.
\end{lemma}
\begin{proof}
This is \cite[Lemma 8.3]{II}, with one term evaluated exactly. Let $A=D\setminus\{z\}$ and $A'=D'\setminus\{z\}$ be the sets of spins, $A_0=A\setminus\{s\}$, $A_0'=A'\setminus\{s'\}$, $j=\frac12\abs A-\abs B$, $j'=\frac12\abs{A'}-\abs{B'}$. The numbers $2j$ and $2j'$ are between $cl^2$ and $Cl^2$. Let $\Upsilon=P_{j-\frac12}\chi_B\otimes P_{j'-\frac12}\chi'_{B'}$, a vector for the spins in $A_0\cup A'_0$, and let $\sigma=\frac1{\sqrt2}\sum\epsilon_{ab}\,e_a\otimes e_b$ be the singlet of $s$ and $s'$. By \cite[Lemma 3.1]{I} the vectors $(2j)^{1/2}(2j')^{1/2}\Upsilon$ resolve a projection. So the integral and the sum of $4jj'\norm{\ip{\Upsilon\otimes\sigma}{f(z)}}^2$ is at most $\ip{f(z)}{P_{ss'}f(z)}$.

We have $\sqrt2\,\sigma=a_{00}\,\chi_s\chi'_{s'}+a_{10}\,\chi^\perp_s\chi'_{s'}+a_{01}\,\chi_s\chi'^\perp_{s'}+a_{11}\,\chi^\perp_s\chi'^\perp_{s'}$ with $\bar a_{00}=\chi^{\mathsf T}\epsilon\chi'$, and similarly for the others. By \eqref{eq:perprules}
\[
 \bar a_{00}=\ip{\chi'^\perp}\chi,\qquad\bar a_{10}=\ip{\chi'^\perp}{\chi^\perp}=\ip\chi{\chi'},\qquad\bar a_{01}=-\ip{\chi'}\chi,\qquad\abs{a_{11}}^2=t .
\]
By \cite[Lemma 3.5]{I}, applied to $A_0$ and the spin $s$,
\begin{align}
 P_{j-\frac12}\chi_B\otimes\chi_s&=P_j\chi_B-\frac1{2j+2}\,v_B\otimes\chi_s+\frac{2j+1}{2j+2}\,u_B\otimes\chi_s^\perp,\label{eq:exp1}\\
 P_{j-\frac12}\chi_B\otimes\chi_s^\perp&=P_{j-1}\chi_{B+s}+\frac1{2j}\,\Sb^-_A\big(P_{j-\frac12}\chi_B\otimes\chi_s\big).\label{eq:exp2}
\end{align}
Here $v_B=P_{j+\frac12}\chi_B$ and $u_B=(2j+1)^{-1}\Sb^+_{A_0}v_B$ on $A_0$, so that $v_B=\Sb^-_{A_0}u_B$, and on the right sides $P_j\chi_B$ and $P_{j-1}\chi_{B+s}$ are formed in $A$. We insert \eqref{eq:exp1} into the last term of \eqref{eq:exp2} and use $\Sb^-_A=\Sb^-_{A_0}+\Sb^-_s$ and $\Sb^-_s\chi_s^\perp=0$. This gives
\begin{equation}\label{eq:exp3}
 P_{j-\frac12}\chi_B\otimes\chi_s^\perp=P_{j-1}\chi_{B+s}+\frac1{2j}\,\Sb^-_AP_j\chi_B+\frac{v_B\otimes\chi_s^\perp}{2j+2}-\frac{\Sb^-_{A_0}v_B\otimes\chi_s}{2j(2j+2)} .
\end{equation}
The second term on the right does not depend on $s$. After multiplication with $((2j+1)(2j'+1))^{1/2}$ and with $P_{j'}\chi'_{B'}$ its inner product with $f(z)$ is $N_D(z)$. The leading terms are now $a_{00}P_j\chi_B\otimes P_{j'}\chi'_{B'}$, $a_{10}$ times the sum of the first two terms of \eqref{eq:exp3} and $P_{j'}\chi'_{B'}$, and the same with $a_{01}$. Their inner products with $f(z)$ give \eqref{eq:singlet}, up to factors $1+O(l^{-2})$. So $r_{B,B'}(z)$ is the inner product of $f(z)$ with $(2(2j+1)(2j'+1))^{1/2}\,\Upsilon\otimes\sigma$, which was estimated above, minus the inner products of $f(z)$ with the other terms of the expansion and with the corrections from these factors. We give bounds for the integrals of the corresponding operators $\kb v$.
\begin{itemize}[leftmargin=1.4em]
\item The factors $1+O(l^{-2})$ and the terms with $v_B$ or $v'_{B'}$ in \eqref{eq:exp1} contribute at most $Cl^{-4}$, by the first formula in \cite[(3.3)]{I}.
\item The terms with $u_B\otimes\chi_s^\perp$ or $u'_{B'}\otimes\chi'^\perp_{s'}$ in \eqref{eq:exp1} contribute at most $Cl^{-2}(l^{-2}+l^{-2}\sum_rP_{sr})$, or the same with $s'$, by the second formula in \cite[(3.3)]{I} and \cite[Lemma 3.2(b)]{I}.
\item The last two terms of \eqref{eq:exp3} contribute at most $Cl^{-4}$, because the sum of $\kb{v_B}$ over $B$ is $P_{j+\frac12}W_\nu(\chi)$, with the integral $\frac1{2j+2}P_{j+\frac12}$, and $\Sb^-_{A_0}P_{j+\frac12}W_\nu(\chi)\Sb^+_{A_0}=4j\,P_{j+\frac12}W_{\nu+1}(\chi)$.
\item The term with $a_{11}$ contains the product of \eqref{eq:exp3} and of the same formula for $D'$. Here $\abs{a_{11}}^2=t\le\varkappa^2$. The operators $\kb v$ for the vectors $v=(2j+1)^{1/2}P_{j-1}\chi_{B+s}$ integrate to at most $Cl^{-2}\sum_rP_{sr}$ by \cite[Lemma 3.2(a)]{I}, and those for $v=\frac{(2j+1)^{1/2}}{2j}\Sb^-_AP_j\chi_B$ to at most $Cl^{-2}$. The operators for $D$ and for $D'$ commute. So the product of the first terms gives at most $C\varkappa^2l^{-2}\sum_rP_{sr}$, a product of a first and a second term at most $Cl^{-4}\sum_r(P_{sr}+P_{s'r})$, and the product of the second terms $Cl^{-4}$.
\end{itemize}
In the other products of two small terms we use one of these bounds, and for the other cell the fact that the vectors resolve at most the identity.
\end{proof}

In \cite{II} the second term of \eqref{eq:exp3} was estimated by its norm. This gave $l^{-d}$ in place of $l^{-2d}$ in \eqref{eq:rest}. If the phases of $\chi_D,\chi_{D'}$ are changed, the function $\cJ_{DD'}(x)$ in \eqref{eq:Jump} is multiplied by a phase that is constant on $D$ and constant on $D'$. The two constants can be different.

\section{The energy of the jumps}\label{sec:angle}

\subsection{Moving the hole}
Fix a cell $D$ that contains no hole of $\hat X$, the label $\chi_D$, the labels of the other cells and $\nu\ge0$. We consider the graph whose vertices are the pairs $(z,B)$, $z\in D$, $B\subset D\setminus\{z\}$, $\abs B=\nu$, and whose edges are the hops of the hole $z$ inside $D$. By \eqref{eq:incell} the sum of $\norm{f_B(z)-f_{B'}(z')}^2$ over the edges is a part of $\mathcal K_i$. Let $k_D$ be this part, integrated over $\chi_D$ and summed over all $\nu\ge0$.

The next two lemmas are the versions for $d=2$ of Lemmas 8.1 and 8.5 in \cite{II}. We give the proofs in full, because the energy of the jumps depends on them.

\begin{lemma}\label{lem:paths}
Let $x,x'\in D$, and let $\mathcal P$ be a fixed shortest lattice path in $D$ from $x$ to $x'$ within distance $2$ of the straight segment $[x,x']$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For all $B$ with $x,x'\notin B$ there is a path in the graph from $(x,B)$ to $(x',B)$ with at most $C(\abs{x-x'}+1)$ edges.
\item Let $s,s'\in D$ lie on one line in the direction $e_a$, with $x=s+e_a$ and $x'=s'+e_a$. For all $B$ with $s,s',x,x'\notin B$ there is a path in the graph with $\abs B+1$ flipped sites from $(x,B+s)$ to $(x',B+s')$ with at most $C(\abs{x-x'}+1)$ edges.
\end{enumerate}
In both cases the hole stays within distance $C$ of $\mathcal P$, and at every vertex $(z,\tilde B)$ of the path every site of $B$ has a distance of at most $C$ from $\tilde B\cup\{z\}$, with a map from $B$ to $\tilde B\cup\{z\}$ that takes every value at most $C$ times. For given $x$ and $x'$ a given edge occurs in the paths of at most $C$ sets $B$.
\end{lemma}
\begin{proof}
Let $p_0=x,p_1,\dots,p_m=x'$ be the sites of $\mathcal P$. So $m\le2\abs{x-x'}$.

\emph{Motions in a block.} A block is a set of $2\times3$ or $3\times2$ sites in $D$. Three consecutive sites of $\mathcal P$ lie on a line or form a corner. In both cases they lie in a block, because the sides of $D$ are at least $l\ge3$. If a hole moves in a block and returns to its place, it can produce every even permutation of the five spins of the block \cite{Wilson}. At least two of the five spins are both flipped or both not flipped, and their exchange does not change the set of flipped sites. So for every permutation of the six sites of the block, that is, every prescribed new place of the hole and of the five spins, there are at most $C$ steps of the hole in the block after which the hole and the set of flipped sites are as prescribed. We call this a \emph{motion}, and we fix the steps once and for all for every block, every permutation and every set of flipped sites in the block. The result of a motion is given by a permutation of the sites that does not depend on the flipped sites. Only the steps in between depend on them. A single step of the hole is also a motion.

(a) For $x=x'$ we take the empty path. Otherwise, at the beginning the hole is at $p_0$, and the spin $u$ at $p_m$ is not flipped. The hole makes three passes. In the first one it goes along $\mathcal P$ to $p_m$. This shifts all spins on $\mathcal P$ by one place towards $p_0$, and $u$ is now at $p_{m-1}$. In the second pass the hole goes back to $p_1$ and carries $u$ along: if the hole is at $p_i$ and $u$ at $p_{i-1}$, a motion in a block brings $u$ to $p_{i-2}$, the hole to $p_{i-1}$ and the spin from $p_{i-2}$ to $p_i$, and leaves the other spins of the block where they are. At the end $u$ is at $p_0$, the hole at $p_1$, and the spins that were at $p_1,\dots,p_{m-1}$ at the beginning are at $p_2,\dots,p_m$. In the third pass the hole goes along $\mathcal P$ from $p_1$ to $p_m$ and shifts them back. So the hole is at $p_m$, $u$ is at $p_0$, and all other spins are where they were. Since $x,x'\notin B$, the set of flipped sites is $B$.

(b) For $s'=s$ there is nothing to do. If $s'=s-e_a$, then $x'=s$, and one motion in a block that contains $s'$, $s$ and $x$ is enough. In all other cases $x'\notin B+s$, and by (a) we first move the hole to $x'$ with the flipped sites $B+s$. Now let $u$ be the spin at $s'$, which is not flipped, and $v$ the flipped spin at $s$. We have to exchange them.

First let $s'=s+je_a$ with $j\ge1$. The hole at $x'=s'+e_a$ carries $u$ along the line to $s$, as in the second pass of (a), and is then at $s+e_a$. This shifts $v$ and the spins between $s$ and $s'$ by two places in the direction $e_a$, so $v$ is at $s+2e_a$. In the same way the hole then carries $v$ in the direction $e_a$ to $s'+e_a$, and is then at $s'$. This shifts the spins in between back by two places. One more step of the hole to $x'$ brings $v$ to $s'$.

Now let $s'=s-je_a$ with $j\ge2$. Then $x'$ lies between $s'$ and $s$. The hole makes one step from $x'$ to $s'$, which brings $u$ to $x'$. It carries $u$ in the direction $e_a$ to $s$, and is then at $s-e_a$, while $v$ is at $s-2e_a$. In the same way it carries $v$ to $s'$, and is then at $x'$. The spins in between are again shifted by two places and back.

\emph{Length and position.} In both parts there are at most $C(m+1)$ motions. Each of them has at most $C$ steps and takes place in a block near $\mathcal P$. Whenever a motion is completed, the image of every site of $B$ under the permutations of the completed motions is at most two places away from this site. During a motion the flipped sites of the block stay in the block, and those outside of the block do not change. So we map the at most five sites of $B$ whose images are in the block to $z$, and the other sites of $B$ to their images.

\emph{The number of sets $B$.} Let $x$, $x'$ and an edge at $(z,\tilde B)$ be given. In every pass the hole visits a place on $\mathcal P$ or on the line at most once. So $z$ lies in the blocks of at most $C$ motions. Suppose that the edge belongs to the $i$-th motion. The set of flipped sites before this motion differs from $\tilde B$ only in the block, so there are at most $2^6$ possibilities for it. This set is the image of $B$ in (a), or of $B+s$ in (b), under a permutation of the sites that depends only on $x$, $x'$ and $i$. So it determines $B$.
\end{proof}

The second lemma counts how often a hop is used if we average over many paths on one line. We call a site $s\in D\setminus B$ that is isolated from $B$ an \emph{isolated site} for $B$, and write $m_B$, $d_B$ for $m^a_B$, $d^a_B$. For a line in the direction $e_a$ through $D$ let $I_0$ be the interval of its sites in $D$ with distance larger than $2b$ from the walls perpendicular to $e_a$. We extend $I_0$ by reflection at its ends to an interval of three times the length. A site of the extended interval stands for its mirror image in $I_0$. So every site of $I_0$ has at most three copies, and the distance of two copies is at least the distance of the sites. For a copy $u$ we also write $u$ for its site in $I_0$, for example in $(u+e_a,B+u)$. Dyadic intervals are the intervals of one fixed dyadic partition of the extended line.

\begin{lemma}\label{lem:counting}
Let $0\le q_1\le q_2$. For every line and every $B$ let a set of pairs $(I_1,I_2)$ of neighboring intervals be given, where $I_2$ is dyadic of length $2^{q_2}$, and $I_1$ is dyadic of length $2^{q_1}$, or a single site if $q_1=0$. Let $\hat I_i\supset I_i$ be the dyadic interval of twice the length, or $\hat I_1=I_1$ if $I_1$ is a single site, and let $U_i\subset\hat I_i$ be sets of copies of isolated sites for $B$ with $\abs{U_i}\ge c2^{q_i}$. The intervals and the sets may depend on $B$ and on the line. Let $\cE_B(I_1,I_2)$ be the average over $u\in U_1$, $u'\in U_2$ of the energy on the edges of the path of Lemma~\ref{lem:paths}(b) from $(u+e_a,B+u)$ to $(u'+e_a,B+u')$, together with $\norm{d_B(u)}^2+\norm{d_B(u')}^2$. Then the sum of $\cE_B(I_1,I_2)$ over the lines, over $B$ and over the pairs, integrated over $\chi_D$, is at most $Ck_D$.
\end{lemma}
\begin{proof}
\emph{(i) Edges.} Consider an edge at $(z,\tilde B)$, and suppose that it lies on the path for some $B$, $(I_1,I_2)$, $u,u'$. By Lemma~\ref{lem:paths} the site $z$ has distance at most $C$ from the segment between the sites $u$ and $u'$. So $z$ determines the line up to $C$ possibilities. The segment is contained in the mirror image of the smallest interval that contains $\hat I_1$ and $\hat I_2$. So one of the at most three copies of the site of $I_0$ nearest to $z$ has distance at most $C2^{q_2}$ from $\hat I_2$. Therefore $\hat I_2$ is one of at most $C$ dyadic intervals of length $2^{q_2+1}$. Then $I_2$ is one of its two halves, and $I_1$ is one of the two neighbors of $I_2$ with the given length. So at most $C$ pairs $(I_1,I_2)$ are possible, for all $B$ together. Now fix such a pair. For given $u\in\hat I_1$ and $u'\in\hat I_2$ the edge lies on the paths of at most $C$ sets $B$, by Lemma~\ref{lem:paths}. For each of them the energy on the edge enters $\cE_B(I_1,I_2)$ with the factor $\abs{U_1}^{-1}\abs{U_2}^{-1}\le C2^{-q_1-q_2}$. There are at most $4\cdot2^{q_1+q_2}$ pairs $u,u'$. So the total factor of the energy on the edge is at most $C$.

\emph{(ii) Dipoles.} Fix $B$ and an isolated site $s$. It has at most three copies $u$, and $u\in\hat I_1$ is possible for at most $C$ pairs $(I_1,I_2)$. In each of them $\norm{d_B(u)}^2$ enters with the factor $\abs{U_1}^{-1}\le C2^{-q_1}$. The same holds for $u'$. So the total factor of $\norm{d_B(s)}^2$ is at most $C$, and the sum of $\norm{d_B(s)}^2$ over $B$ and the isolated sites $s$, integrated over $\chi_D$, is at most $Ck_D$ by Lemma~\ref{lem:isolated}.
\end{proof}

\begin{corollary}\label{cor:moves}
Let $n=\abs D$ and $l^{-1}\le\varkappa\le1$. Sums over $B$ include the integral over $\chi_D$, and $f_B(x)$ is zero if $x\in B$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\displaystyle\frac1n\sum_{B}\sum_{x,x'\in D\setminus B}\norm{f_B(x)-f_B(x')}^2\le Cl^2k_D$.
\item $\displaystyle\frac1n\sum_{\abs B\le\varkappa^2n+1}\ \sum_{s\in B}\ \sum_{x\in D\setminus B}\norm{f_B(x)-f_B(s-e_a)}^2\le C\varkappa\,l^2k_D$, where $s$ is restricted to sites with $s-e_a\in D\setminus B$.
\item Let $D''$ be $D$ or a neighbor of $D$ without holes of $\hat X$. Then (a) holds for $N_{D''}$ in place of $f_B$, for the labels with $\abs{B_{D''}}\le\frac18\abs{D''}$, if the integral and the sum over all labels, the cells and $\hat X$ are included on both sides, with $Cl^{-2}\cdot l^2k=Ck$ on the right.
\end{enumerate}
\end{corollary}
\begin{proof}
We use the paths of Lemma~\ref{lem:paths}(a) and the Cauchy--Schwarz inequality, which gives a factor $Cl$ for the length of the paths. An edge at $(z,\tilde B)$ is used for the pair $(x,x')$ only if the segment $[x,x']$ has distance at most $C$ from $z$. For fixed $x'$ there are at most $Cn(1+\abs{z-x'})^{-1}$ such $x$. In (a) the sum over $x'$ is at most $Cnl$. In (b), $x'=s-e_a$, and $s\in B$ has distance at most $C$ from $\tilde B\cup\{z\}$, a set of at most $\varkappa^2n+2$ sites. The sum of $(1+\abs{z-s})^{-1}$ over the sites $s$ with distance at most $C$ from this set is at most $C(\varkappa^2n)^{1/2}\le C\varkappa l$. (c) is proved as (a), with Lemma~\ref{lem:N}(b).
\end{proof}

\begin{lemma}[{\cite[Lemma 8.4]{II}}]\label{lem:zeromean}
If there is no hole of $\hat X$ in $D$, then $\displaystyle\sum_{s\in D\setminus B,\,s\ne x}f_{B+s}(x)=0$ for all $B$ with $\abs B<\frac12\abs{D\setminus\{x\}}$ and all $x\in D\setminus B$.
\end{lemma}
\begin{proof}
Let $A=D\setminus\{x\}$ and $j=\frac12\abs A-\abs B$. The sum of $P_{j-1}\chi_{B+s}$ over $s$ is $P_{j-1}\Sb^-_A\chi_B=\Sb_A^-P_{j-1}\chi_B=0$, because $\chi_B$ has the weight $j$. The factor $(2j-1)^{1/2}$ is the same for all $s$, and if $2j=1$, all terms are zero by definition.
\end{proof}

\subsection{The energy of the jumps}
\begin{proof}[Proof of Proposition~\ref{prop:jumps}]
We follow the proof of \cite[Proposition 8.6]{II}, where the left side contains $t^{1/2}f_\omega(x)$ in place of $\cJ_{DD'}(x)$. We fix $i$, $\hat X$, the direction $a$, two neighbors $D,D'$ and the labels of the other cells. All labels in the following are such that the wall is of weak type. Let $\mathcal S$ be the cross-section of the wall, a segment with $\abs{\mathcal S}\ge l$ sites, and let $l_1,l_2$ be the lengths of $D$ and $D'$ in the direction $e_a$. So $\abs{\ell-\frac12(l_1+l_2)}\le1$.

\emph{Step 1, good lines.} We call the sites $s\in D\setminus B$ that are isolated from $B$ the isolated sites of $D$, and similarly for $D'$. We consider the lines in the direction $e_a$ through $D\cup D'$. For such a line let $\cN_1$ be the set of its sites in $D$ that have distance larger than $2b$ from the walls of $D$ perpendicular to $e_a$ and are not isolated sites. The line is \emph{good} if $\abs{\cN_1}\le\delta^4l(\log l)^{-4}$, the same holds for $D'$, and there is no site of $B\cup B'$ within distance $4b$ of its wall bond. The lines with distance at most $2b$ from the other walls of $D$ are not good, and they are at most a fraction $C_bl^{-1}$ of all lines. On the other lines a site of $\cN_1$ has distance at most $2b$ from a site of $B$, and there are at most $(4b+1)^2\abs B$ such sites in $D$. Since $\abs B\le\varkappa^2\abs D$ with $\varkappa=(\log l)^{-3}$, and at most $\varkappa l$ sites of $B\cup B'$ lie near the wall, all but $\delta^4\abs{\mathcal S}$ of the lines are good if $l$ is large. Let $\mathbf T$ be the set of all isolated sites $s\in D$ on good lines. Let $\Sigma$ be the set of all $s\in\mathbf T$ with distance at most $\delta^3l$ from the wall whose mirror image $s'\in D'$ is an isolated site of $D'$. The sets $\mathbf T',\Sigma'$ in $D'$ are defined in the same way, and $\Sigma'$ is the mirror image of $\Sigma$. Let $\E_\Sigma$ and $\E_{\mathbf T}$ denote the averages in which every good line has the same weight. Their densities are at most $C/(\delta^3\abs D)$ and $C/\abs D$.

\emph{Step 2, the identity.} Let $x\in D$, $x\in I_{DD'}$, $x\notin B$. We take \eqref{eq:singlet} for $s\in\Sigma$, its mirror image $s'$ and $z=s-e_a$, and average over $s$. We write $u_0=\ip{\chi'^\perp}\chi$, $u_1=\ip\chi{\chi'}$, so that $\abs{u_0}\le\varkappa$ and $\abs{u_1}\le1$, and $m_B=m_B^a$. The result is
\begin{equation}\label{eq:main}
 \cJ_{DD'}(x)=-u_1\big(\E_\Sigma m_B-\E_{\mathbf T}m_B\big)+\bar u_1\bar\pi\big(\E_{\Sigma'}m_{B'}-\E_{\mathbf T'}m_{B'}\big)+\sum_{\iota=0}^5\varrho_\iota(x) ,
\end{equation}
where the quantities with a prime belong to $D'$, $\pi$ is the phase of $\ip\chi{\chi'}$, and
\begin{align*}
 \varrho_0&=u_1\E_\Sigma\big(N_D(x)-N_D(s-e_a)\big)-\bar u_1\E_\Sigma\big(N_{D'}(x)-N_{D'}(s-e_a)\big),\\
 \varrho_1&=u_0\,\E_\Sigma\big(f_\omega(x)-f_\omega(s-e_a)\big),\qquad\qquad\varrho_2=\E_\Sigma\,r_{B,B'}(s-e_a),\\
 \varrho_3&=u_1\E_\Sigma\big(m_B(s)-f_{B+s,B'}(s-e_a)\big),\qquad\varrho_4=\bar u_1\E_\Sigma\big(f_{B,B'+s'}(s-e_a)-\bar\pi m_{B'}(s')\big),\\
 \varrho_5&=-u_1\E_{\mathbf T}m_B+\bar u_1\bar\pi\,\E_{\mathbf T'}m_{B'} .
\end{align*}
For $x\in D'$ we do the same with $z=s'+e_a$. Since $f_\omega$ gets the phase $\pi$ in a hop from $D$ to $D'$, the first two terms are then $\pi$ times those in \eqref{eq:main}. In $\varrho_0,\varrho_1,\varrho_2$ the site $s-e_a$ is replaced by $s'+e_a$, and the other errors are
\begin{align*}
 \varrho_3&=\bar u_1\E_\Sigma\big(f_{B,B'+s'}(s'+e_a)-m_{B'}(s')\big),\qquad\varrho_4=u_1\E_\Sigma\big(\pi m_B(s)-f_{B+s,B'}(s'+e_a)\big),\\
 \varrho_5&=\pi\big(-u_1\E_{\mathbf T}m_B+\bar u_1\bar\pi\,\E_{\mathbf T'}m_{B'}\big).
\end{align*}
We claim that the integral over the labels of $\ell^{-2}\sum_x\norm{\varrho_\iota(x)}^2$, summed over all pairs of neighbors, $\hat X$ and $i$, is at most $C\delta^3(k+\varepsilon^2h)$ for each $\iota$. We note that $\sum_x$ gives a factor of at most $C\abs D$ if $\varrho_\iota$ does not depend on $x$, and that $\abs D\,\E_\Sigma\le C\delta^{-3}\sum_{s\in\Sigma}$.

$\varrho_0$: By Corollary~\ref{cor:moves}(c) we get at most $C\ell^{-2}\delta^{-3}k$.

$\varrho_1$: By Corollary~\ref{cor:moves}(a), and since $t\le\varkappa^2$, we get at most $C\varkappa^2\delta^{-3}k$.

$\varrho_2$: We use \eqref{eq:rest}. For the term with $P_{ss'}$ we take the loops in the proof of \cite[Lemma 2.1]{I} for the hole at $s-e_a$ and the spins at $s$ and $s'$, whose distance is at most $3\delta^3l$. As the path from $s$ to $s'$ we choose the straight segment. Each loop has at most $C\delta^3l$ steps, and a given step is used for at most $C\delta^3l$ sites $s$, because it determines the line of $s$ up to $C$ possibilities. So we get at most $\ell^{-2}C\delta^{-3}(\delta^3l)^2k\le C\delta^3k$. In the second term in \eqref{eq:rest} we use $P_{s'r}\le2(P_{ss'}+P_{sr})$, which holds because the sum of the three projections is $\frac32$ if the total spin of the three spins is $\frac12$, and $0$ if it is $\frac32$. The part with $P_{ss'}$ is smaller than the first term. The other part, summed over all positions of the hole, is at most $C(\varkappa^2+l^{-2})l^2k$ by \cite[Lemma 2.1]{I}, since the vector from the hole to $s$ is always $e_a$. If $x\in D'$, then $z=s'+e_a$, and we exchange the roles of $s$ and $s'$. The third term gives $C\ell^{-2}\delta^{-3}l^{-4}h\le C\delta^{-3}l^{-6}h$, which is at most $\delta^3\varepsilon^2h$ for small $\varepsilon$ by \eqref{eq:window}. This is the only place where the improvement of \eqref{eq:rest} is used.

$\varrho_3$: This is $\frac12\E_\Sigma d_B$ up to a phase and the factor $\abs{u_1}\le1$, and the sum of $\norm{d_B(s)}^2$ over the labels and the isolated $s$ is at most $Ck$ by Lemma~\ref{lem:isolated}. So we get $C\ell^{-2}\delta^{-3}k$.

$\varrho_4$: For the label $(B,B'+s')$ we move the hole from $s-e_a$ along the line to the wall, across the wall bond, and on to $s'+e_a$. Inside of the cells we use the paths of Lemma~\ref{lem:paths}(a). They have at most $C\delta^3l$ edges, and a given edge is used for at most $C\delta^3l$ sites $s$. So this part costs at most $\ell^{-2}C\delta^{-3}(\delta^3l)^2k\le C\delta^3k$. The wall bond is weak for $(B,B'+s')$ if weak walls are defined with $2\varkappa$ in place of $\varkappa$: the new site $s'$ is not an end of this bond, and the two numbers of flipped sites in the definition increase by at most one, to at most $\varkappa^2\abs{D'}+1\le4\varkappa^2\abs{D'}$ and $\varkappa l+1\le2\varkappa l$ for large $l$. A wall bond is used for at most $\delta^3l$ sites $s$. So by \eqref{eq:walls} we get at most $\ell^{-2}C\delta^{-3}\,\delta^3l\,w_0^{-1}(k+\varepsilon^2h)\le CC_0^{-1}\delta^3(k+\varepsilon^2h)$. The change from $f_{B,B'+s'}(s'+e_a)$ to $m_{B'}(s')$ is as in $\varrho_3$. If $x\in D'$, the roles of $D$ and $D'$ are exchanged in the estimates of $\varrho_3$ and $\varrho_4$.

$\varrho_5$: By Lemma~\ref{lem:zeromean}, for every $y\in D\setminus B$ the sum of $f_{B+s}(y)$ over all $s$ is zero. So, with the convention $f_{B+s}(y)=0$ for $s\in B$ or $s=y$,
\[
 \E_{\mathbf T}m_B=\E_{\mathbf T}\big(m_B(s)-f_{B+s}(s-e_a)\big)+\E_{\mathbf T}\big(f_{B+s}(s-e_a)-f_{B+s}(y)\big)+\Big(\E_{\mathbf T}-\frac1{\abs D}\sum_{s\in D}\Big)f_{B+s}(y) .
\]
We take the square of the norm and average over $y\in D\setminus B$. The first term is as in $\varrho_3$. In the second the $y\ne s$ give $C\varkappa k$ by Corollary~\ref{cor:moves}(b), applied to the sets $B+s$. The $y=s$ give at most $C\ell^{-2}\abs D\cdot\abs D^{-3}$ times the weight of the states with a flipped spin next to the hole, which is at most $Cl^2k$ by \cite[Lemma 3.2(a)]{I} and \cite[Lemma 2.1]{I}. In the last term the difference of the two densities is at most $C/\abs D$, and the sum of its absolute values over $s$ is at most $C\delta^4$. So its square is at most $C\delta^4\abs D^{-1}\sum_s\norm{f_{B+s}(y)}^2$. Summed over $B$ this is $C\delta^4\abs D^{-1}\sum_B\abs B\,\norm{f_B(y)}^2$, and by \cite[Lemma 3.4]{I} its integral over the labels is at most $C\delta^4l^{-4}\sum_{r,r'\in D}\norm{P_{rr'}f(\hat X;y)}^2$. By \cite[Lemma 2.1]{I} the sum over $y$, $\hat X$ and the cells is at most $C\delta^4l^2k$.

\emph{Step 3, gaps.} Fix a good line, and let $\xi(s)\in\{1,\dots,l_1\}$ be the coordinate of $s\in D$ in the direction $e_a$. We write $\E_\Sigma m_B-\E_{\mathbf T}m_B$ as the average over the good lines of $\sum_sc(s)m_B(s)$, where $s$ runs over the isolated sites of the line in $D$. Then $\sum_sc(s)=0$ on every line. We want to sum by parts, and have to bridge the set $\cN_1$.

We extend $I_0$, and with it $m_B$, $\cN_1$ and the notion of isolated sites, as before Lemma~\ref{lem:counting}. The coefficients $c(s)$ are not extended. Let $\mathcal I$ be the set of the maximal dyadic intervals $I$ of the line with $\abs{I\cap\cN_1}>\frac14\abs I$. They are disjoint and cover $\cN_1$, $\sum_{I\in\mathcal I}\abs I\le C\abs{\cN_1}$, and in the dyadic interval $\hat I\supset I$ of twice the length at least $\frac34$ of the sites are isolated. In particular $\abs I\le C\delta^4l$, so if $I$ meets $I_0$, then $\hat I$ lies in the extended interval. Let $\bar m(I)$ be the average of $m_B$ over the isolated sites in $\hat I$. We put $\tilde m=\bar m(I)$ on $I\in\mathcal I$ and $\tilde m=m_B$ elsewhere, and $c(s)=0$ for the sites that are not isolated. Let $c^*(\xi)$ be minus the sum of $c(s)$ over all $s$ with $\xi(s)\le\xi$. Then
\begin{gather}
 \sum_sc(s)m_B(s)=\sum_\xi c^*(\xi)\big(\tilde m(\xi+1)-\tilde m(\xi)\big)+\sum_{I\in\mathcal I}\sum_{s\in I}c(s)\big(m_B(s)-\tilde m(s)\big),\label{eq:parts}\\
 \abs{c^*(\xi)}\le\frac\xi{l_1}+C\delta^3 .\label{eq:cstar}
\end{gather}
In the first sum there are three kinds of terms. If $\xi$ and $\xi+1$ do not belong to intervals of $\mathcal I$, both sites are isolated, and the difference occurs in $G_D$. We call these terms regular. Inside of an interval $I$ the difference is zero. The others are the jumps at the ends of the intervals. A jump belongs to two neighboring intervals $I_1,I_2$ of lengths $2^{q_1}\le2^{q_2}$, where $I_2\in\mathcal I$, and $I_1\in\mathcal I$ or $I_1$ is a single site outside of these intervals, with $\bar m(I_1)=m_B$ at this site. So $\bar m(I_1)$ and $\bar m(I_2)$ are averages of $m_B$ over sets $U_1\subset\hat I_1$, $U_2\subset\hat I_2$ as in Lemma~\ref{lem:counting}, and by Lemma~\ref{lem:paths}(b)
\[
 \norm{\bar m(I_1)-\bar m(I_2)}^2\le C2^{q_2}\,\cE_B(I_1,I_2) .
\]
For fixed $q_1$ and $q_2$ the sum of $\cE_B(I_1,I_2)$ over the good lines, over $B$ and over all jumps of this kind, integrated over $\chi_D$, is at most $Ck_D$ by Lemma~\ref{lem:counting}. We use the Cauchy--Schwarz inequality with weights and get on every good line
\[
 \Big(\sum_{\rm jumps}\norm{\bar m(I_1)-\bar m(I_2)}\Big)^2\le\Big(\sum_{\rm jumps}(1+q_1)^2(1+q_2)^22^{q_2}\Big)\Big(\sum_{\rm jumps}\frac{C\,\cE_B(I_1,I_2)}{(1+q_1)^2(1+q_2)^2}\Big) .
\]
The first factor is at most $C(\log l)^4\sum_{I\in\mathcal I}\abs I\le C\delta^4l$. The sum of the second factor over the lines, $B$ and the cells is at most $Ck$.

\emph{The last sum in \eqref{eq:parts}.} The number of sites of the intervals in $\mathcal I$ on all good lines is at most $C\delta^4l^2(\log l)^{-4}$, the densities are at most $C/(\delta^3\abs D)$, and every site lies in at most $C\log l$ of the intervals $\hat I$. So by the Cauchy--Schwarz inequality the square of the average over the lines of this sum is at most $C_\delta(\log l)^{-3}\abs D^{-1}\sum_s\norm{m_B(s)}^2$. The sum over $B$, the integral over the labels and the sum over $s$ give at most the weight of the states with a flipped spin next to the hole. This is at most $Cl^2k$ for the sum over all cells.

\emph{Step 4, the main term.} The second part of the main term in \eqref{eq:main} is treated as in Step 3, with the coordinate in $D'$ measured from the wall of $D'$ that is opposite to $D$. Let $\eta_1(\xi)$ be the hat function that increases linearly from $0$ to $1$ on $D$ and decreases to $0$ on $D'$. The sum of its values is at most $\ell+2$. By \eqref{eq:cstar} the coefficients $\abs{c^*}$ on a line in $D$ and in $D'$ are at most $\eta_1+C\delta^3$. For the regular differences we use the Cauchy--Schwarz inequality with these weights. Let $\Delta(\xi)$ be the norm of the difference at the position $\xi$, and zero if it is not regular. So the square of the norm of the main term in \eqref{eq:main} is at most
\[
 (1+C\delta)\,\frac{\ell}{\abs{\mathcal S}}\sum_{\rm lines}\sum_\xi\big(\eta_1(\xi)+C\delta^3\big)\Delta(\xi)^2+\frac C\delta\,\frac1{\abs{\mathcal S}}\sum_{\rm lines}\Big(\sum_{\rm jumps}\norm{\bar m(I_1)-\bar m(I_2)}\Big)^2+\dots,
\]
where the dots stand for the last sum in \eqref{eq:parts}. There are $\ell\abs{\mathcal S}$ sites $x\in I_{DD'}$. So if we multiply with $\ell^{-2}$ and sum over $x$, the first term becomes $(1+C\delta)$ times the sum of $(\eta_1+C\delta^3)\Delta^2$ over the lines and $\xi$. This is where the constant one comes from. The second term becomes at most $C\delta^{-1}\ell^{-1}\delta^4l\,k\le C\delta^3k$ after summation over everything, and the last one $C_\delta(\log l)^{-3}k$. Every cell has two walls in the direction $e_a$, and the two hat functions add up to one on it, up to $C/l$. We sum over all pairs of neighbors and all labels, and add the errors of Step 2 with $\norm{u+v}^2\le(1+\delta)\norm u^2+(1+\delta^{-1})\norm v^2$. This proves the claim.
\end{proof}

\section{Pairs of points on a line}\label{app:lines}

We use the setting of Section~\ref{sec:lines}.

\subsection{Good pairs}
For a site $n$ and an integer $r\ge0$ let $I(n,r)=[n-r-4l,n+r+4l]$. Let $r(n)$ be the smallest $r$ such that one of the following holds:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item $I(n,r)$ contains a dropped bond,
\item the sum of $t_j$ over the walls of weak type in $I(n,r)$ is larger than $\delta^2$,
\item there is $m\in I(n,r)$ with $\abs{\chi_{D(m)}-\chi_{D(n)}}>\delta$.
\end{enumerate}
Here $I(n,r)$ is an interval in the covering $\Z$. If there is no such $r$, for example for a constant direction without dropped bonds, we put $r(n)=\infty$.

\begin{lemma}\label{lem:good}
There are universal constants $C,c$ such that the following holds for $0<\delta\le c$, if $\varkappa\le\delta^2$, $s_0\ge l\delta^{-4}$ and $2^{n_0+3}s_0\le L$. Let $P=\kb{\bar\chi}$ and let $F=\bar\chi_{D(n)}g(n)$. For all integers $s$ with $s_0\le s<2^{n_0}s_0$
\begin{multline*}
 \frac1{s^2}\sum_{n\in\mathcal G_s}\ip{\Delta_sF(n)}{A(n,n+s)\Delta_sF(n)}\\
 \le(1+C\delta)\Big[\sum_{{\rm free}^*}\norm\Dg^2+\alpha\sum_j\frac1{\ell_j^2}\sum_{I_j}\norm{\cJ_j}^2\Big]+C\delta\,\cE+C\delta^{-1}\cN ,
\end{multline*}
where $\mathcal G_s$ is the set of all $n$ with $r(n)>s$ or $r(n+s)>s$.
\end{lemma}
\begin{proof}
Let $n\in\mathcal G_s$, $D(n)=D_0$ and $D(n+s)=D_q$. If $r(n)>s$, let $I_*=I(n,s)$ and $\chi_*=\chi_0$, and otherwise let $I_*=I(n+s,s)$ and $\chi_*=\chi_q$. There is no dropped bond in $I_*$. So all walls there are of weak type, and $\sum t_j\le\delta^2$, $\abs{\chi_j-\chi_*}\le\delta$ for all cells that meet $I_*$. Since $n$ and $n+s$ belong to $I_*$, we have $\abs{\chi_q-\chi_0}\le\delta$, and $\abs{\chi_j-\chi_q}\le2\delta$ for these cells. By \eqref{eq:A} and $\norm{P(n)-P(n+s)}\le\abs{\chi_q-\chi_0}\le\delta$ we have
\begin{equation}\label{eq:twoparts}
 \ip v{A(n,n+s)v}\le(1+C\delta)\big(\norm{\ip{\bar\chi_q}v}^2+\alpha\norm{\ip{\bar\chi_q^\perp}v}^2\big)\qquad(v\in\C^2\otimes\cR).
\end{equation}
With $c'=\ip{\chi_q}{\chi_0}$,
\begin{equation}\label{eq:Fcomp}
 \ip{\bar\chi_q}{\Delta_sF(n)}=g(n+s)-\bar c'g(n),\qquad\norm{\ip{\bar\chi_q^\perp}{\Delta_sF(n)}}=\abs{\ip{\chi_q^\perp}{\chi_0}}\,\norm{g(n)} .
\end{equation}

\emph{The path.} We go from $n$ to $p_0$, on to $p_q$, and from there to $n+s$. This path stays in $[n-2l,n+s+2l]\subset I_*$. Between $p_{j-1}$ and $p_j$ let $\eta_j$ be the linear function with $\eta_j(p_{j-1})=1$ and $\eta_j(p_j)=0$, and
\[
 \tilde\Psi(m)=\eta_j(m)\Psi_{j-1}(m)+(1-\eta_j(m))\Psi_j(m)\qquad(p_{j-1}\le m\le p_j).
\]
So $\tilde\Psi(p_j)=\Psi_j(p_j)$, and for $m\in I_j$
\begin{multline}\label{eq:step}
 \tilde\Psi(m+1)-\tilde\Psi(m)=a(m)\,\Dg(m)+\frac1{\ell_j}\big(\Psi_j-\Psi_{j-1}\big)(m)\\
 +\eta_j(m+1)\chi_{j-1}^\perp\DN_{j-1}(m)+(1-\eta_j(m+1))\chi_j^\perp\DN_j(m),
\end{multline}
with $a(m)=\eta_j(m+1)\chi_{j-1}+(1-\eta_j(m+1))\chi_j$. On the way from $n$ to $p_0$ we use $\Psi_0$, and from $p_q$ to $n+s$ we use $\Psi_q$. There the steps are $\pm(\chi_0\Dg+\chi_0^\perp\DN_0)$ and $\pm(\chi_q\Dg+\chi_q^\perp\DN_q)$. The sum of all steps is $\Psi_q(n+s)-\Psi_0(n)$. The path uses every bond of $[n,n+s]$, and in addition at most $4l$ steps on bonds with a distance of at most $2l$ from $n$ or $n+s$. Let
\begin{gather*}
 \Sigma_1=\sum_{\rm path}\norm\Dg,\qquad\Sigma_2=\sum_j\frac1{\ell_j}\sum_{I_j}\norm{\cJ_j},\\
 \Sigma_3=\sum_{\rm path}\norm\DN+\sum_j\frac1{\ell_j}\sum_{I_j}\big(t_j\norm g+t_j^{1/2}\norm N\big)+\norm{N_0(n)}+\norm{N_q(n+s)} ,
\end{gather*}
where $j$ runs over $1,\dots,q$.

\emph{The perpendicular component.} We have $\ip{\chi_q^\perp}{\Psi_q(n+s)-\Psi_0(n)}=N_q(n+s)-\ip{\chi_q^\perp}{\chi_0}g(n)-\ip{\chi_q^\perp}{\chi_0^\perp}N_0(n)$. On the other side we sum the steps. Since $\abs{\ip{\chi_q^\perp}{\chi_j}}\le2\delta$, \eqref{eq:jumpPsi} and \eqref{eq:step} give
\begin{equation}\label{eq:perpbound}
 \abs{\ip{\chi_q^\perp}{\chi_0}}\,\norm{g(n)}\le\Sigma_2+C\delta\Sigma_1+C\Sigma_3 .
\end{equation}

\emph{The parallel component.} In the same way
\[
 g(n+s)-c'g(n)-\ip{\chi_q}{\chi_0^\perp}N_0(n)=\sum_{\rm path}\ip{\chi_q}{a(m)}(\pm\Dg(m))+\dots,
\]
where the dots are at most $C\delta\Sigma_2+C\Sigma_3$. Also $g(n+s)-g(n)=\sum_{\rm path}(\pm\Dg(m))$. We subtract the two formulas. Since $\abs{\ip{\chi_q}{a(m)}-1}\le C\delta$,
\[
 \abs{1-c'}\,\norm{g(n)}\le C\delta(\Sigma_1+\Sigma_2)+C\Sigma_3 .
\]
This controls the phase of $c'$. Since $\abs{1-\bar c'}=\abs{1-c'}$,
\begin{equation}\label{eq:parbound}
 \norm{g(n+s)-\bar c'g(n)}\le\norm{g(n+s)-g(n)}+\abs{1-c'}\norm{g(n)}\le(1+C\delta)\Sigma_1+C\delta\Sigma_2+C\Sigma_3 .
\end{equation}

\emph{The sum over $n$.} We insert \eqref{eq:perpbound} and \eqref{eq:parbound} into \eqref{eq:Fcomp} and \eqref{eq:twoparts}. So the terms in the claim are at most
\[
 s^{-2}\big[(1+C\delta)(\Sigma_1^2+\alpha\Sigma_2^2)+C\delta^{-1}\Sigma_3^2\big] .
\]
In $\Sigma_1$ we separate the bonds in ${\rm free}^*\cap[n,n+s]$, whose number is at most $s$, the at most $4l$ other steps on bonds in ${\rm free}^*$, and the weak bonds, whose number in the path is at most $Cs/l$. By the Cauchy--Schwarz inequality, and since every bond occurs for at most $s$, $Cl$ and $Cs$ sites $n$, respectively,
\[
 \frac1{s^2}\sum_n\Sigma_1^2\le(1+\delta)\sum_{{\rm free}^*}\norm\Dg^2+\frac C\delta\,\frac{l^2}{s^2}\sum_{{\rm free}^*}\norm\Dg^2+\frac C{\delta l}\sum_{\rm weak}\norm\Dg^2 .
\]
The last term is at most $C\delta^2w_0\sum_{\rm weak}\norm\Dg^2$. The sum $\Sigma_2$ has at most $s+4l$ terms, and every site occurs for at most $s+4l$ sites $n$. So $s^{-2}\sum_n\Sigma_2^2\le(1+4l/s)^2\sum_j\ell_j^{-2}\sum_{I_j}\norm{\cJ_j}^2$. \emph{In both cases the leading constant is one.}

Now $\Sigma_3$. The parts with $\DN$ give at most $C\sum_{{\rm free}^*}\norm\DN^2+\frac Cl\sum_{\rm weak}\norm\DN^2$, as before. The values $N_0(n)$ and $N_q(n+s)$ give at most $\frac2{s^2}\sum_n\norm{N(n)}^2$. By the definition of $\cJ_j$ we have $t_j\norm g^2\le2\norm{\cJ_j}^2+4\norm N^2$. So, since $\sum_jt_j\le\delta^2$,
\begin{equation}\label{eq:small}
 \begin{aligned}
 \Big(\sum_j\frac1{\ell_j}\sum_{I_j}\big(t_j\norm g+t_j^{1/2}\norm N\big)\Big)^2&\le2\Big(\sum_jt_j\Big)\sum_j\frac1{\ell_j}\sum_{I_j}\big(t_j\norm g^2+\norm N^2\big)\\
 &\le C\delta^2\sum_j\frac1{\ell_j}\sum_{I_j}\big(\norm{\cJ_j}^2+\norm N^2\big).
 \end{aligned}
\end{equation}
Every wall occurs for at most $2s$ sites $n$. So after multiplication with $s^{-2}$ and summation over $n$ we get at most $C\delta^2\frac ls\sum_j\ell_j^{-2}\sum_{I_j}\norm{\cJ_j}^2+\frac{C\delta^2}{sl}\sum_n\norm{N(n)}^2$. All these terms are at most $C\delta^2\cE+C\cN$, since $s\geq s_0\ge l\delta^{-4}$. This proves the claim.
\end{proof}

\subsection{Bad pairs}

\begin{lemma}\label{lem:bad}
In the situation of Lemma~\ref{lem:good} let $\hat r(n)=\max(r(n),s_0)$, and assume that $s_0\ge C'_\varkappa l^2$ with the number $C'_\varkappa$ in \eqref{eq:E}, and $w_0l\ge1$. Then
\[
 \sum_{n:\ r(n)<2^{n_0}s_0}\hat r(n)^{-2}\norm{g(n)}^2\le C\delta^{-2}\big(\cE+\cN\big) .
\]
\end{lemma}
\begin{proof}
Let $\mathbf M$ be the maximal function of Hardy and Littlewood, on the cycle, with intervals of length at most $L$. It is bounded on $\ell^2$. Let $\psi(n)$ be $\norm{\Dg(n)}+\norm{\DN(n)}$ if the bond $(n,n+1)$ belongs to ${\rm free}^*$. For every weak bond $(m,m+1)$ we add $\frac1l(\norm{\Dg(m)}+\norm{\DN(m)})$ to $\psi(n)$ for $m-l<n\le m$. Moreover, we add $\ell_j^{-1}\norm{\cJ_j(n)}$ for $n\in I_j$. Then
\begin{equation}\label{eq:psi}
 \sum_n\psi(n)^2\le C\Big(\cE+\cN+\frac1l\sum_{\rm weak}\norm\Dg^2\Big)\le C(\cE+\cN) .
\end{equation}
For intervals $I$ that contain $n$ and have length at most $C\hat r(n)$, the sum of $\norm\Dg$, $\norm\DN$ and $\ell_j^{-1}\norm{\cJ_j}$ over the parts of $I$ without dropped bonds is at most $C\hat r(n)\,(\mathbf M\psi)(n)$, since $l\le s_0$. We also use that for every site $m$
\begin{equation}\label{eq:count}
 \sum_{n:\ \abs{n-m}\le r(n)+8l}\hat r(n)^{-2}\le\sum_n\frac C{\max(\abs{n-m},s_0)^2}\le\frac C{s_0} ,
\end{equation}
because $8l\le s_0$. All points that occur in the following have a distance of at most $r(n)+8l$ from $n$.
Let $r=r(n)<2^{n_0}s_0$. We consider the three possibilities in the definition of $r(n)$.

(i) There is a dropped bond in $I(n,r)$. Let $e$ be the end of the first one on the way from $n$ to it. Then $\norm{g(n)}\le\norm{g(e)}+C\hat r(n)\mathbf M\psi(n)$, and $g(e)=0$ or $e$ is marked. By \eqref{eq:count} the terms with $\norm{g(e)}^2$ give at most $\frac C{s_0}\sum_{\rm marked}\norm g^2\le C\cE$.

(ii) There is no dropped bond in $I(n,r)$, and the sum of $t_j$ over the walls in $I(n,r)$ is larger than $\delta^2$. Since $\varkappa\le\delta^2$ and $I(n,0)$ contains a bounded number of walls, we have $r\ge1$, and since $r$ is minimal, the sum is at most $\delta^2+2\varkappa^2\le2\delta^2$. For $m\in I_j$ we have $\norm{g(n)}\le\norm{g(m)}+C\hat r(n)\mathbf M\psi(n)$, if $m$ lies on the same side of all dropped bonds. If a dropped bond lies between $n$ and a point of $I_j$, its distance from $n$ is at most $r+6l$, and we argue as in (i). Otherwise we average over $m\in I_j$, multiply with $t_j$ and sum over $j$,
\[
 \begin{aligned}
 \delta^2\norm{g(n)}^2&\le2\sum_jt_j\frac1{\ell_j}\sum_{I_j}\norm g^2+C\delta^2\hat r(n)^2\mathbf M\psi(n)^2\\
 &\le C\sum_j\frac1{\ell_j}\sum_{I_j}\big(\norm{\cJ_j}^2+\norm N^2\big)+C\delta^2\hat r(n)^2\mathbf M\psi(n)^2 .
 \end{aligned}
\]
We multiply with $\hat r(n)^{-2}$ and sum over $n$. By \eqref{eq:count} the first sum gives at most $\frac C{s_0l}\sum_j\sum_{I_j}\norm{\cJ_j}^2+\frac C{s_0l}\sum_n\norm{N(n)}^2\le C(\cE+\cN)$.

(iii) Neither (i) nor (ii) holds, and there is $m\in I(n,r)$ with $\abs{\chi_{D(m)}-\chi_{D(n)}}>\delta$. Let $D(n)=D_0$ and $D(m)=D_q$, for example with $q>0$. As in (ii) we may assume that there is no dropped bond between $p_0$ and $p_q$. By \eqref{eq:Psi}
\[
 (\chi_q-\chi_0)g(p_q)=\big[\tilde\Psi(p_q)-\tilde\Psi(p_0)\big]-\chi_0\big(g(p_q)-g(p_0)\big)-\chi_q^\perp N_q(p_q)+\chi_0^\perp N_0(p_0) .
\]
We sum \eqref{eq:step} from $p_0$ to $p_q$ and use \eqref{eq:jumpPsi}. The terms with $t_j\norm g+t_j^{1/2}\norm N$ are estimated by
\[
 \sum_jt_j\big(\norm{g(p_q)}+C\hat r(n)\mathbf M\psi(n)\big)+\Big(\sum_jt_j\Big)^{1/2}\Big(\sum_j\frac C{\ell_j}\sum_{I_j}\norm N^2\Big)^{1/2} ,
\]
where $\sum_jt_j\le2\delta^2\le\frac\delta2$. So the first term can be absorbed on the left side, and
\[
 \frac\delta2\norm{g(p_q)}\le C\hat r(n)\mathbf M\psi(n)+\norm{N_q(p_q)}+\norm{N_0(p_0)}+C\Big(\sum_j\frac1{\ell_j}\sum_{I_j}\norm N^2\Big)^{1/2} .
\]
Moreover $\norm{g(n)}\le\norm{g(p_q)}+C\hat r(n)\mathbf M\psi(n)$. We take squares, multiply with $\hat r(n)^{-2}$, sum over $n$ and use \eqref{eq:count}. The values of $N$ at the points $p_j$ give at most $\frac C{s_0}\sum_j\norm{N_j(p_j)}^2$, and the last term gives $\frac C{s_0l}\sum_n\norm{N(n)}^2$.
\end{proof}

\subsection{The sum over all pairs}
\begin{proof}[Proof of Proposition~\ref{prop:lines}]
The matrix $A(x,y)$ in \eqref{eq:A} is at most $1$. For $n\in\mathcal G_s$ we use Lemma~\ref{lem:good}. Otherwise $r(n)\le s$ and $r(n+s)\le s$, and we use $\norm{\Delta_sF(n)}^2\le2\norm{g(n)}^2+2\norm{g(n+s)}^2$. So these pairs contribute at most
\[
 4\sum_n\norm{g(n)}^2\int s^{-2}\one(r(n)\le s)\dd\varpi(s)\le\frac C{n_0}\sum_{n:\,r(n)<2^{n_0}s_0}\hat r(n)^{-2}\norm{g(n)}^2 ,
\]
because the sum of $4^{-m}s_0^{-2}$ over the blocks with $2^{m+1}s_0>r$ is at most $C\max(r,s_0)^{-2}$. Now use Lemma~\ref{lem:bad}.
\end{proof}

\section{Estimates for the pair function}\label{sec:interval}

\noindent\emph{Proof of Proposition~\ref{prop:certificate}.}
By symmetry we take $K=(k,0)$ with $k>0$, and write
\begin{equation}\label{eq:coordinates}
 p=\big(x-\tfrac k2,\,y\big),\qquad p'=\big(x+\tfrac k2,\,y\big),\qquad \overline\Xi(K)=\frac8{\pi k^2}\int_0^\infty\!\!\int_0^\infty4\beta_0\,\dd x\dd y .
\end{equation}
Here we used that $\beta_0$ is even in $x$ and in $y$. In the quadrant $x,y\ge0$ we have $\abs{p'}\ge\abs p$. Below we show by hand that $\overline\Xi\ge0.08$ for $k\le0.001$ and $k^2\overline\Xi\ge1.26$ for $k\ge30$.

For $0.0009\le k\le31$ the proof uses interval arithmetic, in a program in C++. The quadrant is divided into the part where $\abs{p'}<1$, the part where $\abs p<1<\abs{p'}$, and the part where $\abs p\ge1$. In the first part the integral over $y$ is elementary, and the integral over $x$ is bounded by upper sums, and near $x=0$ with \eqref{eq:lens}. The other two parts are divided by some of the vertical lines at $x=\abs{1-\frac k2}$, $\frac k2$ and $1+\frac k2$. Each piece is parametrized by a square. At the vertical tangents of the circles $x$ is a quadratic function of the new variable, so that the singularities of the square roots disappear. The integral over the square is bounded by an adaptive subdivision, for all $k$ in a short interval at once. On every box the program uses the better one of two bounds, the natural interval extension and the mean value form. The derivatives in the mean value form are enclosed by automatic differentiation. Around the points with $\abs p=\abs{p'}=1$, where $\cD_0$ vanishes, and for $\abs p\ge10$ the integrand is estimated by hand, see below. This also covers $k=2$, where the two disks touch. All operations are rounded outward. Only the four basic operations and square roots are used, and logarithms are estimated by $\log z\le256\,(z^{1/256}-1)$. The run uses $4739$ intervals for $k$ and about $2.5\cdot10^8$ boxes, and proves
\[
 \overline\Xi\,\max\big(1,\tfrac14k^2\big)\ge0.025\qquad\text{for }0.0009\le k\le31 .
\]
A second program was written independently. It uses polar coordinates, around the midpoint of $p$ and $p'$ for $k\le10.6$ and around the center of one of the disks for $k\ge10.5$. It gives $\overline\Xi>0.05$ for $k\le0.002$, $\overline\Xi\max(1,\frac14k^2)>0.01$ for $0.0019\le k\le10.6$ and $k^2\overline\Xi>1$ for $k\ge10.5$.
For orientation, the values are
\begin{center}
\begin{tabular}{c|cccccccccccc}
$\abs K$&$0.02$&$0.1$&$0.3$&$0.6$&$1$&$1.4$&$1.7$&$2$&$2.3$&$3.5$&$10$&$\infty$\\\hline
$\overline\Xi\max(1,\frac14\abs K^2)$&$0.13$&$0.13$&$0.11$&$0.10$&$0.09$&$0.08$&$0.07$&$0.05$&$0.12$&$0.26$&$0.41$&$0.42$
\end{tabular}
\end{center}
and $\frac14\abs K^2\overline\Xi(K)$ converges to $\frac12-\frac{\theta^2}{8(1-\theta)}=0.4235\ldots$ as $\abs K\to\infty$, see Section~\ref{sec:largeK}. For small $\abs K$ the limit would be $\frac23-\theta$ if the terms of higher order in $\abs K$ are neglected.

We use the coordinates \eqref{eq:coordinates} in the quadrant $x,y\ge0$. So $\abs{p'}^2-\abs p^2=2kx$. Let $\rho(p)=p\abs p^{-4}$ and $\Delta\rho=\rho(p')-\rho(p)$. We have $\cB=\frac\theta8k^2$.

\subsection{The integrand}
\emph{Both points inside, $\abs{p'}<1$.} Here $\Phi=\Phi'=0$ and $\cD_0=\cF=A^2-y^2$ with $A^2=1-\frac14k^2-x^2$, so
\begin{equation}\label{eq:lens}
 4\beta_0=-4\cB-\frac{2\cB^2}{A^2-y^2},\qquad 0\le y<Y,\quad Y^2=1-\big(x+\tfrac k2\big)^2=A^2-kx .
\end{equation}
The integral of $(A^2-y^2)^{-1}$ over $0<y<Y$ is $A^{-1}\operatorname{artanh}(Y/A)$. Since $\operatorname{artanh}z\le z(1-z^2)^{-1/2}$, it is at most $Y A^{-1}(kx)^{-1/2}\le(kx)^{-1/2}$.

\emph{One point inside, $\abs p<1<\abs{p'}$.} Let $a=1-\abs p^2$, $c=\abs{p'}^2-1$ and $g=\abs{\Phi_0(p')}^2$. Then $a+c=2kx$, $\cF=\frac12a$, $\cG=\frac12g$, $\cD_0=\frac12(a+c)-g$ and
\begin{equation}\label{eq:mixed}
 4\beta_0=a-\frac{(a+2\cB-\frac12g)^2}{2\cD_0}=\frac{ac-a(4\cB+g)-(2\cB-\frac12g)^2}{a+c-2g} .
\end{equation}
By Lemma~\ref{lem:Dpos} the denominator is at least $a+(1-\frac{32}{27}\theta)c\ge0.367\,(a+c)$, and also at least $a$. Since $g=\frac\theta2c^2\abs{p'}^{-2}(1+\abs{p'}^{-2})^2$, we have $g\le2\theta c^2$.

\emph{Both points outside, $1\le\abs p\le\abs{p'}$.} Here $\cF=0$ and
\begin{equation}\label{eq:outer}
 4\beta_0=-\frac{(2\cB-\cG)^2}{2\cD_0},\qquad 2\cB-\cG=\tfrac\theta4\big(2K\cdot\Delta\rho-\abs{\Delta\rho}^2\big),\qquad \cD_0\ge0.0253\,\big(2(\abs p^2-1)+2kx\big).
\end{equation}
We have $\abs{\Delta\rho}\le2\abs p^{-3}$ and $\abs{\Delta\rho}\le4k\abs p^{-4}$. For the second bound let $p''=p'\abs p/\abs{p'}$. The projection onto the disk of radius $\abs p$ does not increase distances, so $\abs{p''-p}\le k$ and $\abs{\rho(p'')-\rho(p)}\le k\abs p^{-4}$. Moreover $\abs{\rho(p')-\rho(p'')}=\abs p^{-3}-\abs{p'}^{-3}\le3k\abs p^{-4}$. It follows that
\begin{equation}\label{eq:numerator}
 \abs{2\cB-\cG}\le6\theta k^2\abs p^{-4},\qquad\abs{2\cB-\cG}\le\theta\abs p^{-3}\big(k+\abs p^{-3}\big).
\end{equation}

\emph{Points where $\cD_0$ vanishes.} Let $x_0=\max(0,\frac k2-1)$, $x_0\le x\le\frac k2+1$, and let $y=(1-(x-\frac k2)^2)^{1/2}+u$ with $u\ge0$. Then $\abs p^2-1\ge u^2$, and for $\tau>0$ with $x_0+\tau\le\frac k2+1$
\begin{equation}\label{eq:strip}
 \int_{x_0}^{x_0+\tau}\!\!\int_0^\infty\frac{\dd u\dd x}{2(\abs p^2-1)+2kx}\le\int_{x_0}^{x_0+\tau}\!\!\int_0^\infty\frac{\dd u\dd x}{2u^2+2k(x-x_0)}=\frac{\pi\sqrt\tau}{2\sqrt k} .
\end{equation}
For $k\ge2$ and $0\le x\le\frac k2-1$ we have $2(\abs p^2-1)+2kx=2(x^2+y^2)+\frac12k^2-2\ge2y^2+2(k-2)$, and
\[
 \int_0^{k/2-1}\!\!\int_0^\infty\frac{\dd y\dd x}{2y^2+2(k-2)}=\frac\pi8\,(k-2)^{1/2} .
\]
The program uses \eqref{eq:strip} for $k<2.00001$ with a number $\tau\le10^{-8}$, and the last formula for $2\le k<2.00001$. For $\abs p\ge10$ it uses \eqref{eq:outer} and \eqref{eq:numerator}. For $2-10^{-6}\le k\le2.001$ it also estimates the small part $\abs{1-\frac k2}\le x\le\frac k2-1+10^{-6}$ of the set $\abs p<1<\abs{p'}$ by hand. For smaller $k<2$ this part is empty. We write $x=\frac k2-1+s^2$ with $0\le s\le10^{-3}$. For $k<2$ the values of $s$ begin only at $(2-k)^{1/2}$, and we enlarge the range in the estimate. The section at $x$ has the length $s(2-s^2)^{1/2}$ and $\dd x=2s\dd s$, while $a\le2s^2$ and $a+c=2kx\ge ks^2$. In \eqref{eq:mixed} we have $a(4\cB+g)+(2\cB-\frac12g)^2\le0.286$ and $a+c-2g\ge0.367\,ks^2$. So the integral of $4\beta_0$ over this part is at least $-\frac{2\sqrt2\cdot0.286}{0.367\,k}\cdot10^{-3}\ge-0.0012$.

\subsection{Small \texorpdfstring{$k$}{k}}
Let $0<k\le0.001$. We list the contributions to $\overline\Xi$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item The term $ac/(a+c-2g)\ge ac/(a+c)$ in \eqref{eq:mixed}. We write $p=r(\cos\varphi,\sin\varphi)$ with $0\le\varphi\le\frac\pi2$. For $0\le a\le w=2(1-k)k\cos\varphi$ we have $r\ge1-k$, so $a+c=2rk\cos\varphi+k^2\ge w$, and $ac/(a+c)=a-a^2/(a+c)\ge a-a^2/w$. With $a$ as the variable, $r\dd r$ becomes $\frac12\dd a$, and the integral is at least $\int_0^{\pi/2}\frac1{12}w^2\dd\varphi=\frac\pi{12}(1-k)^2k^2$. This gives at least $\frac23(1-k)^2\ge0.665$.
\item By \eqref{eq:lens} the part with both points inside gives at least $-\theta-\frac{\theta^2}{2\pi}k^{3/2}\ge-0.5341$, because the intersection of the disks has at most the area $\pi$.
\item The set $\abs p<1<\abs{p'}$ in the quadrant has at most the area $k$, and there $c\le k(2+k)$. So the term $a(4\cB+g)/(a+c-2g)\le4\cB+g$ in \eqref{eq:mixed} gives at least $-\frac8\pi\theta k\big(\frac12+2(2+k)^2\big)\ge-0.012$.
\item The integral of $(2kx)^{-1}$ over this set is at most $\frac\pi4+(2k)^{1/2}/(2-k)\le0.81$. For $x\le1-\frac k2$ we use here that the section at $x$ has the length $2kx/(Y_1+Y)\le kx/Y$, where $Y_1^2=1-(x-\frac k2)^2$. For larger $x$ it is at most $(2k)^{1/2}$. Since $\abs{2\cB-\frac12g}\le\theta k^2(2+k)^2$, the last term in \eqref{eq:mixed} gives at least $-10^{-4}$.
\item For the points outside we use \eqref{eq:outer}, \eqref{eq:numerator}, for $x\le2$ the integral of $(2u^2+2kx)^{-1}$ as in \eqref{eq:strip}, with $u=y$ if $x\ge1+\frac k2$, and for $x\ge2$ the bound $\abs p\ge r_0=2-\frac k2$, so that the integral of $\abs p^{-8}(2\abs p^2-2)^{-1}$ over this part of the quadrant is at most $\frac\pi{32}r_0^{-8}(1-r_0^{-2})^{-1}\le0.001$. This gives at least $-\frac8\pi\cdot\frac{36\,\theta^2k^2}{0.0506}\big(\frac{\pi\sqrt2}{2\sqrt k}+0.001\big)\ge-0.037$.
\end{enumerate}
The sum is larger than $0.08$.

\subsection{Large \texorpdfstring{$k$}{k}}
Let $k\ge30$. Now the disk $\abs p<1$ lies in $x>0$, and $\abs{p'}\ge k-\abs p$. We write $p=(p_1,p_2)$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\abs p<1$. The integral of $a$ over the half disk $y\ge0$ is $\frac\pi4$. From $\abs{\Phi_0(p')}^2\le\frac\theta2\abs{p'}^2$ we get $\cD_0\ge\frac{1-\theta}2(k-1)^2-\frac12\ge0.217\,k^2$. Moreover
\[
 a+2\cB-\tfrac12g=-\tfrac\theta2kp_1+a+\tfrac\theta4\big(-\abs p^2+2\abs{p'}^{-2}-\abs{p'}^{-6}\big),
\]
and the sum of the terms after the first one is at most $1.001$ in absolute value. So by \eqref{eq:mixed} the integral of $4\beta_0$ is at least
\[
 \frac\pi4-\frac1{0.434}\Big(\frac{\pi\theta^2}{32}+\frac{2\cdot1.001\,\theta}{3k}+\frac{1.003\,\pi}{2k^2}\Big)\ge\frac\pi4-0.096 .
\]
\item $1\le\abs p\le4$. By Lemma~\ref{lem:Dpos}, $\abs{\Phi_0(p)}^2\le\frac12(\abs p^2-1)$, and so $\cD_0\ge\frac{1-\theta}2\abs{p'}^2-\frac12-\frac\theta2\abs p\abs{p'}\ge0.138\,k^2$, because $\abs{p'}\ge k-4$. Since $\abs{\rho(p')}\le(k-4)^{-3}$, we have $\abs{2\cB-\cG}\le\frac{\theta k}2\big(\abs{\rho_1(p)}+0.0168\big)$, where $\rho_1$ is the first component of $\rho$. The integrals of $\rho_1^2$, $\abs{\rho_1}$ and $1$ over this set with $y\ge0$ are at most $\frac\pi8$, $2$ and $\frac{15\pi}2$. So \eqref{eq:outer} gives at least $-0.121$.
\item $\abs p\ge4$. Since $\abs{p'}\ge\frac k2$, we have $\cD_0\ge0.0253\,\abs{p'}^2\ge0.0063\,k^2$. With the second bound in \eqref{eq:numerator} and $\int_{\abs p\ge4,\,y\ge0}\abs p^{-6}\dd x\dd y=\frac\pi{1024}$ we get at least $-0.070$.
\end{enumerate}
The sum is larger than $0.498$, and $\frac8\pi\cdot0.498\ge1.26$.
This completes the proof of Proposition~\ref{prop:certificate}. \qed

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}